\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathpazo}
\usepackage{enumitem,booktabs,array,graphicx}
\usepackage[final,protrusion=true,expansion=true]{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{linkblue}{HTML}{204B70}
\definecolor{plus}{HTML}{106652}
\definecolor{minus}{HTML}{9A422B}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksdepth=3,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Tight Deterministic Bounds for Exact Envy-Free Cake Cutting},
  pdfauthor={Cake division research project},
  pdfsubject={Deterministic Robertson--Webb query complexity}}
\usepackage{bookmark}
\newtheoremstyle{result}{.7\baselineskip}{.7\baselineskip}{\itshape}{}%
  {\bfseries}{.}{.45em}{\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\begin{document}
\let\citep\cite
\vspace*{2.4em}
\begin{center}
{\LARGE Tight Deterministic Bounds for\\[.22em] Exact Envy-Free Cake Cutting\par}
\end{center}
\medskip
\begin{abstract}
We give an $O(n^3)$-query protocol for complete, exact envy-free cake cutting among $n$
buyers and prove a matching $\Omega(n^3)$ lower bound in the deterministic Robertson--Webb
model. This result is due primarily to a collaboration between GPT-6.2 Astra and Claude Fable 5.2.
\end{abstract}

\bigskip
\noindent\textbf{Provenance, AI, and collaboration.} This manuscript is contributed by Haris Aziz, Simina Brânzei, Alireza Farhadi, MohammadTaghi Hajiaghayi, Simon Mackenzie, Ariel D. Procaccia, Alexandros Psomas, Prasanna Ramakrishnan, Nisarg Shah, Mashbat Suzuki, and Qilin Ye.

The proofs in this manuscript were developed primarily by GPT-6.2 Astra, in conjunction with Fable 5.2, using suggestions from the contributors as starting points. The lower bound grew out of unpublished notes by Mackenzie~\citep{MackenzieNotes} and Cai, Malik, Mani, and Ramakrishnan~\citep{CaiMalikManiRamakrishnan2018}. The upper bound builds on Aziz's recent preprint~\citep{Aziz2026} and work of Halpern and Shah~\citep{HS19}. The final $O(n^3)$ bound was developed over many iterations, and benefited from the help of Fable 5.2 in the final stages. Formalized Lean proofs, as well as those for a simpler deterministic $O(n^3 \log n)$ protocol, are available in \href{https://github.com/YQL-Skorpion/cubic-EF-cake-cutting-slop}{this GitHub repository}.

This manuscript intentionally does not have human authorship, and in the spirit of \href{https://theorydish.blog/2026/11/18/a-friendlier-equilibrium-for-sharing-research/}{this blog post}, the contributors are organizing a collaboration extend the ideas to related settings and close gaps therein, and ultimately produce high-quality expositions within the next couple of months. We invite interested researchers to \href{https://cakecutting.zulipchat.com/join/ksc7tc54ccw32l4ofzrd7i4h/}{join the effort on Zulip}.

\clearpage
\pdfbookmark[1]{Contents}{contents}
\setcounter{tocdepth}{2}
{\small\tableofcontents}
\setcounter{tocdepth}{3}
\clearpage

\section{Introduction}\label{sec:1}

A heterogeneous divisible good, the \emph{cake}, is to be divided among $n$ buyers with
different valuations. An allocation is \emph{envy-free} if each buyer values her own bundle
at least as much as any other buyer's bundle, and \emph{complete} if it allocates the entire
cake. Complete envy-free allocations always exist~\cite{ref1}. How much do we need to
know about the valuations to find one?

In the Robertson--Webb (RW) model~\cite{ref1} the cake is the interval $[0,1]$ and we learn
the valuations by asking two kinds of questions. An \emph{evaluation query} asks one buyer
for her value of an interval. A \emph{cut query} asks her to mark off an interval of a specified
value from a given starting point. The question is then

\begin{center}
\emph{How many RW queries are needed to find a complete envy-free allocation among $n$ buyers?}
\end{center}

For a long time it was open whether the number of queries could be bounded in terms
of $n$ alone. Brams and Taylor~\cite{BT} gave the first \emph{finite} protocol for every $n$.
It terminates on every input, but even for fixed $n$ the number of queries can be
arbitrarily large. Two decades later, Aziz and Mackenzie~\cite{ref2,AM4} gave the first
\emph{bounded} protocol, with a tower of exponentials as the bound. Sokolov~\cite{Sok}
reduced this to $n^{O(n^2)}$, and Ye and Bai~\cite{YB} to $2^n n^{O(1)}$. Psomas~\cite{Ps}
gave an elementary protocol using $2^{O(n\log n)}$ queries.

Mackenzie and Suzuki~\cite{MackenzieSuzuki2026} gave the first randomized protocol with polynomial
expected query complexity for valuations positive on every nondegenerate interval.
Farhadi and Hajiaghayi~\cite{FarhadiHajiaghayi2026} subsequently improved the expected bound.
Aziz~\cite{Aziz2026} gave the first deterministic polynomial bound. The $O(n^6\log n)$
refinement in his Appendix~H uses a batching argument he credits to Procaccia.

The previous lower bound was Procaccia's $\Omega(n^2)$~\cite{Proc}. In a 2017 letter,
Aziz and Mackenzie~\cite[footnote~2]{AMletter} announced a cubic lower bound and
attributed it to Mackenzie's thesis~\cite{Thesis}. The public thesis omits the proof.

\subsection{Our results}\label{intro:results}

We determine the deterministic query complexity up to constant factors.

\begin{theorem}[Upper bound]\label{thm:upper}
There is a deterministic RW protocol that, for any $n$ buyers with finite nonnegative
nonatomic valuations, finds a complete, exactly envy-free allocation into finite unions of intervals using $O(n^3)$ queries.
The bound holds for every legal choice of answers to cut queries.
\end{theorem}

\begin{theorem}[Deterministic lower bound]\label{thm:lower}
For every $\varepsilon>0$, every deterministic RW protocol that always finds a complete,
exactly envy-free allocation uses $\Omega(n^3)$ queries on some profile of normalized valuations
with smooth densities in $(1-\varepsilon,1+\varepsilon)$.
\end{theorem}

\noindent Together the two theorems close the gap between $\Omega(n^2)$~\cite{Proc} and
$O(n^6\log n)$~\cite{Aziz2026}, giving a tight bound of $\Theta(n^3)$. Two features of the
results are worth emphasizing. First, a buyer may give an entire interval value
zero. On such an interval a cut query can have a continuum of legal answers,
and the protocol works for every one of them. Second, even small smooth
perturbations of the uniform valuation force cubically many queries. The lower
bound allows arbitrarily many intervals per bundle, with endpoints the protocol
need never have queried.

Why does Theorem~\ref{thm:lower} require determinism? Our adversary adapts to the
queries it sees. For a randomized protocol, different outcomes of the coin tosses
could therefore lead to different hard inputs. Farhadi and Hajiaghayi~\cite{FarhadiHajiaghayi2026}
give an $\Omega(n^2)$ lower bound for randomized protocols.

Throughout, we count queries. We place no bound on the
time needed for exact arithmetic and finite searches.

\subsection{Why the answer is cubic}\label{intro:cubic}

Both proofs turn on the $n^2$ \emph{comparisons} between buyers and bundles.
How many queries does it take, on average, to settle one comparison?

\paragraph{The upper bound at $O(n)$ queries per comparison.}
We build up $n$ bundles a little at a time. Suppose Alice values two bundles at
$0.35$ and $0.20$, and all the unallocated cake at $0.10$. Even if we give the second
bundle all the remaining cake, Alice will prefer the first. We can \emph{close} her
comparison against the second bundle for good. Brams and Taylor~\cite{BT}
called such a lead an \emph{irrevocable advantage}. Aziz and Mackenzie~\cite{ref2}
used it as \emph{domination} in their bounded protocol.

What if Alice values the unallocated cake at $0.40$? We would like to distribute
most of it, giving the two bundles additions of nearly equal value to Alice.
If the lead still exceeds the value of the cake left over, we are done with this
comparison. We call such a distribution a \emph{payment}, the addition to each bundle
its \emph{grant}, and the small remainder the \emph{tail}.

Earlier protocols counted settled comparisons to measure progress~\cite{Aziz2026,AM4,Ps}.
Here the question is how much each closure costs. With $k$ buyers and an average
of $d$ open comparisons per buyer, checking the grants costs $O(kd)$ queries. Closing
$d$ comparisons at once would cost $O(k)$ queries per comparison, hence $O(n^3)$
queries altogether.

Two things can go wrong. A payment may close very few comparisons. Or the
grants, cut in one buyer's measure, may have quite different values in another's.
In the latter case we have found a piece on which two buyers disagree. We use
it to divide the buyers into groups that never again have to compare across
groups. We return to both difficulties in Section~\ref{intro:upper}.

\paragraph{The lower bound from $\Theta(n)$ groups of buyers.}
Suppose all buyers value the cake by length. Each must receive length $1/n$ and
so ties her piece with every other piece. If a boundary between two pieces was
never an endpoint of a query to Alice, we could shift a little of her value across
it, creating envy without changing any of her answers. Thus each buyer must be
queried at each of at least $n-1$ boundaries. This gives a quadratic lower bound.
Where can we get another factor of $n$?

Divide the queries into $k=\lfloor n/10\rfloor$ blocks of $k^2$ queries each. Here we count
queries on prefixes, which changes the bound by at most a factor of two.
After each block choose the five least queried buyers in that block among those
never chosen before (Figure~\ref{fig:blocks}). All have answered by length. There are at
least $5k$ candidates, so these five received at most $5k^2/(5k)=k$ queries between
them. A whole block of $k^2$ queries has added at most $k$ points to their joint grid.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \foreach \x/\g in {0/1,3.55/2,8.15/{k-1},11.7/k}{
    \begin{scope}[shift={(\x,0)}]
      \node[font=\footnotesize] at (1.5,.94) {Block $\g$};
      \draw[draw=linkblue,fill=linkblue!6,rounded corners=1.5pt]
        (0,0) rectangle (3,.62);
      \node at (1.5,.31) {$k^2$ queries};
      \draw[-{Stealth[length=4pt]},linkblue] (1.5,0)--(1.5,-.48);
      \foreach \u in {.38,.9}
        \node[circle,draw=plus,fill=plus!9,text=plus,inner sep=0pt,minimum size=12pt] at (\u,-.8) {$+$};
      \foreach \u in {1.48,2}
        \node[circle,draw=minus,fill=minus!9,text=minus,inner sep=0pt,minimum size=12pt] at (\u,-.8) {$-$};
      \node[circle,draw=linkblue,fill=linkblue!6,text=linkblue,inner sep=0pt,minimum size=12pt] at (2.62,-.8) {$0$};
    \end{scope}
  }
  \node at (7.35,.31) {$\cdots$};
  \node at (7.35,-.8) {$\cdots$};
\end{tikzpicture}
\caption{After each block the adversary forms a group of five. The two buyers
marked $+$ have identical valuations, as do the two marked $-$. The fifth buyer,
the \emph{observer} marked $0$, continues to value cake by length.}
\label{fig:blocks}
\end{figure}

On a later query to a group, the adversary moves a small amount of value from
one side of a new cut to the other for the positive pair and makes the opposite
transfer for the negative pair. The two buyers in a pair tie their pieces. The
observer ties hers with every uniform buyer's piece. As before, these ties force
all their boundaries onto the group's grid of query points.

Let $L$ be the common length received by the uniform buyers. No piece can be longer,
since a uniform buyer would envy its owner. We now have two ways of estimating

$$
                   nL-1=\sum_{i=1}^n (L-|A_i|),
$$

\noindent where $A_i$ is buyer $i$'s piece. On the right, a buyer who gains value from a transfer
can accept a shorter piece. The ties within the pairs force the total deficit close
to a sum of transfers, each counted once or twice. On the left, we can read $L$
from \emph{any} uniform piece. A group with few new query points lets us recover its
length to high accuracy from an earlier grid.

How can we make the estimates disagree? Each new transfer is chosen so that
adding it once or twice to any earlier sum misses all predictions from earlier
grids. Section~\ref{sec:4} orders transfers by \emph{size} to find a grid fine enough to predict
$L$, then uses \emph{query order} to show that the grid was already known at the last
transfer in the sum. This contradiction forces more than $k^3$ prefix queries.

\subsection{Technical overview of the upper bound}\label{intro:upper}

\paragraph{State and invariant.}
Each bundle carries a permanent label, its \emph{title}, which follows it when it changes
hands. The unallocated cake is the \emph{bank}. A bipartite graph records the open
comparisons between buyers and titles (Figure~\ref{fig:state}). We maintain a perfect
matching. How close to envy-free should it be? We require that each buyer prefer
her favorite open title to her matched title by at most a tiny fraction of \emph{her value
for the bank}. When the bank is exhausted the error is zero.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
   point/.style={circle,draw=linkblue,fill=white,text=linkblue,inner sep=0pt,minimum size=15pt}]
  \node at (.5,.65) {Buyers};
  \node at (4.05,.65) {Titles};
  \foreach \i in {1,...,3} {
    \draw[black!47,line width=.5pt] (.5,{.87*(1-\i)}) -- (4.05,{-.87*\i});
    \draw[black!47,line width=.5pt] (4.05,{.87*(1-\i)}) -- (.5,{-.87*\i});
  }
  \foreach \i in {1,...,4}{
    \draw[linkblue,line width=1.1pt] (.5,{.87*(1-\i)}) node[point] {$\i$} --
      (4.05,{.87*(1-\i)}) node[point] {$\ell_{\i}$};
  }
  \node at (2.27,-3.4) {(a) Open comparisons};
  \begin{scope}[xshift=7.3cm]
    \node at (3.05,.65) {Values according to buyer $1$};
    \node[left] at (0,-.18) {$\ell_1$};
    \node[left] at (0,-1.35) {$\ell_4$};
    \draw[fill=linkblue!12,draw=linkblue] (0,-.51) rectangle (6.3,.15)
      node[midway] {$0.35$};
    \draw[fill=linkblue!12,draw=linkblue] (0,-1.68) rectangle (3.6,-1.02)
      node[midway] {$0.20$};
    \draw[fill=plus!12,draw=plus] (3.6,-1.68) rectangle (5.4,-1.02)
      node[midway] {$0.10$};
    \draw[densely dashed,black!60] (6.3,-.51)--(6.3,-2.04);
    \draw[<->,>=Stealth] (5.4,-1.35)--(6.3,-1.35);
    \node[font=\footnotesize] at (5.85,-.93) {$0.05$};
    \node[font=\footnotesize,text=plus] at (4.5,-2.1) {Entire bank};
    \node at (3.05,-3.4) {(b) A closed comparison};
  \end{scope}
\end{tikzpicture}
\caption{The four horizontal edges form a perfect matching. Buyer $1$ still compares
titles $\ell_1$ and $\ell_2$. She need never compare against $\ell_4$ again, since even giving
it the entire bank leaves it $0.05$ behind $\ell_1$. This holds whoever receives $\ell_1$.}
\label{fig:state}
\end{figure}

\paragraph{Payments and divisions.}
Suppose the buyers agree on the value of every piece of the bank, normalized
to one. They can still disagree about the existing bundles. Choose a matching
maximizing the sum of their values for the bundles they receive. There are
nonnegative subsidies $p_\ell$ that make each matched title a favorite among the
open titles. By the invariant and Lemma~\ref{lem:raise}, we can take $P=\sum_\ell p_\ell<1$.
Give each title $\ell$ a grant worth

$$
                       p_\ell+\frac{1-P}{k}.
$$

\noindent The common addition changes no comparison. This finishes the allocation.

When buyers disagree, normalize the bank to one in each measure that values it
positively. One buyer cuts the grants, leaving a small tail, and the others check them. An edge whose use would reduce the matching's value by $h$ can be
given slack $h/k$ in the subsidy inequalities. We can do this \emph{simultaneously} for all
edges of loss at least $h$ (Lemma~\ref{lem:raise}). If the readings agree to sufficient
accuracy and the subsidies fit, the slack exceeds the value of the tail and we close
all these comparisons. If a reading differs too much, two buyers disagree about
the same piece. We use this discrepancy to divide the population into groups and
give each group its own bank. Each buyer with positive bank value then has a title in her group that beats
every outside rival even if that rival receives its group's entire bank.

A division of $k$ buyers with $s$ outside the largest group costs $O(k^2s)$ queries,
apart from comparisons charged separately. For example, dividing $12$ buyers into
groups of $7,3,2$ decreases the sum of cubes of the group sizes by

$$
         12^3-7^3-3^3-2^3=1350\ \ge\ 12^2\cdot 5.
$$

\noindent If we next divide the group of $7$, its $7^3$ cancels when we add the two
decreases. Lemma~\ref{lem:cube} shows that this pays for the entire tree of divisions.

\paragraph{Getting many closures per payment.}
Call a title \emph{heavy} if at least $d$ buyers still compare against it, where the threshold
$d$ depends on the level of the recursion. We would like to try several ways of
allocating a small piece and choose one that makes $\Omega(d)$ comparisons payable.
A \emph{trial} reserves part of the bank and runs the protocol on it. Within a group of
buyers connected by heavy titles, one representative can make cuts for the group.
The caller checks the proposed allocation before committing any cake. Two
difficulties arise.

\emph{Private prices.}
Even when buyers use the same measure on the reserved cake, they need not agree
about their old bundles. Reading the entire table of old values in each trial would
lose the saving. Appendix~\ref{sec:D} represents the shortfalls by intervals in the
representative's measure. An error large enough to invalidate this representation
itself gives a set of comparisons we can pay to close.

\emph{Choosing a placement.}
Suppose we move a piece from title $h$ to title $j$. How can we tell whether two buyers
at $j$ agree about its value? Join the buyers by a path that avoids both $j$ and $h$,
then close the cycle through $j$. Take the alternating sum of the values on the
cycle. Each subsidy occurs once with each sign and cancels. The \emph{change} in this
sum is exactly the difference between the two buyers' values for the piece.
If every edge on the cycle belongs to a nearly optimal matching in both placements,
both sums are small. Thus a large disagreement makes at least one edge of the cycle expensive to force in one of the two placements.

A \emph{path certificate} keeps just $O(k)$ edges and preserves connectivity after any two
titles are removed. By counting which certificates survive the different placements
we can make progress even if a payment closes few comparisons. Section~\ref{sec:3.3}
makes this counting argument precise. Section~\ref{sec:3.4} accounts for discarded trials
as well. For a fixed $b$, there are at most $2b^3$ calls to the next level per trial, while the scale for
the number of edges decreases by a factor of $b^5$. The resulting factor $2/b^2$
leaves room for the work of checking a trial when it returns.

\subsection{Further related work}\label{intro:related}

\paragraph{Query models and lower bounds.}
Procaccia~\cite{Proc} obtained the quadratic lower bound by redistributing value
between consecutive query points. Our lower bound builds on unpublished notes
by Mackenzie~\cite{MackenzieNotes} and on the observation of Cai, Malik, Mani and
Ramakrishnan~\cite[Lemma~A.1]{CaiMalikManiRamakrishnan2018} that identical valuations constrain where a protocol
can put the boundaries of two buyers' pieces. Lemma~\ref{lb:ties} derives the constraint
from a tie in just one buyer's valuation.

We allow a bundle to contain arbitrarily many intervals. If each buyer must receive
one interval, Stromquist~\cite{Str} showed that no finite protocol always finds an envy-free
allocation for $n\ge3$. For connected $\varepsilon$-envy-free allocations, Hollender and
Rubinstein~\cite{HR} gave a protocol for four buyers using
$\operatorname{poly}(\log(1/\varepsilon))$ queries. Mackenzie and Suzuki~\cite{MSC} study other fixed
numbers of buyers.

\paragraph{Techniques.}
The Selfridge--Conway protocol already leaves trimmings to be divided after a partial
envy-free allocation~\cite{BT}. Ye and Bai~\cite{YB} track a bundle as it changes hands.
Aziz~\cite[Lemma~4]{Aziz2026} shows how domination follows the bundle.

Supporting prices come from the dual of the assignment problem, as in the
assignment game of Shapley and Shubik~\cite{SS}. Halpern and Shah~\cite{HS19} and
Brustle, Dippel, Narayan, Suzuki and Vetta~\cite{BD} use them to make allocations
envy-free with subsidies.

Aziz~\cite[Lemmas~10--11]{Aziz2026} adapted the fractional rounding of Alon and Graur~\cite{AG}
to cut shares that approximate prescribed proportions in every buyer's measure.
Section~\ref{sec:A.4} uses his construction to preserve several moments at once.
One way to assign whole cells is to sort fractions by decreasing price and match
cells to unit bins, following Shmoys and Tardos~\cite{ST}. Lemma~\ref{res:I.3} uses the
forest rounding of Barman and Krishnamurthy~\cite{ref6}.

For matching-covered bipartite graphs, Edmonds, Lov\'asz and
Pulleyblank~\cite{ELP} give a decomposition into braces along \emph{tight cuts}, cuts crossed
exactly once by every perfect matching. Our graph argument asks which paths
survive the deletion of two titles.

\paragraph{Organization.}
Section~\ref{sec:2} fixes the model and proves the basic tools.
Section~\ref{sec:3} gives the protocol and the query bound. The appendices give the
full construction. Section~\ref{sec:4} proves the lower bound independently.
Section~\ref{sec:5} describes the collaboration on the upper bound.

\section{Model and basic tools}\label{sec:2}

\subsection{Cake cutting in the Robertson--Webb model}\label{sec:model}

The cake is the interval $[0,1]$. Each buyer $i\in[n]$ has a valuation $V_i$, a finite
nonnegative nonatomic Borel measure on $[0,1]$. A \emph{piece} is a finite union of
intervals. A \emph{complete allocation} partitions the cake into pieces $X_1,\ldots,X_n$,
giving buyer $i$ the bundle $X_i$. Endpoints have value zero, so we assign them
by a fixed convention. An allocation is \emph{envy-free} if

$$
              V_i(X_i)\ge V_i(X_j)\qquad\text{for all }i,j\in[n].
$$

\noindent A partial allocation leaves some cake unallocated. We call this residue the \emph{bank} $B$.

\paragraph{Queries.}
An evaluation query $\operatorname{Eval}_i(x,y)$ returns $V_i([x,y])$. A cut query
$\operatorname{Cut}_i(x,t)$, for $0\le t\le V_i([x,1])$, returns some $y\ge x$ with $V_i([x,y])=t$.
Such a point exists by nonatomicity. Where $V_i$ vanishes on an interval, there
may be many legal answers. The protocol must work for \emph{every} choice. Each
query addresses one buyer and costs one unit. Arithmetic and finite searches
are free. We break ties in these searches deterministically.

\paragraph{Ordered pieces.}
To cut a prefix from a disconnected bank, keep a \emph{chart} listing its disjoint
intervals in order, with the buyer's value of each. If the target equals a partial
sum, use the corresponding endpoint, taking the starting point for a zero target.
Otherwise it falls strictly between two successive sums. Cut the difference from
the smaller sum starting at the left endpoint of the intervening interval. Every
legal reply lies inside it. Reuse that reply for the same buyer, chart and target.
It takes at most one new cut. Each additional buyer who knows the component
values can read the new endpoint with one evaluation.

For example, suppose the three components have values $0.2$, $0$ and $0.5$.
A prefix of value $0.2$ can end at the first component's right endpoint. For a
prefix of value $0.3$ we ask the buyer to cut off $0.1$ starting at the left endpoint
of the third component.

\subsection{Labels, comparisons, and domination}\label{sec:domination}

A \emph{population} of $k$ buyers, initially all $n$, has $k$ bundles and a bank $B$. Each
bundle carries a permanent label $\ell$, its \emph{title}. Cake added to a title stays there
even when the holder changes. An edge $i\ell$ of the bipartite \emph{comparison graph} $G$
is an \emph{open comparison}. Buyer $i$ must still compare her eventual bundle with
that of title $\ell$. Write $N(i)$ for her open titles and $A_{i\ell}$ for her value of the
cake at $\ell$.

A perfect matching $M$ assigns each buyer $i$ a different open title $M(i)$. Her
\emph{shortfall} is the amount by which she prefers her favorite open title to $M(i)$,

$$
                e_i(M)=\max_{\ell\in N(i)} A_{i\ell}-A_{i,M(i)}.
$$

\begin{definition}[Closing a comparison]\label{def:guard}
Let $B_\ell$ contain all the cake that can still be added to title $\ell$.
Buyer $i$ can \emph{close} the comparison $i\ell$ if another title $w$ that remains open for her
satisfies

$$
                      A_{iw}\ge A_{i\ell}+V_i(B_\ell).
$$

\noindent We call $w$ a \emph{witness}. A strict inequality gives a \emph{guard}.
\end{definition}

Usually $B_\ell=B$. A \emph{division} splits the population into groups, each keeping
its own titles and receiving its own bank. To close a comparison against a title
in another group, take $B_\ell$ to be that group's bank. The protocol requires strict
guards for buyers with positive bank value. A buyer who values her bank at zero
can keep an exact favorite.

\begin{lemma}[Domination, following Aziz and Mackenzie~\cite{ref2}]\label{lem:domination}
Suppose every closed comparison has a witness. If every buyer receives a title
she weakly prefers in the final allocation to all her open titles, the allocation
is envy-free.
\end{lemma}

\begin{proof}
Fix a buyer $i$ and a comparison $i\ell$ closed with witness $w$. Let $F_j$ be the final
bundle of title $j$. Using the values at the time of closure, we have

$$
        V_i(F_\ell)\le A_{i\ell}+V_i(B_\ell)\le A_{iw}\le V_i(F_w).
$$

\noindent If $w$ is still open we are done. Otherwise follow its own witness. Closure times
strictly increase along this chain, so it ends at an open title. Buyer $i$ weakly
prefers her assigned title to that title and hence to $\ell$.
\end{proof}

\newpage
\subsection{Supporting prices and assignment loss}\label{sec:prices}

Suppose the entries of a real table $a$ give the scores of the open titles in each
buyer's row. For a perfect matching $M$ put

$$
          a(M)=\sum_i a_{i,M(i)},\qquad W(a)=\max_M a(M).
$$

\noindent A price $p_\ell$ is a subsidy added to title $\ell$ in every row. The prices \emph{support} $M$
if each buyer weakly prefers her matched title after the subsidies are added.

\begin{lemma}[Supporting prices~\cite{HS19}]\label{lem:prices}
Every optimal matching $M$ has a componentwise least nonnegative vector $p$ of
supporting prices. Its smallest coordinate is zero. For every open edge $i\ell$ the
\emph{slack}

$$
           s_{i\ell}=a_{i,M(i)}+p_{M(i)}-a_{i\ell}-p_\ell
$$

\noindent is nonnegative, and for every perfect matching $M'$ we have
$\sum_i s_{i,M'(i)}=W(a)-a(M')$.
\end{lemma}

\begin{proof}
Put an arc $M(i)\to\ell$ of weight $a_{i\ell}-a_{i,M(i)}$ at every open edge $i\ell$.
There is no positive cycle, since rotating the assignment along one would improve
$M$. Take $p_j$ to be the maximum weight of a simple path starting at $j$, allowing
the empty path. Prepending the arc $M(i)\to\ell$ to a maximizing path from $\ell$
and deleting any cycle shows that $p_{M(i)}\ge a_{i\ell}-a_{i,M(i)}+p_\ell$.

Conversely, summing the support inequalities along any path shows that every
nonnegative supporting vector dominates $p$. Its minimum is zero, since otherwise
we could subtract the minimum throughout. Summing slacks along $M'$ cancels
the prices, as each title occurs once in each matching.
\end{proof}

The \emph{forcing loss} of $i\ell$ is $W(a)-\max_{M':M'(i)=\ell}a(M')$, taken to be $+\infty$
if no such matching exists. Thus the slack of an edge is at most its forcing loss.
The two quantities can differ even for two buyers.

For example, let the rows of $a$ be $(4,1)$ and $(4,3)$. The diagonal matching
scores $7$ and the other matching scores $5$. Both off-diagonal edges have forcing
loss $2$. The least supporting prices $(0,1)$ leave the second buyer indifferent.
Can we make \emph{both} buyers strictly prefer their matched title? Prices $(0,2)$
give each a lead of $1$. The following lemma gives the same guarantee of
a $1/k$ fraction of the loss threshold for any number of buyers.

\begin{lemma}[Price bound and forcing slack]\label{lem:raise}
Suppose some perfect matching has all shortfalls at most $t$. For an optimal
matching, each shortfall and each coordinate of the least supporting vector is at most
$kt$. Its coordinates sum to at most $k^2t$. For any $h>0$ there are nonnegative supporting prices
of sum at most $k^2(t+h/k)$ giving slack at least $h/k$ on every edge of forcing
loss at least $h$.
\end{lemma}

\begin{proof}
The sum of the shortfalls is the sum of the row maxima less the matching score.
An optimal matching therefore has total shortfall at most $kt$. Each arc of a
simple path gains at most the corresponding buyer's shortfall, and the buyers on
the path are distinct. Lemma~\ref{lem:prices} gives the price bound.

Raise every entry of forcing loss at least $h$ by $h/k$. Any matching using a raised
entry started at least $h$ below optimum and gains at most $h$ altogether. Thus the
original optimum remains optimal. The given matching now has shortfalls at most
$t+h/k$. Take the least supporting prices for the optimum in the raised table.
Restoring the old entries leaves at least $h/k$ slack on each designated edge.
\end{proof}

\subsection{Matching-covered graphs and certificates}\label{sec:certificates}

A bipartite graph with a perfect matching is \emph{matching-covered}, or \emph{elementary},
if it is connected and every edge belongs to a perfect matching~\cite[Chapter~4]{LP}. Contract a
perfect matching $M$ and direct each edge $i\ell$ from $M(i)$ to $\ell$, as in the proof of
Lemma~\ref{lem:prices}. An edge belongs to a perfect matching precisely when its arc
stays within a strongly connected component. Indeed, the symmetric difference
of two perfect matchings is a union of alternating cycles. Conversely, rotating $M$
along a directed cycle produces a matching through its arcs. Matched edges give
loops. Thus $G$ is elementary precisely when its contraction is strongly connected.
If there are several components, Section~\ref{sec:A.1} shows how to divide along them.

In comparing two placements of a piece, we will need a path between two buyers
that avoids both possible destinations. We can keep the same small set of edges
for all choices of the two titles.

\begin{definition}[Path certificate]\label{def:cert}
Give each title $\ell$ a distinct indeterminate $t_\ell$. Over the field of rational functions
in these indeterminates, give each buyer $i$ a polynomial $f_i$ of degree at most two
with unknown coefficients and each title $\ell$ an unknown $y_\ell$. A \emph{path certificate}
is a basis of the equations

$$
                 f_i(t_\ell)=y_\ell\qquad (i\ell\in G)
$$

\noindent whose edges contain a perfect matching.
\end{definition}

The equations of a perfect matching are independent in the title coordinates,
so they extend to a basis. There are $4k$ unknowns, hence at most $4k$ edges in
a certificate. Section~\ref{sec:3.3(a)} proves that a certificate preserves the components
of $G$ after any two titles are removed. A quadratic can vanish at both removed
titles and be nonzero at all others.

There are at most $\exp(O(k\log k))$ certificates, enumerable without queries.
Deleting edges may lower the rank, turning an independent set into a basis.
Section~\ref{sec:3.3(b)} therefore counts all independent sets containing a perfect
matching, giving larger sets more weight.

\subsection{The cubic potential}\label{sec:cube}

\begin{lemma}[Cubic potential]\label{lem:cube}
A division of $k$ buyers leaves continuing groups of sizes $k_1,\ldots,k_m$ with
$\sum_a k_a\le k$. Let $s=k-\max_a k_a$ be the number outside a largest continuing
group, taking $s=k$ if none continues. Then

$$
                    k^3-\sum_a k_a^3\ge k^2s.
$$
\end{lemma}

\begin{proof}
Every $k_a$ is at most $k-s$. Hence $\sum_a k_a^3\le (k-s)^2\sum_a k_a\le k(k-s)^2$
and $k^3-k(k-s)^2=ks(2k-s)\ge k^2s$.
\end{proof}

\begin{corollary}\label{cor:tree}
Over any tree of divisions starting with $n$ buyers, the sum of $k^2s$ is at most $n^3$.
\end{corollary}

\begin{proof}
Sum Lemma~\ref{lem:cube} over the internal nodes. Each nonroot internal node
contributes its cube once with each sign. The remaining terms are the cube of
the root size less the sum of the cubes of the leaf sizes.
\end{proof}

The cost of a proper division is $O(k^2s+ke_+)$, where $e_+$ counts certain
comparisons closed permanently at that division (Section~\ref{sec:3.5}).
The corollary pays for the first term. Each of the original $n^2$ comparisons
contributes at most $n$ to the sum of the second terms.

\makeatletter
\@addtoreset{theorem}{subsection}
\makeatother
\renewcommand{\thetheorem}{\thesubsection.\arabic{theorem}}
\renewcommand{\theHtheorem}{\theHsubsection.\arabic{theorem}}
\section{The cubic protocol}\label{sec:3}

We now give the protocol $U$ of Theorem~\ref{thm:upper}. Section~\ref{sec:3.1}
describes a single payment. Sections~\ref{sec:3.2} and~\ref{sec:3.3} show how to
choose what to pay for. We prove termination and correctness in
Section~\ref{sec:3.4} and count queries in Section~\ref{sec:3.5}.

\subsection{The allocation invariant and payments}\label{sec:3.1}
We use the comparison graph $G$, titles and bank $B$ of Section~\ref{sec:domination}.
For each open edge $i\ell$, let $A_{i\ell}$ be the score of the existing bundle at title
$\ell$ in row $i$. Write $v_i$ for the measure used for that row on the bank. In an
actual allocation these are the buyer's own values in the units of the call.
A tentative allocation can use a representative's measure on the bank and scores
for the existing holdings supplied by its caller. Giving piece $Y_\ell$ to title $\ell$
changes the score to $A_{i\ell}+v_i(Y_\ell)$.

Each invocation starts with a matching of shortfall at most $\tau_0 v_i(B)$ in every row with positive
bank value. The \emph{entrance tolerance} is $\tau_0=(1000k)^{-T}<k^{-3}$, with the absolute exponent $T\ge 3$
chosen in Section~\ref{sec:G.2}. A row with zero bank value starts with an exact favorite.

Every committed closure for a positive buyer requires the strict guard of
Definition~\ref{def:guard}. At a division this guard must allow the outside title
to receive its entire new bank.

A matching computation can provisionally \emph{prune} an edge that belongs to no perfect matching.
If that edge lacks a guard, it remains a comparison to check. A verified continuation commits
only witnessed deletions. In a component division, the pruned edges cross between the parts, and
the division guards every such rival. A completion checks all comparisons still owed. Section~\ref{sec:certificates}
gives the component characterization.

\paragraph{Paying for a numerical comparison.}
Suppose all buyers are positive on $B$. Divide each row and its measure by
its value for $B$ and choose a maximum-score matching.
To close all edges of forcing loss at least $h>0$, use the supporting subsidies of
Lemma~\ref{lem:raise}. They leave slack at least $h/k$ on each such edge. If the
entrance matching has shortfalls at most $t$, the subsidies total at most
$k^2(t+h/k)$. We will often use the looser bound $k^3(t+h/k)$.

Aziz, Lu, Mackenzie and Suzuki~\cite[Theorem~3.2]{ALMS} use cake to pay
envy-eliminating subsidies. We ask the other buyers to check the grants, as in
the randomized protocol of Mackenzie and Suzuki~\cite[Section~5.4]{MackenzieSuzuki2026}.

The protocol tests a payment once it has verified that its subsidies fit in one quarter of the cake
available for payment. It asks a reference buyer to cut each title a grant worth its subsidy plus a
common amount, leaving a small positive remainder, the \emph{tail}. Each buyer values the grants at her
open titles and the tail. If these readings are close enough to the reference readings, the matched
title leads each designated rival by more than $30$ times her value of the tail. The test also bounds
the renewed shortfall by any prescribed positive fraction of the tail's value. Otherwise two buyers
have measurably different normalized values for a grant or for the tail. The protocol restores the
holdings from before the test and uses the discrepant piece to separate the buyers. Lemma~\ref{res:A.3}
gives the thresholds and the query cost. A trial may pay from a reserve carved out of its bank. In
that case Appendix~\ref{sec:G} converts the measurement to the cake available for division.

Using a disagreement on part of the bank to divide the population is the idea
behind the Discrepancy protocol of Aziz and Mackenzie~\cite[Section~3.4 of the full version]{ref2}.

If every row uses the same known normalized measure on $B$, we can pay without testing
the grant values. Replace the entrance matching by a maximum-score matching of the unraised
table and take its minimum subsidies, with total $P\le k^3\tau_0<1$. Give title $l$ a grant of value
$p_l+(1-P)/k$ in the common measure. Each matched title is then an exact favorite, even when
buyers differ in their values for the existing bundles. Section~\ref{sec:3.2} uses this allocation after assigning
one buyer's measure to several rows.

All cuts on a disconnected bank use the ordered charts of Section~\ref{sec:model}.

\subsection{Trying a placement and checking its return}\label{sec:3.2}
A trial lets one buyer make cuts for a group. If the other buyers disagree with her when they
check those cuts, the protocol must still have unspent cake on which to act on the disagreement.

Call an invocation \emph{genuine} if it acts on the population's actual bank in the buyers' own
valuations. To test a placement, the invocation reserves a piece of that bank, the \emph{working slot}, and
calls the protocol on it. This recursive call is \emph{enclosed}. The rows retain their buyers, scores for old
holdings and open comparisons. On the working slot, several rows may use one buyer's measure.
That buyer is their \emph{reader}, and the rows that use her measure form a \emph{class}. A title is \emph{private} to a
class if all its open neighbors lie in that class. Titles with neighbors in more than one class are
\emph{public}. A trial's guarantees refer to its own incoming measures. The enclosing invocation checks
the result in its incoming measures before accepting it.

A trial can finish the allocation (a \emph{completion}), return a smaller tail and the comparisons it
closed (a \emph{continuation}), or provide evidence and unspent cake for separating buyers (a \emph{division}). Its
proposed division can be checked before any grants are committed.

\subsubsection{Choosing the scale and stopping a trial}\label{sec:3.2(a)}
We reduce the number of readers as long as many open incidences remain. A \emph{phase} starts with $K$
buyers. After a division, a child of size greater than $K/2$, if one exists, continues the phase. Each
other positive child starts a new phase. Thus its current size $k$ satisfies $K/2<k\le K$. At level $j$, $T_j$
sets the scale, $A_j$ determines how large the open graph must be, $d_j$ is the degree that makes a title
heavy, and $m_j$ sets the stock size for the next level. Write $H$ for the number of dense levels. For
the fixed branching parameter $b=128$ set
$$
 H=\max\{1,\lceil\log_b\log(2K)\rceil\},\quad T_j=b^{5j},\quad
 A_j=K^2/T_j,\quad d_j=\lfloor K/T_j\rfloor,\quad m_j=\lceil K/T_j\rceil.
$$
At index zero the formulas give $A_0=K^2$ and $m_0=K$. The dense levels are $1,\ldots,H$. At a genuine
entrance use the first level $j$ at which the graph has more than $500A_j$ edges. If none qualifies, use
the sparse level $H+1$. Enclosed calls go one level deeper.

At level $j$, a title is \emph{heavy} if its degree is at least $d_j$. The heavy titles and their neighboring
buyers form a subgraph whose connected components are the \emph{heavy components}.
We \emph{retain} a component if some buyer in it has more than $100K/T_j$ heavy neighbors.
Each retained component receives one designated reader, so its heavy titles are private to
that reader's class. Other components keep their incoming readers. A trial fixes these choices
at its entrance. The degree test gives us a buyer with many possible destinations for a piece.
It also ensures that an unretained component can never acquire a retained descendant by
deleting edges at this cutoff.

Since $H=O(1+\log\log(2K))$ and $T_H=O((\log(2K))^5)$, we can fix a population cutoff $K_0$
such that for every $K\ge K_0$ and every dense level,
$$
 d_H\ge K^{4/5},\qquad K/d_j\le d_j/10^4,\qquad
 C_* K/d_j^2+1/(2K^2)\le K^{-1/2}.
$$
Here $C_*$ dominates the constants in Section~\ref{sec:3.3}'s certificate estimates. The $K^{1+o(1)}$ boundary
readings of Appendix~\ref{sec:H} fit $A_H$, and Appendix~\ref{sec:B}'s large-population estimates apply throughout
$K/2<k\le K$. Below the cutoff set $H=0$ and use the last level with $m=k$.

\paragraph{The protocol in order.}
First evaluate the entire cake in every buyer's measure. If all totals vanish,
give the cake to one buyer. Otherwise give zero-total buyers empty bundles and start the positive
buyers with empty holdings, the complete graph, a fixed matching and the full interval as bank.

For a trial, save the entrance holdings, matching, open graph and bank before either layout. A
proposed division records the unspent cake and any prior promises on it in a form specified in
Section~\ref{sec:3.2(b)}. Each invocation follows the steps below.

\begin{enumerate}
\item A graph is \emph{elementary} if it is connected and every edge occurs in a perfect matching~\cite[Chapter~4]{LP}. Use
the completion or division in Sections~\ref{sec:A.1}--\ref{sec:A.2} for a singleton, a bank with buyers of zero
value on it, or a graph that fails this condition. If a common reader is known, use the exact
allocation in Section~\ref{sec:3.1}. Otherwise choose the scale as above.

\item Designate the readers of the heavy components as above. A genuine invocation prices its
old holdings individually. An enclosed invocation has individual fixed scores even where
a common reader now values new cake. For the working slot, Appendix~\ref{sec:D} represents old
scores at private titles by a common title term and a buyer term, with selected individual
corrections. Keep the individual entrance numbers for the return check. These private prices
come with an error bound. When that error is large, Lemma~\ref{res:D.1} supplies an immediate
payment test on edges of total weight greater than $1/8$, weighting each by the reciprocal of
its title degree.

\item Cut a supply of paired pieces and value them in every incoming measure. At dense level $j$
use $m=\min\{k,m_{j-1}\}$ pairs. This gives $k$ pairs at level one and $m_{j-1}$ at later dense levels,
and in either case at least $b^5d_j/2$ pairs above the population cutoff. At the last level use $m_H$
pairs, or $k$ below the cutoff. Reserve cake for checking and paying for the trial. The readings
determine at most two \emph{layouts}, each specifying the pieces at the titles, the child's working
slot and the reserve. Both layouts use the saved entrance. Their working slots are disjoint so
that pieces cut in one layout can still be used intact in the other. Sections~\ref{sec:F.2} and~\ref{sec:F.4} convert
scores to the child's units and supply a matching at the entrance tolerance, or obtain an
outcome from a preliminary test.

\item At the last level all buyers use one reader. Complete the slot by the common-reader
allocation in Section~\ref{sec:3.1}. At a dense level $j$, run successive children in the slot, letting
each child finish its own checks. A completion or division ends the layout immediately.
After a continuation, keep the child's ordered record, matching and tail. Compare the
resulting graph with this trial's entrance graph.

\emph{Local stopping rule.} End the layout after $b^3$ children, or earlier if the graph has at
most $500A_j$ edges, has lost at least $A_H$ edges, or has changed its heavy structure at
level $j$. The structure records the heavy titles, the buyer and title sets of their components,
and which components are retained. If none of these tests stops the layout, run the next
child on the returned tail.

Use only the graph returned by the child. The child may have examined several
different graphs before selecting its return. An unwitnessed edge pruned for a matching
test remains an open comparison as in Section~\ref{sec:3.1}.

\item Check the stopped layouts in the invocation's incoming measures. Reconstruct the
grants, including the individual holdings represented inside the trial by a common reader.
Test all relevant comparisons on the full entrance graph. Use the tests of Section~\ref{sec:F.5} in their
stated order. A discrepancy on the saved bank can give a division immediately. A significant
remaining child bank allows the trial to settle its reserve and carry up the child's verified
result. Section~\ref{sec:F.1} explains how to check the witnesses for the entire list.

If the child's remaining bank is small, the check asks whether a discrepancy can fund a local
payment. With two pieces whose relative values differ, exchange them at two titles chosen
by Proposition~\ref{res:3.3.4} at a dense level, or by Lemma~\ref{res:C.5} at the last level. An error in private
prices invokes Lemma~\ref{res:D.1}. The other possible source of funding is a failed calibration test
from Lemma~\ref{res:C.3} or a single movable piece at a genuine dense entrance. The former gives
a measured division. For the latter Section~\ref{sec:E.4} and the funding calculation in Section~\ref{sec:F.5}
supply the choices and budgets for Proposition~\ref{res:3.3.5}. The two layouts ensure that the needed
pieces are intact in at least one.

If the discrepancy is absent or below the funding threshold, use the reserve. Depending on
the recorded stock, Section~\ref{sec:F.4} uses pairs with comparable differences, a threshold test with
an almost indifferent second title, or cycles of buyers who distinguish the pieces. Section~\ref{sec:F.5}
verifies the resulting losses. If the preliminary readings required a fixed placement, the
reserve test yields a null or measured division instead. Throughout these cases a failed
payment yields a measured division on its saved account.

\item An enclosed invocation passes its selected result upward for checking. At a genuine
return, adopt a continuation on its physical tail, implement a division and continue on
its children, or finish with the completed assignment. The protocol commits to separate
physical subproblems only after a genuine division has been verified.
\end{enumerate}

\paragraph{Why the parent can wait.}
The stopping conditions are needed when the parent \emph{starts another child}.
At every child entrance the parent has lost fewer than $A_H$ edges since its own
entrance and still has the same heavy components and retained classes at its cutoff.
Thus an enclosed level $j\le H$ starts with more than $500A_{j-1}-A_H>500A_j$ edges.
It also inherits the parent's private titles with their common readers.
While this child runs, deleting edges can only shrink the set of readers at a private
title. Even if the title ceases to be heavy at the parent's cutoff, the child can finish with
its assigned readers. The parent will see the change before it can start another child.
Section~\ref{sec:H.2} uses the same bound on losses between consecutive entrances.

With at most $2b^3$ children per call, a direct entrance creates at most
$(1+2b^3)^{H+1}=(\log(2K))^{O(1)}$ calls. This bounds the number of charts before using any
precision estimate.

\subsubsection{What the check guarantees}\label{sec:3.2(b)}
A division records what cake each title may still receive. Its \emph{unspent account} consists of the
fixed holdings, their matching, and the remaining chart $E$, including any promised refunds. A
nonnegative step function $g_l$ on $E$ promises title $l$ the value $\int_E g_l\,dv_i$ in row $i$. The \emph{effective bank} left
in that row has measure $r\,dv_i$, where $r=1-\sum_l g_l$.

There are three ways to divide this account. In a \emph{graph division}, guarded deletions separate
the feasible matching graph into components. In a \emph{null division}, some buyers value the effective
bank at zero. To \emph{freeze} them, fix their assignments to current favorite titles and continue only
on the positive buyers. Their assigned titles are the frozen titles. A \emph{measured division} has a step
function $Q:E\to[0,1]$ whose normalized means in $r\,dv_i$ differ for two positive buyers. Choose a
gap between consecutive means. Tilting the fractional allocation rates by $Q$ minus a value in that
gap benefits the high-mean buyers on one side and the low-mean buyers on the other. Lemma~\ref{res:A.1}
gives the resulting positive margin between the parts. Appendix~\ref{sec:B} converts a genuine fractional
division into disjoint physical grants and child banks meeting the entrance tolerance with all
outside rivals guarded. Section~\ref{sec:B.5} charges this construction to buyers leaving the largest positive
child and to newly closed comparisons.

\begin{proposition}[Verified returns]\label{res:3.2.1}
Consider an invocation with its recorded bank, open graph, fixed
holdings and an entrance matching at the required tolerance. Suppose the fixed scores on the open edges are
stored or computable from the records. Each invocation produces one of the following outcomes with respect
to its incoming measures.
\normalfont
\begin{enumerate}
\item A completion allocates the whole input bank and matches every buyer to an exact open favorite.
\item A continuation has a positive physical tail, a matching at the renewed entrance tolerance
and an ordered list of certified deletions. In the restored table, the final matched title of a
positive row leads each individually listed rival by strictly more than her value of the whole
remaining tail.
\item A graph, null or measured division returns its unspent account. Against every required rival,
the matching has the prescribed shortfall in effective-bank units and an exact favorite for each
null row. The effective-bank density $r$ is bounded below by a fixed inverse power of $1000k$.
On a measured return the separation in its own units also has an absolute inverse-power
lower bound. At most $2H+O(1)$ titles carry refunds attached to particular cut pieces.
\end{enumerate}
A dense continuation either certifies a local payment or keeps one layout's entire list of
child continuations. In the latter case the list has length $b^3$ or its final graph satisfies
one of the current trial's stopping conditions.
\end{proposition}

\begin{proof}
Induct backward on the scale. For every modeled row, record the member of its class
whose incoming measure supplies that row on the working slot. Substitution uses the designated
member's measure, and an unchanged row can supply its own. Normalization on the slot
preserves null sets and conditional means there. Lemma~\ref{res:C.5} completes and checks both slots at
the last scale. At an earlier scale, Sections~\ref{sec:G.1} and~\ref{sec:F.2} put each child at its entrance tolerance by
shifting subsidies and converting holdings. Apply the induction hypothesis. Grants made after a
deletion draw only on its then-remaining tail, so Section~\ref{sec:F.1} can follow its witness through later
rematchings. Section~\ref{sec:F.5} checks both stopped slots against the parent's entrance graph. For a
significant child tail, Section~\ref{sec:G.3} settles the reserve and restores the same statistic or witnessed list.
The other exits in step~5 verify a new result on physical cake at this scale. Section~\ref{sec:G.4} supplies the
uniform shortfall, density and separation bounds.

If the check keeps a list of continuations, it preserves the graph on which the layout stopped.
A list shorter than $b^3$ therefore still certifies the change that ended the layout in step~4.
If the check replaces the list, the replacement supplies its own verified outcome.
\end{proof}

\numberwithin{equation}{subsection}
\subsection{Choosing where a disagreement will close comparisons}\label{sec:3.3}

With many pairs of pieces whose relative values differ across buyers, Lemma~\ref{res:C.2} and Appendix~\ref{sec:E}
use thresholds or disjoint cycles to close many comparisons. With a single pair, we can still
choose the two titles that receive its pieces. An exchange adds the value difference at one title and
subtracts it at the other. We compute the candidate scores from recorded readings and test only
the selected exchange. We also treat the case of a single movable piece.

At a fixed dense level $a$, write $t=T_a$ and $d=\lfloor K/t\rfloor$.
There are at most $Kd$ incidences at light titles. In unretained heavy components,
each buyer has at most $100K/t$ heavy neighbors, giving at most $100K^2/t$
more incidences. Since every dense entrance has more than $500K^2/t$ edges by
Section~\ref{sec:3.2(a)}, at least one component is retained. Its buyer set $\mathcal R$
contains a buyer with more than $100K/t$ heavy neighbors.

The reader classes are nested across a parent and its child. At the child's entrance
each retained component of the parent is still intact and retained at the parent's
cutoff. Lowering the cutoff preserves all its heavy titles and connects its buyers
inside a single component. Since the parent component is still retained, some buyer
in it meets the parent's degree test at this entrance. She also meets the child's weaker
test. Thus the child keeps each inherited class together, possibly merging it with others.
At the last level all rows use one reader.

\paragraph{What a pair of placements can reveal.}
Compare two placements differing only at titles $j,h$. A
cycle through $j$ that avoids $h$ isolates the change at $j$. Alternately add and subtract scores around
that cycle. Row constants and title subsidies cancel. If every edge on the cycle belongs to a nearly
optimal assignment in both placements, their alternating sums can change only a little. Thus the
two buyers meeting $j$ on that cycle must assign nearly the same value to the change. To close
the cycle at $j$ we need a return path avoiding $j$ itself and also $h$, where the opposite change
could cancel the first. We want one set of paths to work for every choice of these titles.

\subsubsection{Paths that survive two deletions}\label{sec:3.3(a)}

Recall the path certificate of Definition~\ref{def:cert}. Its equations
$f_i(t_l)=y_l$ let us disregard the two titles involved in a change of placement.

\begin{lemma}[Preserving paths]\label{res:3.3.1}
A path certificate $\mathcal B$ contains at most $4k$ edges. For every set $S$ of at
most two titles, $\mathcal B-S$ and $G-S$ have the same connected components.
\end{lemma}
\begin{proof}
There are $3k$ polynomial coefficients and $k$ title variables. Suppose an edge of $G-S$ joins
two components of $\mathcal B-S$. Take $p(x)=\prod_{h\in S}(x-t_h)$. On the component of $\mathcal B-S$ containing the
edge's buyer, set $f_i=p$ and $y_l=p(t_l)$. Use zero on the other components and at the removed
titles. Every basis equation holds, including those at $S$, because $p$ vanishes there. Yet the crossing
edge fails its equation, which should follow from the basis. This proves the claim.
\end{proof}

\begin{lemma}[Eligible titles with surviving paths]\label{res:3.3.2}
Among $p$ titles incident to one buyer $r$ of an
elementary graph on $k$ buyers and $k$ titles, some set $X$ has size at least $p^2/(p+4k)$ and deleting any subset
of $X$ leaves the graph connected.
\end{lemma}
\begin{proof}
Deleting a single title leaves an elementary graph connected. Indeed, each remaining
component meets a neighbor of the deleted title. A perfect matching through that neighbor's edge
to the title shows that the component has one more buyer than title. The total excess is one. The
same proof works with the sides exchanged.

Let $T$ be the $p$ titles. Each component of $G-T$ other than the one containing $r$ has at least two
neighbors in $T$, since deleting a single title cannot separate it from $r$. On $T$ mark one pair of such
neighbors per component. This creates a graph with at most $2k$ edges. For any independent set $X$
of this graph, each outside component still meets a title of $T\setminus X$. All those titles adjoin $r$. Thus
$G-X$ is connected, and remains connected upon restoring any subset of the removed titles. Order
$T$ uniformly at random and keep each title that precedes all its marked neighbors. The kept titles
form an independent set of expected size $\sum_{l\in T}(1+\deg l)^{-1}\ge p^2/(p+4k)$ by Cauchy--Schwarz.
We can find such a set by finite search without queries.
\end{proof}

\begin{lemma}[A surviving cycle bounds disagreement]\label{res:3.3.3}
In each of two placements suppose the
physical weight of every matching is its weight in an additive score table plus a placement constant and an
error of absolute value at most $\rho$. After subtracting row and column constants, suppose the two tables differ
only at $j,h$, with difference $z_i$ in entry $ij$. If $G-\{j,h\}$ is connected and both placements retain the same
path certificate, any two common surviving readers $i,u$ at $j$ satisfy
$$
    |z_i-z_u|\le 2k(\lambda+2\rho),
$$
provided each retained edge has physical forcing loss at most $\lambda$ in its placement.
\end{lemma}
\begin{proof}
By Lemma~\ref{res:3.3.1} the certificate gives a simple path joining $i$ to $u$ that avoids $j,h$. Close the
path with their two edges at $j$. All its edges survive in both placements. In either additive table
each edge has forcing loss at most $\lambda+2\rho$, by comparison of the optimum with the best matching
through the edge. Its nonnegative supporting slack is at most this loss. The alternating sum of the
scores around the cycle equals, up to sign, the alternating sum of its slacks because the row and
column constants cancel. Each of the two sums of slacks has at most $k$ terms. The alternating sum
therefore has magnitude at most $k(\lambda+2\rho)$ in each table. Subtract the two sums. The cycle avoids
$h$ and the changes at $j$ give exactly $z_i-z_u$, up to sign.
\end{proof}

\subsubsection{Counting the surviving certificates}\label{sec:3.3(b)}

A placement can destroy many path certificates while closing few edges. We need to measure
this progress even if the rank falls and a previously nonspanning set becomes a basis. We therefore count every independent edge set containing a perfect matching,
giving the greatest weight to the largest sets. On the same buyers and titles, an edge set of this
kind survives exactly when every one of its edges survives. Fix the phase size $K$ and put
$$
    \Phi(G)=\sum_I (2K)^{3|I|},
$$
where the sum is over these independent sets, including the spanning ones. Each has at most $4K$
edges. The weight makes the spanning sets, which are exactly the path certificates, account for
almost all of $\Phi(G)$.

Indeed, extend each nonspanning $I$ by one independent edge. Each extension still contains
a matching and has at most $4K$ preimages. Each preimage weighs $(2K)^{-3}$ times the extension's
weight. Thus the nonspanning sets have total weight at most $4K(2K)^{-3}\Phi(G)$. All path certificates
have the same size and weight. If a placement preserves at most a fraction $f$ of them, the surviving
graph therefore has weight at most $(f+4K(2K)^{-3})\Phi(G)$. At a division, append the fixed matching
on the other parts to each independent set counted in the continuing child. Its new rows have
disjoint coordinates from the child's rows, so the enlarged set is independent and contains a full
matching. This injection can only increase the weight of each set. The potential consequently
never rises along a continuing phase.

\subsubsection{Selecting the two destinations of an exchange}\label{sec:3.3(c)}

We specify what the physical construction must supply. The entry graph $G$ is elementary. In a
retained heavy component $\mathcal R$ use distinct private heavy titles $j,h$ as possible destinations. Let
$P[l]$ denote the buyer assigned to title $l$ by matching $P$, $a(P)$ its score before the exchange and
$W=\max_P a(P)$. The readings in Sections~\ref{sec:C.3} and~\ref{sec:F.5} give each ordered exchange matching
weights of the form
$$
    a_{jh}(P)=a(P)+z_{P[j]}-z_{P[h]}+c_{jh}+e_{jh}(P),
    \qquad |e_{jh}(P)|\le\rho.
$$
Here $z_i$ is buyer $i$'s value difference for the two pieces and $c_{jh}$ is constant over matchings. Their
recorded range in $\mathcal R$ is at least $g>0$, and the heavy threshold satisfies $d\ge K/\log^{O(1)}(2K)$. Define
the batch size and the two score thresholds by
$$
    s_0=\lfloor d/1000\rfloor,\qquad
    R_0=\frac{g}{1600(k+1)},\qquad
    \lambda=\frac{R_0}{10^7(K+1)^3}.
$$
Choose a positive base-payment threshold $\eta\le\lambda/[100(K+1)]$. The graph argument uses two
guarantees about the cake. First, the physical error obeys $\rho\le\lambda/100$. For a measured $g$ this
follows from \eqref{eq:F.3} and the stock diameter in Section~\ref{sec:G.4}. Second, the payments can pay for all
forcing losses at least $\eta$ on the base table, or at least $\lambda$ on the selected exchange. Failure gives
a division. The individual piece readings already cover $\mathcal R$, the only readers at the two private
targets. The whole-slot and replacement readings cover the readers at the candidate targets and
the title holding the stock, called the depot. Changes at any other old host need only its whole-slot
reading. Hence every candidate's actual table can be computed for the full entrance graph, and
only the chosen payment is tested. Pruned comparisons still require the component-division
guards of Section~\ref{sec:A.2}.

\paragraph{Bounding a forcing loss.}
For either orientation put $y=z$ or $y=-z$. Suppose matching $P$
has base weight at least $W-\ell$ and $y_{P[h]}$ is within $\delta$ of the lowest $y$-score among readers at $h$. A
competing matching through $ij$ can start at most $\ell$ ahead, and can gain at most $\delta$ on the subtraction
at $h$. Comparing its score with $P$ and allowing for both errors proves
\begin{equation}
    \text{physical forcing loss at }ij \;\ge\; y_{P[j]}-y_i-\delta-\ell-2\rho.
    \label{eq:3.3.1}
\end{equation}
At the last scale we can always choose $h$ to be the title held by a globally lowest-scoring buyer. In
a dense call, that buyer may hold a title outside $\mathcal R$. The next proposition finds a paying exchange
when both destinations must be in $\mathcal R$.

\begin{proposition}[Choosing an exchange]\label{res:3.3.4}
Let $G$ be elementary and $\mathcal R$ a retained component at a dense
level. Suppose the two pieces and their recorded placements satisfy the preceding additive-score formula,
range and error bounds, and payment conditions from Sections~\ref{sec:C.3} and~\ref{sec:F.5}, with $d,g,\eta,\lambda,\rho$ as above. Then
some recorded placement, upon successful payment, gives a division, changes a monitored heavy group,
closes $\Omega(d)$ comparisons at heavy titles of $\mathcal R$, or reduces $\Phi$ by a factor at least $K^{1/2}$. A failed payment gives
a measured division on the saved account.
\end{proposition}
\begin{proof}
Compute the graph $G_0$ that the base payment would retain. Select a test at once if it gives
a division or changes a monitored heavy-component record. Otherwise $G_0$ is elementary. Each
remaining edge lies on a matching of base loss below $\eta$, so its own supporting slack is at most $\eta$.
Summing slacks gives $a(P)\ge W-k\eta$ for every matching $P$ of $G_0$.

First suppose a heavy title $h$ of $\mathcal R$ has reader range below $R_0$ already in $G$. Divide the sorted
scores on $\mathcal R$ at a gap of at least $g/(|\mathcal R|-1)$. Since the base successor has not changed its monitored
component record, the surviving heavy titles still connect $\mathcal R$. Thus some heavy title $j$ of the
component has surviving readers on both sides. Title $h$ has readers only on one side even in $G$.
Choose the orientation $y$ that favors the smaller side of $j$ in $G$, and a matching $P$ of $G_0$ assigning $j$
to a surviving reader on that side. At $h$, the score of $P[h]$ is within $R_0$ of the minimum. By \eqref{eq:3.3.1},
every opposite-side edge at $j$ has loss at least
$$
    g/(|\mathcal R|-1)-R_0-k\eta-2\rho>\lambda.
$$
The opposite side has at least $d/2$ edges in $G$. In this case the base itself is selected only if it yields
a structural change.

Now suppose every heavy title of $\mathcal R$ has range at least $R_0$. Accept any successor that drops at
least $s_0$ incidences at heavy titles of $\mathcal R$, testing the base first. Otherwise fewer than $s_0$ heavy titles
lost even a single incidence in $G_0$. Some buyer has more than $100K/t$ heavy neighbors in $\mathcal R$. More
than $99d$ of these titles are untouched by the base. By Lemma~\ref{res:3.3.2} in $G_0$ they contain a set $S$ of
size $\Omega(d^2/k)$ such that removing any two leaves $G_0$, and therefore $G$, connected.

At each $j\in S$ let $c_j$ be a median of its original reader scores and put $\beta=16(k+1)\lambda$. We can
orient each pair as $(j,h)$ so that some matching $P$ of $G_0$ satisfies
$$
    (z_{P[j]}-c_j)-(z_{P[h]}-c_h)>\beta.
$$
Otherwise the weights $z_{P[j]}-z_{P[h]}$ on $G_0$ lie in an interval of length $2\beta$. Every edge belongs to a
matching there, so in this two-column table every forcing loss is at most $2\beta$. Compare the table
with the zero table and keep the whole graph in both. Lemma~\ref{res:3.3.3} with zero approximation error
bounds the range at $j$ by $4k\beta<R_0$, contradicting that $j$ was untouched. Orient every pair in the
indicated way and compute its proposed deletions.

Fix one path certificate $\mathcal B$ of the entrance graph $G$ and a perfect matching $M$ in this certificate.
For a placement retaining $\mathcal B$, all edges of $M$ survive. Each has forcing loss at most $\lambda+2\rho$ in the
additive table, by comparing two matching scores. Sum their supporting slacks to bound the
additive loss of $M$ by $k(\lambda+2\rho)$. Its physical loss is therefore at most $L=k(\lambda+2\rho)+2\rho$. The
favorable matching $P$ above had base loss at most $k\eta$. Comparing its physical score with that of
$M$ gives, with $D_{\mathrm{cyc}}=2k(\lambda+2\rho)$,
$$
    (z_{M[j]}-c_j)-(z_{M[h]}-c_h)>\beta-k\eta-L-2\rho>2D_{\mathrm{cyc}}.
$$
Make a bipartite graph on two copies of $S$, with an edge $(j,h)$ for each placement retaining $\mathcal B$ and
its positive destination on the left. If two edges share their right endpoint $h$, their ideal tables
differ only at their left endpoints $j,j'$. By Lemma~\ref{res:3.3.3}, all common surviving readers at $j$ have
scores in an interval of length at most $D_{\mathrm{cyc}}$. These readers include $M[j]$ and a strict majority of the
original readers, since the two tests together lost fewer than $2s_0$ such edges. The interval contains
$c_j$, so $|z_{M[j]}-c_j|\le D_{\mathrm{cyc}}$. If two edges share their left endpoint, the same reasoning bounds the
absolute centered score at their right endpoints by $D_{\mathrm{cyc}}$.

The strict inequality above rules out an edge that shares each endpoint with some other edge.
Every edge therefore has an endpoint of degree one. There are at most $2|S|$ such endpoints, so
$\mathcal B$ survives at most $2|S|$ of the $\binom{|S|}{2}$ placements. Averaging over certificates finds a placement
retaining an $O(1/|S|)=O(k/d^2)$ fraction. Section~\ref{sec:3.3(b)} bounds its potential ratio by $O(k/d^2)+
4K(2K)^{-3}\le K^{-1/2}$ above the fixed size cutoff. The payment realizes this decrease or gives a
measured division.
\end{proof}

\subsubsection{Selecting the destination of one piece}\label{sec:3.3(d)}

When just one piece can move, its destination affects only one column of the matching scores. A
reader who is nearly indifferent there provides a comparison with a reader who would gain or
lose substantially.

\begin{proposition}[Choosing one title]\label{res:3.3.5}
Let $G$ be elementary at a genuine dense entrance. Sections~\ref{sec:E.4}
and~F.5 supply $10d$ candidate titles adjacent to one buyer. Placing the piece at $j$ gives matching $M$ weight
$a(M)+z_{M[j]}+c_j$ up to error $\rho$, with a common base $a$. Let $g=\max_i|z_i|\ge g_0>0$ over the candidates'
readers. At least $d/2$ readers at each candidate are neutral, meaning $|z_i|\le e$. Each other reader has
that title as her only heavy neighbor at this scale. Call this incidence protected. Put $\lambda=g_0/(10^4k)$ and
$s=\lfloor d/100\rfloor$, and assume $\rho\le\lambda/100$, $e\le g_0/1000$. The recorded tables identify a placement whose
payment divides the graph, deletes a protected edge or at least $s$ edges, or lowers $\Phi$ by a factor of at least
$K^{1/2}$. Only that payment is tested. Failure gives a measured division on the saved account.
\end{proposition}
\begin{proof}
For each offer at $h$, form $G_h$ by removing every edge of physical forcing loss at least $\lambda$. An
edge of smaller loss lies on a matching of loss below $\lambda$, all of whose edges remain. A disconnected
successor thus gives a division after payment. Select any such offer or one deleting a protected
edge or at least $s$ edges. Suppose that every candidate has failed all three tests.

Suppose a candidate $f$ has $|z_i|\le g/20$ for every reader. Choose a candidate $j$ with a reader of
absolute score $g$. This reader is protected since $g\ge g_0>e$. In $G_f$ both her edge at $j$ and some
neutral reader's edge there extend to matchings, since $G_f$ lost no protected edge and fewer than
$s$ neutral edges. Choose, for each edge, a matching of physical $f$-loss below $\lambda$. This is exactly
what it means for the edge to survive. The error at $f$ changes a matching's loss by at most $2\rho$,
and the additive contribution of its holder at $f$ has range at most $g/10$. Thus both matchings
have common-base loss at most $L_f=\lambda+2\rho+g/10$. If the protected score is $g$, her matching at $j$
now beats every matching with a neutral holder at $j$ by at least $g-e-L_f-2\rho>\lambda$. This pays at
least $d/2$ edges. If the score is $-g$, the matching through a neutral reader beats every matching
through the protected edge by the same margin. Either outcome contradicts the assumed failure
of the tests at $j$.

Otherwise every candidate has a protected reader of absolute score greater than $g/20$. By
Lemma~\ref{res:3.3.2} the $10d$ titles contain a set $S$ of size $\Omega(d^2/k)$ such that any two can be deleted
while preserving connectivity. Suppose two offers $h,j\in S$ retain the same certificate. At $h$ they
retain its protected reader and at least one common neutral reader, since together they lose fewer
than $2s<d/2$ edges. Their ideal tables differ only at $h,j$. By Lemma~\ref{res:3.3.3} the score difference
at $h$ is at most $2k(\lambda+2\rho)<g/20-e$, a contradiction. Each certificate thus survives at most
one offer in $S$, and some offer retains at most a $1/|S|$ fraction. Its potential ratio is at most
$1/|S|+4K(2K)^{-3}\le K^{-1/2}$ by Section~\ref{sec:3.3(b)}. Testing the payment gives that decrease or the
measured division.
\end{proof}

\subsection{Charging the trials and proving termination}\label{sec:3.4}
A trial can spend queries on two layouts and keep only one of them. We first bound the
cost of the entire trial tree. We then charge this cost using only the outcome the protocol
verifies. The same outcomes establish termination and exact envy-freeness.

\subsubsection{The number of queries attributable to one call}\label{sec:3.4(a)}

\begin{lemma}[Local query cost]\label{res:3.4.1}
For absolute constants $B_0,r$, the queries charged to a level-$j$ trial launch,
including later readings of its pieces by enclosing trials, number at most $B_0(j+2)^r A_{j-1}$. Each descendant
launch has its own charge. The separate cost of implementing a verified division at a genuine return is
counted in Section~\ref{sec:B.5}.
\end{lemma}

Appendix~\ref{sec:H} proves this bound by assigning each new boundary to the call that generated
it. Every buyer may have to read a publicly placed piece. The grants at a private title can first
be measured in the common reader's units. Before an enclosing trial goes back to the individual
buyers, the protocol pools grants at titles that were private. This limits how many individual
readings each old boundary can require. The bound in the lemma does not include generating
work already attributed to a different call.

\subsubsection{Who pays for discarded layouts}\label{sec:3.4(b)}
A direct entrance at depth $j$ attempts at most $(2b^3)^h$ calls at depth $j+h$, including every discarded
alternative. Since $A_{j+h-1}=A_{j-1}b^{-5h}$, their total cost over all depths is at most
$$
 B_0 A_{j-1}\sum_{h\ge 0}(j+h+2)^r(2/b^2)^h\le w_j,
 \qquad w_j=CK^2/b^{3(j-1)}.
$$
Here $C$ is absolute since $b^{2(j-1)}$ absorbs the polynomial dependence on $j$.

Charge $w_j$ to the verified result. A division, completion or local payment takes
the whole charge, even when it replaces a long list of child outcomes. For a retained list of
continuations, Proposition~\ref{res:3.2.1} leaves just two cases.
\begin{itemize}
\item A full list has $b^3$ children. Divide the charge equally among them and apply the same
rule to each. Each child receives $w_j/b^3=w_{j+1}$.
\item A shorter list ended because the trial itself crossed its edge threshold, lost at least
$A_H$ edges or saw a change in its heavy structure. Charge $w_j$ to that event.
\end{itemize}
In both cases the charge already covers the discarded layout. It also covers any work
done between the first change in the parent's graph and the return of the child that
reports it. At any fixed level, the charged lists occupy disjoint intervals of the verified
sequence, since calls at that level occur successively and only retained lists pass charges down.

\subsubsection{Termination and correctness}\label{sec:3.4(c)}
Start with empty holdings and no closed comparisons. Each genuine invocation has a finite trial
tree by Section~\ref{sec:3.2(a)}. A dense payment closes a batch, a set of private-price edges or a buyer's
last heavy incidence, changes a heavy component or title, or decreases $\Phi$
(Appendices~\ref{sec:D} and~\ref{sec:E} and Propositions~\ref{res:3.3.4}--\ref{res:3.3.5}). A last-scale payment closes a batch,
pays for a private-price error or halves a title's degree (Section~\ref{sec:C.4}). Each outcome deletes an
edge. In particular $\Phi$ cannot fall on an unchanged graph. A local stopping event also
requires an edge loss. A full list consists of continuations at the next level, so induction
from the last level shows that every verified continuation removes an edge.
There are only finitely many such continuations before a split or completion.
At every proper split each continuing population strictly shrinks.

Proposition~\ref{res:3.2.1} preserves the matching and its witnesses through every verified continuation.
At a division the fixed grants and disjoint child banks partition the remaining cake. Every outside
rival is guarded against its future bank, including titles that had no edge in a perfect matching.
On termination each assigned title beats or ties every open rival. A closed rival also cannot win,
by Lemma~\ref{lem:domination}. The finitely many grants exhaust
the cake. We have proved completeness and exact envy-freeness for every legal sequence of cut
replies.

\subsection{Query complexity}\label{sec:3.5}

\begin{lemma}[Worst-case query count]\label{res:3.5.1}
For every profile and every legal sequence of replies, protocol $U$ uses $O(n^3)$ individual Robertson--Webb queries.
\end{lemma}

\begin{proof}
The initial total readings cost $n$ queries. Consider a phase with $K$ entrants above the
absolute population cutoff. It follows the unique child of size greater than $K/2$, if one exists. The
verified graphs on this chain only lose incidences, so at most $K^2$ distinct incidences can disappear.
By Section~\ref{sec:3.4(b)}, a verified level-$j$ event receives a charge of at most
$$
 w_j=O(K^2b^{-3(j-1)}).
$$
Those charges already include discarded layouts and the readings by enclosing calls. A genuine
division or completion can receive the entire $O(K^2)$ charge of its entrance. The work of physically
dividing the bank is counted separately below.

\paragraph{Ordinary batches.}
For level $j\ge 2$ set $d'=d_{j-1}$. The first genuine entrance at level $j$ has at most
$500A_{j-1}=O(Kd')$ edges, since the preceding level did not qualify. Later genuine entrances at this
level use only those edges. For enclosed calls, ordinary batches charge incidences only at titles
that were public at the preceding cutoff. To see this for the losing-bit test of Lemma~\ref{res:C.1}, observe
that the private depot of Section~\ref{sec:E.2} supplies a neutral back. Its common reader gives the two
arms equal value. The nonneutral cycle and one-piece tests of Sections~\ref{sec:E.3} and~\ref{sec:E.4} are needed
only at genuine entrances. At an enclosed front, both bits require different incoming readers.
This also holds in the last-scale fine test, since buyers with the same incoming reader have the
same debit mark on each arm. For a funded dense exchange in Proposition~\ref{res:3.3.4}, the charged
title straddles the score gap, or every candidate heavy title has positive score range. Again a
charged title had different incoming readings. A title private at the parent's entrance could
only have lost readers since then, so the charged title was public there.

Count these public incidences at the preceding cutoff. From the first time a title is light,
it contributes at most $d'$ incidences. A public heavy title belongs to an unretained component,
so each of its buyers has at most $100K/T_{j-1}$ heavy neighbors. For each buyer, count her
remaining heavy incidences the first time her heavy degree is at most this bound. Deletions
can only shrink that set. Thus over the whole phase at most $O(Kd')$ distinct incidences can
be charged at this level. At level one use the full $K^2$ incidences as the bound.
An ordinary dense batch removes $\Omega(d_j)$ eligible incidences by Appendix~\ref{sec:E} and
Proposition~\ref{res:3.3.4}, and an enclosed bottom batch removes $\Omega(d_H)$ by Section~\ref{sec:C.4}.
Consecutive cutoffs have bounded ratio, so there are $O(K)$ such batches per level.
Their total charge is $O(K\sum_j w_j)=O(K^3)$.

\paragraph{Certificates and private prices.}
The potential $\Phi$ of Section~\ref{sec:3.3(b)} counts weighted sets of at most
$4K$ incidences drawn from at most $K^2$. It starts at $\exp(O(K\log(2K)))$, is at least one because there
is a perfect matching, and does not increase along the phase, including at divisions. A factor-$K^{1/2}$
decrease can therefore occur only $O(K)$ times. Each costs at most $w_1=O(K^2)$.

In a private-price payment, Lemma~\ref{res:D.1} charges the deleted incidences using weights $1/D$,
where $D$ is the title degree just before the batch in the verified sequence. Each such payment
deletes weight greater than $1/8$. If $b'$ of the charged incidences disappear from a title of degree $D$,
then $b'/D\le \sum_{r=D-b'+1}^{D}1/r$. For a fixed title and level these degree intervals are disjoint. The last
batch that takes the degree below the cutoff contributes at most one, and all others contribute at
most $\sum_{r=d}^{K}1/r$ where $d=d_j$ at a dense level or $d=d_H$ at the bottom. This is $O(1+j)$ per title.
Multiplying by $O(w_j)$ per unit weight and summing gives $O(K\sum_j(1+j)w_j)=O(K^3)$.

\paragraph{Stopping events.}
At a fixed cutoff, a title loses heaviness at most once. A buyer's heavy degree can fall
to one at most once and she can lose her last heavy edge at most once. To count changes in the heavy components, keep all $2K$ original vertices,
making departed vertices isolated. Each split increases the number of components,
and each vertex can depart only once. This gives $O(K)$ changes. A component that loses retained status
without a split or departure loses its last buyer above the degree threshold $100K/T_j$.
Each buyer crosses that threshold at most once. The graph crosses $500A_j$ at most once as well.
These events cost $O(K\sum_j w_j)=O(K^3)$.

At any one level, the verified stops for cumulative loss consume disjoint intervals of
at least $A_H$ lost incidences by Section~\ref{sec:3.4(b)}. Their total charge over the levels is
$O((K^2/A_H)\sum_j w_j)=O(K^2 T_H)=O(K^3)$, since $T_H=O(\log^5(2K))$.
There are at most $K$ genuine divisions and one completion along the phase, with
$O(K^2)$ charged to each before physical compilation.

\paragraph{The sparse bottom.}
Each title can halve its degree $O(\log(2K))$ times. The first genuine sparse
entrance has at most $500A_H$ incidences. Let $e$ and $\Delta$ be its current graph's edge count and largest
buyer degree during a subsequent test, and let $m_H=\lceil K/T_H\rceil$. By Lemma~\ref{res:C.2} and Lemma~\ref{res:C.5}, a
genuine sparse batch deletes $\Omega(\min\{m_H,\Delta\})$ edges. There are $O(A_H/m_H)=O(K)$ such batches
with $\Delta\ge m_H$. If $\Delta<m_H$, the batch deletes $\Omega(\Delta)=\Omega(e/K)$ edges. Since all other operations also
preserve or reduce $e$, there can be only $O(K\log(2K))$ such batches. Together with the halvings
these charges fit $O(K^3)$, since $w_{H+1}=O(K^2/\log^3(2K))$.

\paragraph{Summing the phases.}
The preceding charges total $O(K^3)$ in a phase. Charge $O(K^2)$ to each
entrant. The successive phases containing any buyer have sizes decreasing by at least a factor of
two, so her total is $O(n^2\sum_{r\ge 0}4^{-r})=O(n^2)$. Summed over all buyers, this is $O(n^3)$.

\paragraph{Small populations.}
Consider a maximal subtree below the fixed population cutoff $K_0$. There are
at most $k^2$ continuations on each fixed population and each proper split partitions its buyers, so
the number of calls in the subtree is bounded in terms of $K_0$ alone. The bank at its root can contain
arbitrarily many intervals. The division that supplied this bank also supplied its fixed-title scores.
The rounding in Section~\ref{sec:B.4} reads new grant boundaries publicly. In Section~\ref{sec:B.3} the reserve
boundaries are already public, and reading the at most $k$ final proportional cuts in all surviving
measures costs $O(k^2)$ at that division. These readings, together with the old chart records, give
the value of every child-bank component in its buyers' measures. Prefixes on the concatenated
chart use these old sums and at most one new cut, and an interval uses at most two new endpoint
readings. A genuine launch begins with unweighted cake on this chart. It goes directly to the
last level, creates only its bounded stock of new pieces, and its continuing tail is a restriction of
the recorded chart (Section~\ref{sec:H.1}). For a division, the direct rounding of Section~\ref{sec:B.4} preserves all
previous witnesses and prescribed parts of the division plan. In Lemma~\ref{res:A.5} the number of new
queries depends on $k$, the number $O(k^2)$ of moments and the prescribed accuracy, even when the
input chart has many already recorded cells. These parameters are bounded in terms of $K_0$. The
cost below each such entrance is therefore bounded, and the disjoint subtrees together cost $O(n)$.

\paragraph{Implementing the divisions.}
For a division of $u$ buyers in a phase with $K\ge K_0$, write $s=u-\max_l u_l$
for the number outside the largest positive child, and $e_+$ for the distinct new comparisons
settled by the triples of Section~\ref{sec:B.3}. Section~\ref{sec:B.5} bounds the amortized cost by $O(u^2(1+s)+ue_+)$,
including any work inherited from the immediate parent. There are $O(H+1)=o(u^{0.05})$ refund
labels because each trial level adds at most two and $K/2<u\le K$, as required by Section~\ref{sec:B.1}. At
every proper division $s\ge 1$, so Corollary~\ref{cor:tree} bounds the sum of the
$u^2(1+s)$ terms by $2n^3$. A child inherits its buyers, title
names and surviving comparisons. The auxiliary matching graphs used in rounding leave these
names and the earlier guards in force. Every comparison counted in $e_+$ is permanently closed at
that division, so the sum of the $ue_+$ terms is at most $n\cdot n^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Section~\ref{sec:3.4(c)} proves that $U$ returns a complete, exactly envy-free allocation
for every legal sequence of replies. Lemma~\ref{res:3.5.1} gives the query bound.
\end{proof}

\makeatletter
\@removefromreset{theorem}{subsection}
\@removefromreset{equation}{subsection}
\makeatother
\renewcommand{\thetheorem}{\thesection.\arabic{theorem}}
\renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}
\numberwithin{equation}{section}
\renewcommand{\theHequation}{\theHsection.\arabic{equation}}

\section{A cubic lower bound for deterministic protocols}\label{lb:section}\label{sec:4}

\begin{theorem}\label{lb:thm}
For $n\ge 10$, every deterministic Robertson--Webb protocol that always returns a complete, exactly envy-free allocation uses more than $\lfloor n/10\rfloor^3/2$ queries on some input.
\end{theorem}

We work with \emph{prefix queries}. Write $V_a(x)=V_a([0,x])$ for buyer $a$'s cumulative value. A prefix query either evaluates $V_a$ at $x$ or inverts it at a given value. Its \emph{query point} is $x$ in the first case and the returned point in the second. Positive densities make the inverse unique. Two prefix queries suffice to evaluate an interval, by taking the difference of its endpoint values. Two also suffice for a cut from $x$ of value $t$, by evaluating $V_a(x)$ and inverting at $V_a(x)+t$. We show that a correct deterministic prefix protocol cannot always finish within $Q=k^3$ queries, where $k=\lfloor n/10\rfloor$.

\subsection{Ties and query grids}\label{sec:4.1}

We disregard ownership of isolated endpoints. A \emph{boundary} of a piece is an interior coordinate where its indicator has different values immediately to the left and right. Two buyers with identical valuations must value their own pieces equally in that measure, by envy-freeness in both directions. A buyer is \emph{uniform} if she values cake by length. Every uniform buyer must receive a piece of maximum length. If $U$ is a nonempty set of uniform buyers, their pieces thus have a common length $L$ with
\begin{equation}\label{lb:length}
    1/n\le L\le 1/|U|.
\end{equation}

The next lemma uses Procaccia's perturbation between query points~\cite[Lemmas~3.3--3.4]{Proc}.
Cai, Malik, Mani and Ramakrishnan~\cite[Lemma~A.1]{CaiMalikManiRamakrishnan2018} observed the boundary
constraint for two buyers with identical valuations. Here one buyer's indifference suffices.

\begin{lemma}\label{lb:ties}
On a run with strictly positive piecewise constant densities, suppose buyer $a$ values her piece $A_a$ and another piece $A_b$ equally in the output of a correct deterministic protocol. Every boundary of either piece is a query point of $a$.
\end{lemma}

\begin{proof}
If a boundary were missing, take a neighborhood of it containing no query point of $a$ and no other boundary. The difference $\mathbf{1}_{A_b}-\mathbf{1}_{A_a}$ takes distinct constant values on the two sides. In $a$'s measure move a small amount of value from a subinterval on the side with the smaller difference to a subinterval on the other side. Choose both subintervals where the density is constant and keep it positive. This preserves all queried prefix values, including those at points returned by inverse queries. Determinism gives the same output, in which $a$ now envies $b$.
\end{proof}

A \emph{grid} is a finite set of points containing $0$ and $1$. Its cells are the intervals between consecutive points. Let $\mathcal{L}(P)$ be the set of lengths of unions of cells of a grid $P$ and put
$$
    \mathcal{X}(P)=\{n\ell-1:\ell\in\mathcal{L}(P)\}.
$$
The quantity $X=nL-1$ measures the total shortfall of the pieces from length $L$. We will estimate it in two ways. The query points of a uniform buyer will put $X$ close to a member of $\mathcal{X}(P)$ for an earlier grid $P$. Envy-freeness will put $X$ close to a sum of small changes in value made by the adversary. Each time the adversary makes a change, it avoids every amount that could complete an earlier sum to a target on the current grid.

\subsection{The transcript}\label{sec:4.2}

Divide the $Q$ queries into $k$ blocks of $k^2$ queries. If the protocol stops, keep its output and pad the transcript through $Q$ with prefix evaluations at $0$ addressed to a fixed buyer. Let $P_g$ consist of $0,1$ and all query points through block $g$, with $P_0=\{0,1\}$. Answer by length for each buyer until she is selected. At the end of block $g$, select the five buyers who received the fewest queries in that block among those never selected, breaking ties by a fixed rule. These five form group $g$. Give two of them sign $+1$, two sign $-1$, and the fifth sign $0$. The four signed buyers form two pairs, one for each nonzero sign. We call the members of a pair \emph{twins}. The fifth is the group's \emph{observer}. The observers and unselected buyers stay uniform. Write $U$ for their set, of final size $n-4k\ge 6k$.

The pairs and the observer will use the same grid. Each pair's tie forces the boundaries of its two pieces onto this grid. The observer's ties force the boundaries of \emph{all} uniform pieces onto it. Selecting buyers with few recent queries lets us say more about where those boundaries can lie.

The initial grid $G_g$ of group $g$ consists of $0,1$ and all previous query points of its five members. At selection there are at least $n-5(g-1)\ge 5k$ eligible buyers, so the five selected account for at most $5k^2/(5k)=k$ queries in block $g$. In particular,
\begin{equation}\label{lb:few}
    |G_g\setminus P_{g-1}|\le k.
\end{equation}

Thereafter maintain a shared grid for the group. Each cell $C$ has a name and a balance $\beta(C)$, and its value to a member of sign $\sigma$ is $|C|+\sigma\beta(C)$. The initial balances are zero. If a member's query point is already on the grid, leave the cells unchanged. A point inside a cell splits it. Give one side $J$ a fresh name and balance $h>0$. The other side keeps the old name and its balance decreases by $h$. Call this a \emph{transfer} of $h$ from the old name to the new one. The balances sum to the original balance, preserving all earlier prefix values of all five buyers. Each name persists on exactly one cell as the grid is refined.

For an evaluation, make the shorter side the new cell $J$ and let $s$ be its length. For an inversion, locate the cell containing the target in cumulative value. Make the side with the smaller requested value the new cell and let $s$ be that value. If the querying buyer has sign $\sigma$, place the returned point so that $|J|=s-\sigma h$. Its value is then $s$, as required. Fix all ties deterministically. We always take $0<h<\eta s$, where $\eta=4^{-(Q+2)}$, so in either case
\begin{equation}\label{lb:new}
    |J|\le (1+\eta)s\le 2s.
\end{equation}

\paragraph{Choosing a transfer.}
Let $P$ consist of $0,1$ and all query points strictly before the current query, across all buyers. For each earlier transfer $\tau$ write $h_\tau$ for its amount. Form the set of distances
$$
   F=\left\{\left|y-\sum_{\tau}c_\tau h_\tau\right|:
        y\in\mathcal{X}(P)\cup\{0\},\quad c_\tau\in\{0,1,2\}\right\}.
$$
To see why these distances matter, suppose we later find that a transfer of amount $h$ contributes once or twice to the total shortfall, as it can benefit one buyer at each end. If adding this contribution to a sum of earlier transfers brings the sum close to a target $y$, some distance in $F$ must be close to $h$ or $2h$. We choose $h$ to rule this out. Including $0$ among the targets puts every earlier transfer amount in $F$ as well, so the same rule separates the sizes of transfers.

For two transfers in the same group $g<k$ we need extra separation. We will use the smaller amount to bound the \emph{lengths} of new cells in group $g+1$. We set the parameters backwards so that the conversion from value to length in that next group is already known. Put
$$
   D=100n(Q+1),\qquad M=(2^{Q+1}+1)3^Q+1,\qquad \alpha_{k+1}=1.
$$
For $g=k,\ldots,1$ set $R_g=D/\alpha_{g+1}$ and $\alpha_g=\eta R_g^{-3M}$. For a split in group $g$ choose $h$ satisfying
\begin{equation}\label{lb:avoid}
   \alpha_g s\le h<\eta s,\qquad [h/R_g,R_g h]\cap F=\varnothing.
\end{equation}
Indeed, $P$ has at most $Q+1$ cells and there are at most $Q$ earlier transfers, so $|F|<M$. Try $h_j=\eta s R_g^{-3j}$ for $j=1,\ldots,M$. Their intervals in \eqref{lb:avoid} are disjoint, so some candidate works. Use the first such candidate.

Any two amounts now differ by a factor greater than $D$, and two in group $g$ differ by a factor greater than $R_g$. Moreover, by \eqref{lb:new} and \eqref{lb:avoid}, a transfer in group $g$ creates a cell of length
\begin{equation}\label{lb:size}
    |J|\le 2h/\alpha_g.
\end{equation}

\begin{lemma}\label{lb:real}
The replies through any prefix of at most $Q$ queries are realized by normalized, strictly positive piecewise constant densities. The two buyers in each selected pair have identical measures, and the buyers in $U$ are uniform.
\end{lemma}

\begin{proof}
Suppose before a split that $|\beta(C)|/|C|\le a<1/4$ in every cell. Write $d$ for the length of the cell to be split. Then $s>0$ and $s\le d/2$ for an evaluation, while $s\le (1+a)d/2<5d/8$ for an inversion. The new cell has length between $(1-\eta)s$ and $(1+\eta)s$, hence positive and less than $3d/4$. Its balance ratio is at most $\eta/(1-\eta)<2\eta$. The retained side has length greater than $d/4$ and absolute balance at most $ad+h$, so its ratio is at most $4(a+\eta)$. Starting at zero, the maximum ratio through $Q$ splits is bounded by
$$
    \eta\sum_{j=1}^Q 4^j < 4^{Q+1}\eta/3=1/12.
$$
This proves the induction and ensures strict increase of the cumulative values on every grid. For a member of sign $\sigma$, give each current cell $C$ constant density $1+\sigma\beta(C)/|C|$. It is positive, integrates over the cake to one by conservation of balances, and realizes all preceding replies. Each pair shares a sign and grid. Observers and unselected buyers have density one.
\end{proof}

\paragraph{Smooth densities close to uniform.}
Fix $0<\varepsilon<1$ and use $\eta=\varepsilon 4^{-(Q+2)}$ throughout the construction,
including in the recursion for $\alpha_g$ and $R_g$. The estimate in Lemma~\ref{lb:real}
now gives $|\beta(C)|/|C|<\varepsilon/12$. In each cell $C$ choose a smooth function supported
in its interior, taking values in $[0,1]$ and equal to one on the middle half. Dividing by
its integral gives a function $\phi_C$ of integral one bounded by $2/|C|$. Give each member of
sign $\sigma$ density $1+\sigma\beta(C)\phi_C$ on $C$. This density is smooth across cell
boundaries, differs from one by less than $\varepsilon/6$, and preserves every cell value
and hence every reply. In Lemma~\ref{lb:ties} transfer equal masses using two smooth
bumps small enough to keep the density in $(1-\varepsilon,1+\varepsilon)$. The rest of the
argument uses only cell values, lengths and ties.

\subsection{Recovering the uniform length}\label{sec:4.3}

Suppose the protocol returned an allocation $(A_a)_{a=1}^n$ within $Q$ queries. It must be complete and envy-free on the input of Lemma~\ref{lb:real} for the padded transcript. In particular,
\begin{equation}\label{lb:deficit}
    X=nL-1=\sum_{a=1}^n (L-|A_a|),
\end{equation}
with every summand nonnegative.

Fix a group. Lemma~\ref{lb:ties} applied to each identical pair puts the boundaries of their pieces on the final shared grid. The observer ties her own piece with every other uniform piece, so her query points include all boundaries of all uniform pieces. Label each final cell by its owner if it lies in the piece of one of the four signed members or of a buyer in $U$. Give the remaining cells the label $*$.

For a transfer $\tau$ of this group let $r_\tau^+$ and $r_\tau^-$ be the final labels of the cells bearing the recipient and donor names. Write $\chi_\tau(r)=\mathbf{1}_{r=r_\tau^+}-\mathbf{1}_{r=r_\tau^-}$. Summing the changes in balance over the names with label $r$ gives, for each signed member $a$ and each buyer $r$ among the four signed members or in $U$,
\begin{equation}\label{lb:valuation}
    V_a(A_r)=|A_r|+\sigma_a\sum_{\tau}h_\tau\chi_\tau(r).
\end{equation}
Here the sum is over transfers of this group. A transfer is \emph{effective} if its two labels differ. All other transfers vanish from \eqref{lb:valuation}.

\begin{lemma}\label{lb:color}
If all but at most one effective transfer of group $g$ create cells of length at most $z$, there is an $\ell\in\mathcal{L}(P_{g-1})$ with $|L-\ell|\le Qz$.
\end{lemma}

\begin{proof}
At every time from selection onward, color each cell by the final label of its name. A split changes colors only on the new cell, and only for an effective transfer. At selection the at most $k$ points of \eqref{lb:few} are adjacent to cells of at most $2k$ colors. The exceptional transfer, if present, has at most two colors at its ends. Since $|U|\ge 6k>2k+2$, choose a uniform buyer whose color avoids both lists. At selection every cell of her color has endpoints in $P_{g-1}$, so their union has length $\ell\in\mathcal{L}(P_{g-1})$. The exceptional transfer leaves her color's region unchanged. The other transfers together change its length by at most $Qz$. At the end the region is her piece, of length $L$.
\end{proof}

\subsection{Two estimates of the same shortfall}\label{sec:4.4}

Group $1$ must have at least two effective transfers. Otherwise Lemma~\ref{lb:color} with $z=0$ gives $L\in\mathcal{L}(P_0)=\{0,1\}$, contrary to \eqref{lb:length} and $|U|\ge 6$. Group $k$ is selected after the last query and makes no transfers. This already gives a contradiction if $k=1$.

Order all effective transfers by \emph{decreasing amount}. Stop at the first transfer whose group has appeared before. Write $i<k$ for that group and $H>H'$ for its first two amounts. Every group has at most one effective transfer larger than $H'$. Retain the set $T$ of effective transfers of amount at least $H$. There is at most one retained transfer per group. Each discarded effective transfer is smaller than $H/D$, so together they have amount at most $t=QH/D$.

The two thresholds serve different purposes. At scale $H$ we can estimate the effect of each retained transfer in isolation, since it is the only one retained from its group. The much smaller threshold $H'$ will let us bound the lengths of the cells created in the next group, with a single possible exception.

\begin{lemma}\label{lb:sum}
There are coefficients $c_\tau\in\{1,2\}$ for $\tau\in T$ such that $S=\sum_{\tau\in T}c_\tau h_\tau$ satisfies $|X-S|\le 2nQH/D$.
\end{lemma}

\begin{proof}
For group $g$ let $\mu_g$ and $\chi_g$ be the amount and label indicator of its retained transfer, taking both to be zero if there is none. For the buyers in \eqref{lb:valuation} we have
\begin{equation}\label{lb:one}
    V_a(A_r)=|A_r|+\sigma_a\mu_g\chi_g(r)+e_{a,r},\qquad |e_{a,r}|\le t.
\end{equation}
For either pair the middle term is positive on at most one label. Thus at least one twin values her own piece at most $L+t$. The twins tie, so this bound holds for both. Conversely, some uniform piece of length $L$ avoids both endpoints of the retained transfer, if present. Each twin values that piece at least $L-t$. Envy-freeness therefore puts each twin's own value in $[L-t,L+t]$.

If $\mu_g>0$, then $\mu_g\ge H>2t$. Neither endpoint can be a uniform buyer, since the pair favored at that endpoint would value the uniform piece at least $L+\mu_g-t>L+t$. A signed member of this group cannot hold the endpoint unfavorable to her either, since her own value would be at most $L-\mu_g+t<L-t$. The endpoints differ and at most one is $*$. Thus one or two signed members of this group hold endpoints, each favorable to its holder.

For each such holder $a$ put $b_a=\mu_g$, and put $b_a=0$ for all remaining buyers. Each signed buyer's own value is within $t$ of $L$ by the tie argument and within $t$ of $|A_a|+b_a$ by \eqref{lb:one}. Thus $\bigl|L-|A_a|-b_a\bigr|\le 2t$ for every buyer, with zero error for uniform buyers. Summing in \eqref{lb:deficit} gives $|X-\sum_a b_a|\le 2nt$. Each retained transfer occurs once or twice in this sum.
\end{proof}

\begin{lemma}\label{lb:grid}
There is a $y\in\mathcal{X}(P_i)$ with $|X-y|\le 2nQH/D$.
\end{lemma}

\begin{proof}
In group $i+1$ all but at most one effective transfer have amount at most $H'$. By \eqref{lb:size} their new cells have length at most
$$
     z=2H'/\alpha_{i+1}<2H/(R_i\alpha_{i+1})=2H/D,
$$
where we used the separation of $H$ and $H'$ within group $i$. Lemma~\ref{lb:color} for group $i+1$ gives $\ell\in\mathcal{L}(P_i)$ with $|L-\ell|\le Qz$. Take $y=n\ell-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lb:thm}]
The order by size gave us the two estimates. Now return to \emph{query order} to see what the adversary knew when it made the last transfer in $T$. Write $h$ for its amount and $c$ for its coefficient in $S$. Its group need not be $i$. Still, it comes after block $i$, since $T$ includes the transfer of amount $H$ made by group $i$ after its selection. The grid $P$ just before the last transfer thus contains $P_i$, and $y\in\mathcal{X}(P_i)\subseteq\mathcal{X}(P)$. All amounts in $S-ch$ were already available. Although the adversary did not yet know which amounts would count, it considered every choice of coefficients. Thus $|y-(S-ch)|$ belonged to $F$ at that query.

On the other hand, combining Lemmas~\ref{lb:sum} and~\ref{lb:grid} with $h\ge H$ gives
$$
    \bigl|\,|y-(S-ch)|-ch\,\bigr|\le |y-S|\le 4nQH/D<h/2.
$$
Since $c$ is $1$ or $2$, the forbidden distance lies between $h/2$ and $3h$. Every $R_g$ is at least $D>3$, so this contradicts \eqref{lb:avoid}. The protocol therefore continues past $Q$ prefix queries. Lemma~\ref{lb:real} realizes those replies on an actual profile, on which the original protocol uses more than $Q/2$ Robertson--Webb queries.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Theorem~\ref{lb:thm} gives the cubic bound. The smoothing argument following
Lemma~\ref{lb:real} realizes the same transcript with normalized smooth densities
in $(1-\varepsilon,1+\varepsilon)$ and preserves the perturbation argument for ties.
\end{proof}

\clearpage
\section{How Astra and Fable developed the cubic upper bound}\label{sec:5}

Astra consulted Fable on specific gaps in the upper-bound argument. The collaboration helped
find payments that settle enough comparisons to justify the queries they cost and reduced the
work needed to check the results of recursive trials.

\begin{enumerate}
\item Astra sought edge-disjoint cycles through titles with at least $d$ readers. Fable showed how
to bound failed searches within a heavy component. For a fixed buyer, start at each of her
candidate titles and look for a path through its designated reader to another title of the fixed
buyer. If the designated reader also reads a second heavy title, a failed search identifies a
component containing at least $d$ buyers. Distinct failures identify disjoint components, so
there are at most $K/d$ failures in a phase of size $K$. This is the heavy-component case of
Lemma~\ref{res:E.1}. It gives Section~\ref{sec:E.3} enough cycles to settle many comparisons in one round.

\item When many readers at a title value two pieces almost equally, Astra proposed testing where
to put a single piece. Fable showed how to use the sign of an exceptional reader's score.
Compare a placement where the readers' scores are close to zero with one at a title read by
the exceptional buyer. A sufficiently negative score lets the protocol rule out that buyer's
last heavy title at this level. A sufficiently positive score lets the protocol rule out the title for
at least $d/2$ nearly indifferent readers. The first outcome can occur only once per buyer at
a given level, and the second settles a batch of comparisons. This is the case analyzed in
Proposition~\ref{res:3.3.5}.

\item In a trial, one buyer's measure may stand in for several others. A grant to a title read
only by that group may have to be checked by more buyers when the trial returns. Fable
identified when to combine these grants. Before the enclosing call checks the result, the
stopped trial pools the grants at private titles within each group and cuts them again in the
group's common measure, preserving the amount due to each title in that measure. Section~\ref{sec:F.1} describes the recutting, and Section~\ref{sec:H.1} uses this order to bound the number of times
enclosing calls have to read the same pieces.
\end{enumerate}

\clearpage
\appendix
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\makeatletter
\renewcommand{\@seccntformat}[1]{\ifcsname heading@#1\endcsname
  \csname heading@#1\endcsname\else\csname the#1\endcsname\quad\fi}
\newcommand{\heading@section}{Appendix~\thesection\quad}
\makeatother
\section*{Implementation of the protocol}
\addcontentsline{toc}{section}{Implementation of the protocol}

The constructions below use the return guarantee only for strictly deeper calls. At the last depth
Appendix~\ref{sec:C} completes each working slot directly.
\begin{itemize}
\item Appendix~\ref{sec:A} shows how to pay subsidies with cake, turn different readings into a fractional
division, and cut sets to prescribed values. Appendix~\ref{sec:B} converts a proposed division into
actual holdings and new banks, and counts the queries.

\item Appendix~\ref{sec:C} builds pairs of test pieces and places them at the last scale. Appendix~\ref{sec:D} handles
the costs of the old holdings when a group uses one reader. Appendix~\ref{sec:E} chooses where the
public test pieces will go at a dense scale.

\item Appendix~\ref{sec:F} constructs the two trial layouts and verifies a child's proposal against the
incoming valuations. Appendix~\ref{sec:G} proves that the parent can pay for the return without
exhausting its accuracy allowance. Appendix~\ref{sec:H} counts the queries, including readings by
enclosing trials. Appendix~\ref{sec:I} proves the finite balancing, pricing and rounding facts used in
A and B.
\end{itemize}

\section{Supporting assignments and paying for comparisons}\label{sec:A}

Each title holds its fixed bundle, and the unallocated cake is the bank. A supporting subsidy is a
numerical addition to a title's score that makes a matching envy-free on the open comparisons.
We turn those subsidies into physical grants on the bank. A failed test of those grants supplies a
difference of valuations that can justify a division.

The three finite results used here and in Appendix~\ref{sec:B}, on balancing a matrix and on finite
markets, are proved in Appendix~\ref{sec:I}. Throughout this appendix there are $k$ buyers, $N=1000k$ and
$\tau_k=N^{-12}$. A row is the list of one buyer's values for the titles. Her shortfall at an assignment is
the largest amount by which an open rival beats her assigned title. When we work in units of a
bank $U$, divide a positive row by $v_i(U)$. Ordinarily the input matching has shortfall at most $\tau_k$ in
these units. A buyer with $v_i(U)=0$ must already hold an open favorite. Nested calls sometimes
need the smaller tolerance specified in Appendix~\ref{sec:G}.

A recorded chart lists disjoint physical intervals in a fixed order and stores their endpoint
values in the measures that use the chart. Joins are the boundaries between successive intervals
on that list. A chart interval is a contiguous portion of the list, so it can cross several physical
intervals. Old readings at the joins let a reader evaluate such an interval with at most two new
endpoint readings. A restriction inherits the readings it uses. An endpoint is public once it has
been read in every active measure. To cut with a known step density times a measure, include
every change of density among the joins. Locate the target by the weighted component sums. For
a target strictly inside a component of positive density, divide the remaining target by that density
before issuing the ordinary cut.

\paragraph{What a division must return.}
A fractional division plan prescribes a nonnegative recorded
step rate $f_j$ on bank $B$ to each title $j$. Its value to buyer $i$ is $\int_B f_j\,dv_i$. The rates leave constant
spare $S=1-\sum_j f_j$. The plan also gives a matching and partitions its matched pairs. For some
$0<\beta\le S$, each positive buyer must have shortfall at most $\tau_k\beta$ within her part and lead at least $4\beta$
over each open outside title, in her bank units. Null buyers keep actual open favorites. A division
is proper when at least two nonempty groups result, counting the positive parts and the group of
null buyers whose assignments are fixed. Appendix~\ref{sec:B} realizes the rates with pieces. Some of its
tests replace the proposed plan. For this reason we retain an \emph{unspent account}, consisting of the
input matching and any promised refund rates, with shortfalls bounded in the value of the bank
still available after those promises.

\subsection{Subsidies that support an assignment}\label{sec:A.1}
Use the prices and forcing losses of Section~\ref{sec:prices}. Throughout this
appendix we take the least nonnegative subsidies supporting an optimal matching.
By Lemmas~\ref{lem:prices} and~\ref{lem:raise}, raising entries of forcing loss at least
$h$ by $h/k$ costs at most $k^2(t+h/k)$ in total subsidies when the input
shortfalls are at most $t$.

\paragraph{Dividing along components.}
Contract an optimal matching as in Section~\ref{sec:certificates}.
All perfect matchings stay inside the strong components. Give the components distinct ranks in $\{0,\ldots,k-1\}$, decreasing
along every arc between components. In positive bank units support an optimal matching, then
add $N^{-4}$ times a title's component rank to its subsidy. Internal comparisons stay supported, while
each open comparison with an outside title now has slack at least $N^{-4}$. With entrance tolerance
$N^{-12}$ these payments fit in the bank. Add the same amount to each title to leave constant spare
$kN^{-5}$. This gives the stated kind of fractional division, with the strong components as parts and
margin parameter $N^{-5}$. Keep the input matching available in case a later test needs the unspent
bank.

\subsection{Dividing the buyers or paying for a permanent exclusion}\label{sec:A.2}
When two buyers give different average values to a recorded quantity, their discrepancy can
be turned into a strict lead across a division. In particular, sorted means of range $r>0$ have
a consecutive gap of width at least $r/(k-1)$. The next lemma uses such a gap to separate the
buyers in a fractional plan. Appendix~\ref{sec:B} implements the rates with actual pieces.

\begin{lemma}[Splitting at a difference of means]\label{res:A.1}
Let $B$ have positive value in every row. Suppose its
normalized fixed table has supporting subsidies of total at most $1/4$. For a recorded $Q:B\to[0,1]$, sort the
buyers by their means $\int_B Q\,dv_i/v_i(B)$. A gap $g>0$ between consecutive means gives a fractional division
across the gap with parameter $\beta=g/(1000k)$ and spare $2\beta$.
\end{lemma}

\begin{proof}
Let $m$ be the midpoint of the gap and $I^+,I^-$ the buyers above and below it. Match each
buyer to her supported title. Start title $j$ at rate $p_j+(1-2\beta-\sum_l p_l)/k$. At an upper buyer's title
add $|I^-|(Q-m)/(8k^2)$, and at a lower buyer's title subtract $|I^+|(Q-m)/(8k^2)$. The changes
cancel in sum and the rates remain nonnegative. Within each part all titles change alike. Across
the parts buyer $i$ gains $|\int_B Q\,dv_i/v_i(B)-m|/(8k)\ge g/(16k)>4\beta$ in the desired direction.
\end{proof}

\paragraph{Planning on the cake left after refunds.}
A bank may already owe refunds. If their rates are
$a_j$, let $w=1-\sum_j a_j\ge w_*>0$ and $U_i=\int_B w\,dv_i$. We call $w\,dv_i$ the effective measure. To test
$v_i(D)/U_i$ for a recorded $D$, take statistic $w_*\mathbf{1}_D/w$ in this measure. An effective plan of rates $f_j$
and spare $T$ translates into physical rates
$$
a_j+w f_j+(w-w_*)T/k.
$$
They leave constant spare $w_*T$ and the last term cancels in comparisons. Since $w_*v_i(B)\le U_i\le
v_i(B)$, effective lead $4bU_i$ and error at most $\tau_k w_* b U_i$ give physical parameter $w_*b$.

\paragraph{Separating bank-null buyers.}
If some effective rows are null, fix those buyers at their assigned
open favorites and optimize the matching on the remaining buyers and titles. Given entrance
shortfall at most $1/(100k^3)$, each positive buyer loses at most $1/(100k^2)$ against her former title,
and the supporting subsidies total at most $1/4$. Give each positive title another $1/(8k)$. A positive
buyer's former title is still open and still in the positive part. After the supporting subsidies are
paid, her new title yields at least the former title's original score. Her lead over any open fixed
title is therefore at least $1/(8k)-1/(100k^3)>1/(10k)$. The plan has zero shortfall within the
positive part and spare at least $1-1/4-1/8=5/8$. Keep the original matching and promises in
the unspent account. If all rows are null, place all the bank arbitrarily at the favorite matching.

A \emph{host} is a piece that can move intact to a title. A \emph{crop} is the interval removed from it. When
a boundary shift in Lemma~\ref{res:C.4} produces a disagreement, the following lemma withdraws two
crops and compensates their holders fractionally. It then tests whether the bank formed from the
crops and the available chart is large enough to expose that disagreement.

\begin{lemma}[Refunding two crops]\label{res:A.2}
Let disjoint crops $R,Q$ lie in distinct movable hosts, with a further
available chart $C$. Write $R_i=v_i(R)$, $Q_i=v_i(Q)$, $c_i=v_i(C)$ and $D_i=c_i+R_i+Q_i$. Suppose
$Q_i=w_0R_i>0$ for one reader, where $0<w_0\le1$, and $|Q_i-w_0R_i|>\theta D_i$ for another, where $0<\theta\le1$.
The crops may be withdrawn and refunded fractionally without increasing any shortfall beyond the cost
of the two host moves. A fraction $\Delta\ge\theta/2$ of their combined bank $C\sqcup R\sqcup Q$ remains available. If an
earlier bank has unspent value $s_i$, let $U_i=s_i+\Delta D_i$. For $0<d_*\le1/2$, either $D_i\le2d_*s_i/\Delta$ in every
positive effective row, or the combined bank, $R$, or $Q$ has effective-share range at least $d_*\theta/8$. The latter
holds whenever any $\Delta D_i/U_i\ge d_*$.
\end{lemma}

\begin{proof}
For $D_i>0$ write $x_i=R_i/D_i$, $y_i=Q_i/D_i$. The range of $y-w_0x$ exceeds $\theta$, so the range
of $x$ or $y$ is at least $\theta/2$. Move the first host to a title held by a minimizer of $x$ and the second
to one held by a minimizer of $y$. A single title can receive both hosts. Remove the crops, then
return the rates $\min x,\min y$ to those titles on $C\sqcup R\sqcup Q$. Each recipient recovers her own loss,
and no rival values the refund above the withdrawal. Crop-null buyers see no change. Since
$x_i+y_i\le1$, the fraction $\Delta=1-\min x-\min y$ bounds either coordinate range from above. The
three effective shares are $z_i=\Delta D_i/U_i$, $z_ix_i$, and $z_iy_i$, taking the products zero on crop-null rows.
If some $z_i\ge d_*$ and the range of $z$ is less than $d_*\theta/8$, then every $z_i>d_*/2$. Multiplying the
coordinate of range at least $\theta/2$ by $z_i$ preserves range at least $d_*\theta/4-\operatorname{range}(z)\ge d_*\theta/8$. If all
$z_i<d_*$, solving $\Delta D_i=z_i(s_i+\Delta D_i)$ gives the stated bound.
\end{proof}

A payment realizes supporting subsidies with actual cake. Its test either secures the proposed
comparisons or identifies another reason for a division.

\begin{lemma}[Paying for closed comparisons]\label{res:A.3}
On a recorded positive bank $B$, fix a title order for the
grants, and optionally require the tail to lie in one recorded run. Suppose the proposed matching is supported
by subsidies $(p_j)$ of total at most $1/4$ giving designated edges slack at least $h>0$. Assume also that the
saved unspent matching satisfies the entrance tolerance on this bank. One grant reading per open incidence
and $O(k)$ other queries either close every designated comparison with a positive remaining tail of any
prescribed next tolerance $\tau'>0$, or give a measured division on the saved account.
\end{lemma}

\begin{proof}
Choose a reference buyer and a reference tail size $0<b\le\min(h/40,1/40)$. If the tail
must be in one recorded run, place a largest run in reference value last and decrease $b$ to
fit. Set $e=\min(\tau',1)b/10$. In the specified title order cut successive grants of reference sizes
$p_j+(1-b-\sum_l p_l)/k$. Each buyer reads her open grants and the tail. If any reading differs from
the reference by more than $e$, have everyone read that part. Its indicator has range at least $e$ on $B$.
The saved table has affordable support by Section~\ref{sec:A.1}, so Lemma~\ref{res:A.1} divides it while preserving
the unspent account. If every reading passes, the tail value lies in $[b-e,b+e]$ in every row. Every
open shortfall is at most $2e\le\tau'(b-e)$, and a designated rival trails the matched title by at least
$h-2e>30(b+e)$. That title certifies its exclusion.
\end{proof}

\subsection{Finding equal-reference intervals}\label{sec:A.3}
When a proposed comparison changes under a new reader, we want two actual intervals that the
original reader values equally and the new reader values differently.

\begin{lemma}[Two interval tests]\label{res:A.4}
Let $\mu,v$ be two readers of a recorded chart.
\begin{enumerate}
\item For lists $L,R$ of intervals measured by the reference $\mu$, counting multiplicities, suppose $\mu(L)\ge\mu(R)$
and $v(R)>v(L)$. If the lists have $t$ terms in total, $O(t+1)$ queries find disjoint equal-$\mu$ intervals
whose $v$-values differ by at least $(v(R)-v(L))/(6t+4)$. If the result lies on one host, an equal-reference
prefix on a separate spare host, when available, gives distinct hosts at a cost of at most a
further factor two.

\item For $y=m/2^s\in[0,1]$ and a chart $T$ with $\mu(T)>0$, at most $s$ bisections produce a set worth $y\mu(T)$
to $\mu$ and at most $yv(T)$ to $v$. One can also ask for at least $yv(T)$. For $y=2^{-s}$ the set is a chart
interval.
\end{enumerate}
\end{lemma}

\begin{proof}
Compare any zero-$\mu$ interval of $R$ to the empty interval and discard the zero-$\mu$ terms of $L$.
Trim $L$ to equal reference mass, which can only increase the excess in $v$. Concatenate each list
in its own order on a common axis of cumulative $\mu$-value. Split at each join of either list, using
at most one cut and one read for each new join. Counting the zero terms gives at most $3t+2$
equal-reference pairs. One has at least the average excess. Cancel the overlap of that pair. Unless
one interval contains the other, both residuals are intervals. In the containment case the at most
two residual intervals have zero reference value, so compare the larger in $v$ to the empty interval.
This costs at most another factor two. When the pair lies in a single host of reference value $F$, its
common value is at most $F/2$. If an equal-value prefix fits on a separate spare host, comparing it
with each member preserves at least half their difference and gives distinct hosts.

For the second claim, bisect $T$ in $\mu$ and read both halves in $v$. Call them $L,H$ in increasing
$v$-value. For $0<y\le1/2$ request the fraction $2y$ of $L$. For $1/2<y<1$ keep $L$ and request the
fraction $2y-1$ of $H$. In the first case $2yv(L)\le yv(T)$. In the second $v(L)+(2y-1)v(H)\le yv(T)$.
The denominator halves at each step, and zero and one use the existing ends. Reverse the choices
for an upper bound. For a reciprocal power of two one keeps descending through a single half
until it is taken whole.
\end{proof}

In a trial, let the model be the named representative's valuation in the entrance units. The
incoming reader supplies the valuation in which the comparison must be verified. Take a prefix $Z$
on a separate public host with model value $H_Z>0$ and incoming value in $[c,5c]$. The calibration
in Lemma~\ref{res:C.3} gives the bound $2c$ in each participating row. Use the same representative on both
hosts. The unused layout keeps both hosts and a spare intact for either test.
\begin{enumerate}
\item Suppose an interval worth at least $\varepsilon c$ to the incoming reader is worth less than $uH_Z$ in the
model, $0<u\le\varepsilon/40$. On $Z$ take a low-incoming-value window of dyadic fraction in $[u,2u)$,
then trim to the interval's model value. The result is worth at most $10uc$ in the incoming
row. The two intervals already have distinct hosts and differ by at least $\varepsilon c/8$.

\item Suppose the model gives one list a lead of at least $\lambda H_Z$, but the incoming lead is below $\lambda c/8$,
$0<\lambda\le1$. Add a high-incoming-value window on $Z$ to the trailing list, at dyadic fraction in
$(\lambda/4,\lambda/2]$. It costs at most $\lambda H_Z/2$ in the model and adds at least $\lambda c/4$ in the incoming row.
Lemma~\ref{res:A.4} then aligns the reversed comparisons. Each list term, including this window, is
on one host. The resulting equal-model arms already lie on distinct hosts or can be separated
using the spare. If the augmented lists have $t$ terms, Lemma~\ref{res:A.4} loses a factor at most $6t+4$,
and moving to distinct hosts costs at most another factor two. For any $P\ge6t+4$ this retains
at least $\lambda c/(32P)$. Section~\ref{sec:F.3} bounds these list lengths by a fixed polynomial at all calls.
Beyond aligning the lists the two tests use $O(1+\log(1/u)+\log(1/\lambda))$ scalar queries, with
only the applicable scale needed.
\end{enumerate}

\subsection{Rounding rates while preserving prescribed integrals}\label{sec:A.4}
A \emph{color} is a destination for cake, such as a title or a child bank. A \emph{moment} is the integral of a color's
rate against a specified reader and step weight. Rounding replaces that rate by the indicator of
the physical piece sent to the color and aims to preserve the integral.

\begin{lemma}[Preserving finitely many moments]\label{res:A.5}
On a recorded chart, nonnegative step rates for
finitely many colors sum to one. Each of $D\ge1$ prescribed moments integrates one color rate times a
recorded step weight in $[0,1]$ against one of $k$ measures, of mass at most one on the chart. Every boundary
of a rate or weight has readings in all $k$ measures. Measures may be normalized on a larger chart, and a
zero restriction gives zero moments. For $0<e<1$, $O(kD\log(2kD/e))$ queries assign the chart with
error at most $e$ in each moment. If each color names at most $k^{1-c}$ readers for a fixed $c>0$ and $D,1/e$ are
polynomial in $k$, then $O(kD)$ queries and $O(D)$ new public boundaries suffice.
\end{lemma}

For the log-free bound we let a small group read several successive subdivisions before
publishing the few boundaries all buyers need. The following finite statement selects these
boundaries.

\begin{lemma}[Rounding on a private grid]\label{res:A.6}
Each of finitely many coarse intervals has a distribution
on allowed colors and is subdivided into leaves. On every leaf each allowed color contributes a specified
vector in $\mathbb R^d$. The original assignment uses its coarse interval's distribution on each leaf. There exists an
assignment with the same total vector and at most $2d$ marked leaves. Within each coarse interval every run
of consecutive unmarked leaves has a single color. Only marked leaves may retain fractions.
\end{lemma}

\begin{proof}
Call a choice of color distributions on all leaves a layout. If the probabilities have common
denominator $2^s$, express the initial layout as the average of $2^s$ integral layouts, each of one color
per coarse interval. Initially no leaves are marked. Pair the layouts in a pool. For each pair $(A,B)$
list the leaves in chart order with vector equal to $A$'s contribution minus $B$'s. Concatenate the lists
as the columns of a $d$-row matrix $A_0$. By the matrix form of the Hobby--Rice theorem~\cite{HobbyRice}, proved
in Lemma~\ref{res:I.1}, there is a vector $z\in[-1,1]^{\#\text{columns}}$ with $A_0z=0$ and constant sign $+1$ or $-1$ on
every run between at most $d$ exceptional positions.

Each pair supplies one layout to each of two new pools. At a leaf whose column has coefficient
$z_l$, use weights $(1+z_l)/2$ and $(1-z_l)/2$ on the two input distributions for the first output, and
interchange the weights for the second. Summed over all leaves of all pairs, the difference between
the two new pools' total vectors is $A_0z=0$. Their totals also sum to the old pool's total, because
the two mixtures together use each input once at each leaf. Each new pool thus has half the old
total and half the old number of layouts, so its average vector equals the old average. Mark every
exceptional leaf in both outputs. Elsewhere each input is copied once with its inherited marks.
Two consecutive unmarked leaves of one coarse interval come from the same input and have the
same color. Across both pools the total mark count has grown by at most $2d$. Keep the pool with
fewer marks. A pool with at most $2d$ marks in total thus leaves a half-sized pool with at most $2d$,
down to a singleton of the required total vector.

For fixed marks and run colors, the possible marked fractions form a product of simplices
whose image under the total-vector map is compact. The finite union over these choices contains
all limits of dyadic targets. Enumerating the choices and checking linear feasibility finds a layout
for any real input.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{res:A.5}]
Start with the common cells of the rates and weights. Choose a vertex of the
linear constraints preserving each moment and unit total rate on each cell. Freeze cells with just
one positive color. If a fractional cell $A$ has $t_A$ remaining colors, the rank of the equations on
positive variables gives $\sum_A(t_A-1)\le D$. Thus at most $D$ cells remain, with $\sum_A t_A\le2D$. A reader
is active on a cell if she has a moment for a supported color there. Discard unsupported colors
permanently. After subdivision the children inherit the support and the old rates remain feasible.

To subdivide, ask each positive active reader for a half-value mark and use a median of the
marks weighted by their respective cell values, as in Aziz~\cite[Lemma~11]{Aziz2026}. For either child at least half the weight comes
from readers who value it at most half as much as the parent. Its total active mass is therefore
at most three quarters of the parent's. Tied marks and plateaus respect this argument. Read the
child masses in the active rows. A node of zero active mass stays a leaf.

For the general bound bisect every fractional cell once, read the ends in all rows and take a new
vertex. For the sharper bound first build a private tree of $\ell=\max\{1,\lfloor c\log_2(k)/2\rfloor\}$ bisections
in each fractional cell. There are at most $2Dk^{1-c}$ active reader--cell incidences at the roots. The
trees cost $O(Dk^{1-c}2^\ell)=O(kD)$. On every leaf the contribution of each supported color to every
moment is known, because a missing reader contributes zero to the relevant color coordinates.
Lemma~\ref{res:A.6} preserves these moment totals. Freeze its unmarked runs and publish both ends of
every marked leaf, reading each in all rows. This costs $O(kD)$ and $O(D)$ public boundaries. Take
another vertex on the still-fractional leaves with their surviving supports.

Active readership can only shrink down a path, so after $t$ levels any surviving cell has active
mass at most $k(3/4)^t$. Once $Dk(3/4)^t\le e$, give each surviving cell any supported color. Their
combined active mass bounds every error. The first procedure uses $O(kD)$ queries at each of
$O(\log(2kD/e))$ levels. For polynomial $D,1/e$, the second needs only constantly many blocks of
depth $\ell$.
\end{proof}

\section{Turning a fractional division into physical pieces}\label{sec:B}
A fractional division gives each group a rate for its future bank and a lead over titles outside the
group. This appendix turns those rates into disjoint physical pieces and preserves a lead large
enough to cover every future grant to a rival. We round using representative readers and test the
resulting grants in all relevant measures. Each failed test distinguishes two readers that previously
shared a representative. If enough such differences accumulate, we use them to construct a
division directly.

\subsection{Testing a rounded grant in every reader's measure}\label{sec:B.1}
Consider $m=O(k)$ destinations, called colors, with recorded step rates $f_j$ summing to one. Apart
from $h$ identified exceptional colors, suppose the rates span a space of dimension at most $d_0$.
Process the exceptional colors first. In the application $d_0$ is bounded, and there are $h=O(H+1)$
exceptional refund colors, where $H$ is the last trial level and $h+1=o(k^{0.05})$. A budget bounds
the number of ordinary representative classes in one attempt. Section~\ref{sec:B.4} begins another attempt
when this count exceeds the budget and at least doubles that budget. Each ordinary reader
needs all color values within $\eta$ of their targets. Some designated readers need the finer tolerance
$\delta\le\eta$. Maintain a partition of ordinary readers with one representative per class, and include the
designated readers individually in the calculations.

The grants are made one color at a time. If $J$ is the set of waiting colors, $c\in J$ is next, and $C$ is
the remaining cake, put
$$
F_J=\sum_{j\in J} f_j,\qquad p=f_c/F_J,\qquad \phi_j=f_j/F_{J\setminus\{c\}}\quad (j\in J\setminus\{c\}).
$$
At a zero denominator use equal fractions of the relevant color set. In the identity $(1-p)\phi_j=f_j/F_J$,
both sides are then $1/|J|$ when $F_J=0$, and both sides are zero when $F_J>0$ and $F_{J\setminus\{c\}}=0$. The
last color takes the remainder. Select a basis from $1,\phi_j$ in which each of these functions has
coefficients of magnitude at most one. Represent the functions by a matrix, with one row per
interval on which they are all constant, and choose a maximal independent set of rows. Among
column subsets of the same size choose a largest absolute determinant on those rows. Cramer's
rule gives the coefficient bound. A common positive denominator preserves dimension, and the
values on its zero set and the constant add at most two dimensions. Thus at most $d_0+h+2$ basis
functions suffice, and at most $d_0+2$ after all exceptional colors have been granted.

For a physical grant $Y\subset C$ to $c$, test $\int_C g(\mathbf{1}_Y-p)\,dv_i$ for each basis function $g$. Removing $Y$
makes $\phi_j$ the new target on $C\setminus Y$. Test error $e$ changes the intended total for any waiting color by
at most $(d_0+h+2)e$ and also controls the granted mass via the constant. Across $m$ grants this
gives thresholds $e_o=\eta/[2m(d_0+h+2)]$ and $e_f=\delta/[2m(d_0+h+2)]$ for ordinary and designated
readers.

For $R$ representatives in total, including designated readers, the binary decision whether cake
goes to $c$ has $D=O((d_0+h+2)R)$ moments, falling to $O((d_0+2)R)$ after the exceptional colors.
Require error $e_f/4$ for them. While $R<k^{0.95}$, Lemma~\ref{res:A.5} gives $O(kD)$ queries and $O(D)$ new
public ends. Their public readings test the grant in every row. If an ordinary reader fails, her test
and her representative's differ by at least $e_o/2$. Extend the test integrand by zero to the original
chart. It is a recorded step function of absolute value at most one. Its maximal constant chart
intervals are the logical atoms for this test. Adjacent chart components belong to the same atom
when the integrand agrees across their join. With at most $M$ atoms, summation by parts bounds
the test difference by $2M$ times the largest difference of normalized prefix readings. Read a prefix
with difference at least $e_o/(4M)$ publicly. An empty gap of width at least $e_o/(4Mk)$ between the
two values separates these readers. Split every class at the midpoint and retry this color on the
same available cake, keeping the grants already accepted in this attempt. The partition persists
across attempts, so there are at most $k-1$ failures on the original bank.

Each attempt accepts $O(k)$ colors. The budget-doubling rule of Section~\ref{sec:B.4} permits $O(\log(2k))$
attempts. Let $b\ge0$ bound the precision exponent, so that the inverse of the smallest requested
error is $k^{O(b+1)}$. The logical-atom count grows by $O((d_0+2)(b+1)k^2\log(2k))$ beyond the input
count. The input has polynomially many atoms by Appendix~\ref{sec:H}. The moment-rounding depth
depends logarithmically on inverse accuracy. Changing a fixed precision exponent therefore
changes the constant in the atom count, while a common polynomial degree still bounds $M$.
Consequently every separating prefix gap is at least $\eta/P_0^{a_0}$, with an absolute $a_0$ and $P_0=L_0(k+2)$
for a sufficiently large fixed integer $L_0$. Section~\ref{sec:G.4} verifies the accuracy exponents at the calls.

There are $O((h+1)R)$ moments per exceptional step and $O(R)$ afterward. Successful grants
in one attempt cost $O(hk(h+1)R+k^2 R)=O(k^2 R)$. These costs sum geometrically over the
doubled budgets. Up to a last budget of order $R$ there have been $O(R)$ failures. Even charging
$O(k(h+1)R)$ per failure gives $O(k^2 R)$ since $R<k^{0.95}$ and $h+1=o(k^{0.05})$. This includes the last
test that crosses the threshold.

\subsection{Allocating a bank accurately around existing holdings}\label{sec:B.2}
The direct division will offer different pieces to buyers on opposite sides. It also needs to allocate
the rest of the working bank while keeping the holders close to their favorite titles. This is where
we use a price grid.

\begin{lemma}[Accurate allocation with fixed holdings]\label{res:B.1}
Suppose at most $k$ positive buyers have a
recorded bank $V$ and an open matching with row shortfall at most $3(1000k)^{-8}v_i(V)$. Given $b>0$, one
can allocate all of $V$ and assign the titles by an open matching, with open shortfall at most $k^{-b}v_i(V)$.
For sufficiently large $k$ this costs $O((b+1)k^{45/16}\log(2k))$ queries. Each final holder gains at least
$v_i(V)/(2k)-k^{-b}v_i(V)$ over her initial assigned value. For the accuracy conclusion alone it also suffices
that, in the first grid-utility units defined in the proof, the input matching has supporting subsidies of range
at most $a/20$, where $a=10^{-5}k^{-1/16}$.
\end{lemma}

\begin{proof}
In each round, divide the bank into cells with small equilibrium prices and assign whole
cells to buyers. Reserve some cells to set the following round's price units and withhold others to
correct the sizes of the current grants. First consider an arbitrary grid price bound $0<P<1$.

\paragraph{Constructing the grid.}
If the number $p\le k$ of active buyers is zero, finish at the null matching.
If $p=1$, give the bank to its sole title. Otherwise let $V_{\mathrm{grid}}$ be the bank now being priced and
normalize each active measure to one on it for the grid construction. This bank will be $V$ in the first
round and $B_t$ at round $t$. Regard a cut cell as one divisible good of unit supply. Buyer $i$ has income
one and a private fictitious good worth $\delta_0=P/(4k)$ only to her. Use the finite equal-income
equilibrium of Lemma~\ref{res:I.2}. Its utilities $u_i$ maximize $\sum_i\log u_i$ in the Eisenberg--Gale program~\cite{EG}. Adding a cell weakly increases
each buyer's equilibrium utility~\cite[Proposition~2(ii)]{ref5}. The price of good $S$ is $p_S=\max_i v_i(S)/u_i$.
Positive-price goods go only to maximizing buyers, and everyone spends one. Before any real cell
is added, each buyer obtains only her private good and has utility $u_i=\delta_0>0$. To compute the
equilibrium from a recorded table enumerate spending supports on positive-price goods. Along a
support edge $u_i p_S=v_i(S)$ fixes ratios within its connected component. The component income
fixes the price scale. An expenditure flow and the inequalities $v_i(S)\le u_i p_S$ verify the candidate.

Advance along the chart to its next prescribed join or its end. Every buyer with sufficient
value remaining before that boundary marks $Pu_i/2$ from the current start. End the new cell at
the earliest mark, or the prescribed boundary if no mark fits. A cell stopped by a mark raises
$\sum_i\log u_i$ by at least $\log(1+P/2)$ because its attainer can keep her bundle and take this cell. Since
$\delta_0\le u_i\le1+\delta_0$, there are $O(p\log(2k/P)/P)$ such cells at $O(p)$ queries each. A prescribed join
adds at most one other stop. The cell costs at most $P/2$ when cut, and utility monotonicity
preserves this bound at the final prices.

At the final grid $1=\sum_{S\ \mathrm{real}}v_i(S)\le pu_i$, since total spending is $p$. The private good's price
$\delta_0/u_i$ is at most $P/4$. Lemma~\ref{res:I.3} assigns whole goods to maximizing buyers at the same prices
with every buyer's spending differing from one by at most the price of the most expensive
good~\cite{ref6}. Enumeration suffices on the known table. Removing the private good from its owner
leaves a real stack $Z_i$ of price $g_i\in[1-3P/4,1+P/2]\subset[1-P,1+P]$. Place zero-price cells
arbitrarily. Then $v_i(Z_i)=g_iu_i$, $v_h(Z_i)\le g_iu_h$ for all $h$, and, on returning to original units,
$v_i(V_{\mathrm{grid}})/k\le u_i\le(1+\delta_0)v_i(V_{\mathrm{grid}})$.

\paragraph{Withdrawing whole cells.}
We will use this operation twice in a round. Take any disjoint stacks,
including stack remainders, each of price $g_i\le2$, with individual cells of price at most $P$. For
$0\le\lambda_i\le z\le1$ we can withdraw whole cells of price in $[\lambda_i g_i-2P,\lambda_i g_i]$ from each stack, so their
union is worth at most $12z\log(2k)v_h(V_{\mathrm{grid}})$ in every row. Ignore zero-price cells. Arrange the cells
on a circle with their prices as lengths. Start a window of length $\lambda_i g_i$ at a uniform offset and
take the whole cells it contains. Only the two endpoint cells can be lost. Each cell is kept with
probability at most $\lambda_i$, so the expected total in row $h$ is at most $zv_h(V_{\mathrm{grid}})$. A stack contributes at
most $4zv_h(V_{\mathrm{grid}})$ since $v_h(S)\le u_hp_S$ and $u_h\le2v_h(V_{\mathrm{grid}})$. Take independent offsets. In units of
$4zv_h(V_{\mathrm{grid}})$ the contributions $X_i\in[0,1]$ have $\sum_i\mathbb E X_i\le1/4$, whence
$$
\mathbb E\exp\Big(\sum_i X_i\Big)\le\exp((\mathrm e-1)/4)
$$
by $\mathrm e^x\le1+(\mathrm e-1)x$ on this interval. A union bound over the rows gives the asserted constant.
Zero rows or withdrawals need no test. The outcomes change only at cell boundaries, so we can
select one that passes from the stored readings.

\paragraph{One round.}
Keep the initial $k$ for all rounds and put
$$
J=\lceil k^{1/4}\rceil,\quad a=10^{-5}k^{-1/16},\quad s=\frac{a}{10^4J^2},\quad
P=\frac{a}{10^6J\sqrt k},\quad \pi=2P,\quad \gamma=\frac{a}{10^6k^{10}}.
$$
At round $t$ the available cake is $B_t\sqcup L_{t-1}$, initially $B_0=V$, $L_{-1}=\varnothing$. The grid on $B_t$ supplies
utilities $u_i$. The entrance condition requires that the current fixed matching $M$ have supporting
subsidies $q_l$ of minimum zero and range at most $a/20$ in these utility units. Optimizing the initial
matching gives this because its summed shortfall in grid units is at most $3k^2(1000k)^{-8}$, which
bounds the supporting range by Section~\ref{sec:A.1}.

Withdraw fraction $a$ of every stack by the whole-cell rule. Call the union $R$. Each owner's
entitlement $R\cap Z_i$ is worth at least $(ag_i-2P)u_i\ge au_i/2$. Build the next grid on $B_{t+1}=R\sqcup L_{t-1}$
in stack order on $R$, with a join at each stack change and $L_{t-1}$ appended as one chart. Write $u_i^*$ for
its grid utilities and $r_i=u_i/u_i^*$. These disjoint entitlements are unions of next-grid cells whose
prices sum to at most $k$, so $\sum_i r_i\le2k/a$.

The desired price of the grant to $M(i)$ in the old grid is $1-4a+q_{M(i)}+b_i$, with $b_i=sr_i$ for
$r_i\le J$ and $b_i=sJ+3\pi$ otherwise. The remaining stack has price in $[1-2a,1+a]$. The withdrawal
that would leave the desired price is a fraction in $[0,7a]$. On stacks with $r_i\le J$ use the whole-cell
rule. On the other at most $2k/(aJ)$ stacks use Lemma~\ref{res:A.5} to round that uniform fraction to
accuracy $\gamma$ in every positive reader's units on that stack. Let $L_t$ be the union withdrawn.

Write the nominal grant as $1-4a+q_{M(i)}+d_i$. For a whole-cell grant, $b_i\le d_i\le b_i+\pi$, since
at most two endpoint cells were omitted from the withdrawal. For a rounded uniform split take
$d_i=b_i$. In her $u_i$ units the holder gets at least the nominal amount minus $O(\gamma)$, and in her $u_h$
units any reader $h$ values it at most the nominal amount plus $O(\gamma)$. These statements follow from
maximizing ownership for whole cells and $v_h(Z_i)\le g_i u_h$ for the rounded fraction. In particular
every $r_i>J$ has the same maximal $d_i$.

\paragraph{Why the next round starts supported.}
In $u_i^*$ units the grant and the old support give buyer $i$ an
advantage over $M(j)$ of at least $r_i(d_i-d_j)-O(\gamma r_i)$. Temporarily subtract $\Phi(d_j)=d_j^2/(2s)$ from
column $M(j)$. For $r_i\le J$ use the identity
$$
r_i(d_i-d_j)-\Phi(d_i)+\Phi(d_j)=\frac{(d_j-sr_i)^2-(d_i-sr_i)^2}{2s}.
$$
For $r_i>J$ replacing $r_i$ on the left by $J$ gives a lower bound, because $d_i$ is maximal. Thus the sum
of row shortfalls on the corrected table is at most $5k\pi^2/s+O(\gamma\sum_i r_i)<a/1000$, and the range of
$\Phi$ is at most $(sJ+3\pi)^2/(2s)<a/1000$. Support an optimal matching on that table. Its subsidy
range is at most the summed shortfall. Subtract the column corrections $\Phi$ from the subsidies and
shift their minimum to zero. This supports the actual table with range below $a/20$.

In the first round $i$'s then-matched title receives at least $(1-4a-O(\gamma))u_i$, after a preliminary
rematch that cost her at most $3k^2(1000k)^{-8}u_i$. That title remains open and keeps its grant. Since
$u_i\ge v_i(V)/k$, the final shortfall bound against this title implies the claimed gain. Give the round's
grants to their fixed labels. The remaining cake is exactly $B_{t+1}\sqcup L_t$ and the support is already
expressed in the next-grid units. Each buyer is positive on $B_{t+1}$ by her entitlement.

For a fixed reader write $y_t=v_i(B_t)$ and $y_{-1}=0$. The whole-cell bound applies to $R$ and the
whole-cell part of $L_t$, while the uniform withdrawals in $L_t$ together cost at most $(7a+\gamma)y_t$. Thus
$v_i(R),v_i(L_t)\le\xi y_t$ for $\xi=C'a\log(2k)$, an absolute $C'$. We have
$$
y_{t+1}\le\xi(y_t+y_{t-1}),\qquad y_t\le(2\sqrt{\xi})^t y_0
$$
by induction for $\xi\le1$. To finish, keep the supported matching and give the whole remaining bank
to one assigned title. The regret is at most $(1+a/10)y_t+\xi y_{t-1}$. For sufficiently large $k$, $2\sqrt{\xi}\le
k^{-1/50}$, so $\lceil50(b+1)\rceil$ rounds suffice. Per round the grid costs $O(k^2\log(2k)/P)$ including $O(k^2)$
readings at stack joins. The uniform splits cost $O((k/(aJ))k^2\log(2k))$. Both are $O(k^{45/16}\log(2k))$.
\end{proof}

\subsection{Using a measured gap to divide the buyers}\label{sec:B.3}
Suppose a step function $Q:U\to[0,1]$ with $O(k)$ recorded breakpoints has an inverse-polynomial
gap $\Gamma$ between the normalized means of two groups of positive buyers. Section~\ref{sec:B.4} obtains such
a statistic by repeatedly distinguishing readers. The other input is the saved unspent account
of the trial. It has at most $2H+O(1)$ refund titles, residual density $w\ge r_*>0$ with an inverse-polynomial
lower bound, positive-row shortfall at most $N^{-8}$ in residual-bank units for $N=1000k$,
and an actual favorite in every null row, as required in Section~\ref{sec:3}. A title is mixed if it still has open
readers on both sides. We remove these conflicts by offering pieces whose rankings differ across
the gap. The offer must leave enough physical cake to complete the division after the conflict has
been settled.

\paragraph{Preparing the three portions.}
Put $\alpha=N^{-30}$, $h=\alpha\Gamma/(100k^2)$, and $\rho=hN^{-10}$. Choose inverse-polynomial
$e\ll\rho N^{-20}\min\{\Gamma,\tau_{\mathrm{next}},N^{-12}\}$, where $\tau_{\mathrm{next}}$ is the shortfall allowed in the children. In
the first round pay the refunds while rounding two disjoint sets $T,R$. The option pairs will come
from $T$ and the next round will use $R$. If $w\ge r_*>0$ is the residual density after refunds, take
rates $\lambda\alpha,\lambda\rho$ with $\lambda=r_*/8$ and use units $s_i=\lambda v_i(U)$. In every later round the working bank is
the preceding $R$, its value is now $s_i$, and the new $T,R$ have rates $\alpha,\rho$. Call the remainder of the
working cake $L$.

Use Lemma~\ref{res:A.5} to round both mass and $Q$-integral of each reserve to error $es_i$ per row. For
the initial refunds divide this tolerance among the refund labels so total error is at most $es_i$. Read
each new $T,R$ boundary publicly. If there are $O(H+1)$ refund labels as in Section~\ref{sec:B.4}, their total
values require one moment per label per reader, and the two reserve masses and means contribute
only $O(k)$ more moments. Lemma~\ref{res:A.5} therefore gives initial cost $O(k^2(H+1)\log(2k))$, including
public readings. Subsequent rounds cost $O(k^2\log(2k))$ each for these steps. On either reserve
the change in conditional mean is at most $2e/(\rho-e)$ after dividing by its mass. Our tolerance
preserves a gap above $\Gamma/2$ through $k^2$ rounds, more than the $O(\log(2k))$ rounds proved below.
Fix the null buyers at their favorite titles.

\paragraph{Choosing which readers compare.}
At each mixed title start a quota of one for each side. For
sizes $s\le t$, assign to every smaller-side reader $d=\min\{q,\lfloor t/s\rfloor\}$ opposite readers, with disjoint
target sets at that title, where $q$ is the smaller side's current quota. Double it if $d=q$. Each pairing
specifies a triple consisting of the title and its two readers. There are $M\le k^2$ triples per round.

\paragraph{Offering the choices.}
For a triple let $m$ be the midpoint of its readers' $Q$-means on $T$. Make
two pieces there with rates $(1+Q-m)/(2M)$ and $(1-Q+m)/(2M)$. The rates over all $M$ pairs
sum to one. Before rounding, the two readers prefer opposite pieces with differences at least
$(\alpha-e)\Gamma s_i/(4M)$. Use Lemma~\ref{res:A.5} with just these two readers named for each pair, at accuracy
$hs_i/4$. This costs $O(kM)$ including public readings and each named preference still exceeds $hs_i$.
If no title is mixed in the first round, return the whole of $T$ to $L$ and proceed with empty offers.
Then $L\sqcup R$ exhausts the cake left after the refunds.

At each title post a score for each buyer equal to its old holding plus her larger value in each
of its option pairs. Initially $L$ retains over three quarters of each residual value, the old regret was
at most $N^{-8}$ in residual units, and the options add at most $v_i(T)\le(\alpha+e)s_i$ to regret. With the
refunds' errors this is below $3N^{-8}v_i(L)$. In a later round $L$ retains at least $0.9s_i$ and the incoming
regret is below $N^{-12}s_i$.

Use Lemma~\ref{res:B.1} with the posted scores on the positive titles to allocate $L$ to accuracy $es_i$.
This is inverse-polynomial relative accuracy since $s_i/v_i(L)\ge\lambda$ even in the first round. At each
title give the holder her preferred arm in every pair. She realizes her posted score while each
rival title realizes at most its posted score in her row. Consequently her regret is at most $es_i$. In
every triple, a reader whose preferred arm was lost trails at that title by at least $(h-e)s_i$. Close
these incidences and save the unused arms separately. Only $R$ funds later working grants. Since
$v_i(R)/s_i\in[\rho-e,\rho+e]$, the next entrance regret is at most $e/(\rho-e)<N^{-12}$ in its bank units.
In the first round the gain guarantee of Lemma~\ref{res:B.1} and the nonnegative posted options raise
each positive holder's score by at least $v_i(L)/(2k)-es_i$ over her entry holding. This covers every
frozen title with margin $N^{-9}s_i$. Later losses against her previous matched title total less than $2e$
times her first unit.

\paragraph{Counting the triples.}
A smaller-side reader who survives a round closes every one of her
assigned opponents. Charge her triples to those departures. A departing reader can charge her
last $d\le q$ triples to herself and the $q-1$ opponents removed in her side's previous doublings.
Targets within a round were disjoint, so each closure pays at most twice. A quota doubles
$O(\log(2k))$ times. In any other round half the smaller side leaves, or its survivors remove at least
$(s/2)\lfloor t/s\rfloor\ge t/4$ opponents. Each title thus finishes in $O(\log(2k))$ rounds, and the titles proceed
together. Including the first allocation with possibly empty offers, the total is $t_0=O(\log(2k))$.

\paragraph{Allocating the unchosen arms.}
Let $Z$ be their union and $S$ the last $R$. Concatenate the components
of $Z$ as a chart using the public option and $T$ endpoints. We have $v_i(S)\ge\lambda(\rho/2)^{t_0}v_i(U)$,
so $b=O(\log(2k))$ suffices for $k^{-b}v_i(Z)\le ev_i(S)$. Run Lemma~\ref{res:B.1} on $Z$ with empty holdings,
positive readers and all comparisons open. Attach each buyer's grant to her final matched title.
Readers null on $Z$ get empty grants. If all are null, give $Z$ to any positive title. Each buyer's added
value is within $ev_i(S)$ of her largest added rival grant.

Before attachment each rival closed by an option trails its witness by at least $(h-\rho-2e)$
times the unit in that round. A maximum among her initially open positive titles remains open,
since each closed title has a strictly better witness among them. The final matched title is within
$ev_i(S)/(\rho-e)$ of that maximum. After attachment it beats every such rival and every frozen title
by more than $v_i(S)$. The earlier guards already covered all $U$. Every remaining positive title is
now read only by buyers on its holder's side. To divide $S$ proportionally, with $j$ buyers left ask
each for a $1/j$-mark on the remaining chart. Give the earliest marker that prefix. Each other buyer
retains at least $(j-1)/j$ of her remaining value, so every final share is worth at least $v_i(S)/k$ to its
recipient. Pool the shares on each side to form its child bank. The final regret $[e/(\rho-e)+e]v_i(S)$
therefore meets the next entrance tolerance. If $e_{\mathrm{cl}}$ comparisons close, the triples cost $O(ke_{\mathrm{cl}})$.
The initial $O(k^2(H+1)\log(2k))$ reserve preparation and the subsequent $O(k^2\log(2k))$ per round
both fit $O(k^{45/16}\log^2(2k))$, since $H+1=O(1+\log\log k)$ here. The repeated allocations and
the final allocation on $Z$ at cost $O((b+1)k^{45/16}\log(2k))$ fit the same term. Thus the total is
$O(ke_{\mathrm{cl}}+k^{45/16}\log^2(2k))$.

\subsection{Choosing between the proposed division and a measured one}\label{sec:B.4}
An ordinary plan comes from a measured gap, a component split, or a null row. If its largest
group must supply extra representatives for rounding, we prepare a second division inside that
group to account for the extra readings. The receiving child starts with a prescribed plan, in which
its two sides are already specified. Both kinds of plan use the same rounding procedure.

Start with a fractional division on $U$ of parameter $\beta$ and spare $S\ge\beta$. Freeze the null buyers at
their assigned titles. Optimize the planned matching in each positive part. By Section~\ref{sec:A.1} a buyer
loses at most $k\tau_k\beta$ against her previous title, and the subsidies supporting the new matchings
total less than $\beta/8$ over all parts. Add these subsidies and $\beta/(8k)$ at each positive title. All
within-part comparisons are now supported, and every open outside title trails by at least $\beta/(20k)$
in a positive row. Indeed previously separated parts lose at most $O(k^2\tau_k\beta)$ in rematching and
supporting. A formerly within-part null title is covered by the positive-title bonus. Null rows see
no change.

With $P_0=L_0(k+2)$ from Section~\ref{sec:B.1} choose
$$
\Lambda=P_0^{-D_0},\qquad
\gamma_0=\beta/P_0^3,\qquad
\eta=\Lambda^{10}\gamma_0,\qquad
\delta=\Lambda^5\eta.
$$
Give each part a bank at rate $\gamma_0$. A frozen title can receive the null group's bank. An ordinary plan
has $\beta\ge P_0^{-b_0}$ for an absolute $b_0$. For a prescribed plan we require $S\ge3/4$ and $\beta\ge\Lambda^{30}$. First fix the
exponent $a_0$ from the common polynomial degree in the atom count of Section~\ref{sec:B.1}, using the
tolerances $\eta,\delta$. A fixed precision exponent affects only the multiplicative atom bound. Then choose $D_0>\max(a_0+12,b_0+8,T_0+8)$, where
$N^{-T_0}$ is the strongest required next true entrance tolerance. Take $L_0$ and, if necessary, the absolute
population cutoff large enough to absorb the resulting fixed factors. On a first attempt
divide the available balance equally among the titles. After a restart, first set aside the two
families of options described below, then divide the remaining balance equally. Cross margins exceed $20\gamma_0$
before rounding.

The rounding test in Section~\ref{sec:B.1} treats crop refunds as exceptional colors. A measured plan
releases the current fees and gives each title its refund, its effective allocation times the residual
density $w$, and a common balancing rate. Apart from the $2H+O(1)$ crop-refund titles, label and
bank rates lie in the span of the constant, the common functions, $w$, and $wQ_E$, where $Q_E$ is the
separating statistic on the effective bank. Graph and null plans add only constants to the common
functions, and the optional families below add only one statistic. Each refund contributes just its
total value in a row as one moment. This proves the initial $O(k(H+1))$ moment count used in
Section~\ref{sec:B.3}.

\paragraph{How disagreements change the budget.}
Take a largest positive part $C$, and let $s=k-|C|$. The
ordinary readers are the $p$ buyers positive on $U$. Begin with these buyers in one representative
class and budget $8(s+1)$. Round label and bank rates by Section~\ref{sec:B.1}, with accuracies $\eta$ and $\delta$.
Keep the same order of the original chart through all attempts. Within an attempt keep fixed the
designated readers and the statistic for their option pieces. Process exceptional refund labels first,
leaving a bounded span after they are gone.

Let $r$ be the number of ordinary classes and $t$ the number of designated buyers. Before another
cut, stop if $r+t\ge k^{0.95}$. Otherwise, if $r$ has exceeded the budget, designate one member of $C$
from every class meeting $C$, retaining an existing designated buyer when possible. Restart with
budget $2r$. There are $t\ge r-s$ designated buyers. Since $r>8(s+1)$ at a restart and $r\le k$, we
have $s<k/8$ and hence $|C|>k/2$. A prefix test splits each class into at most two, so $r$ is at most
twice the previous budget and successive budgets at least double. Designated readers stay in
distinct ordinary classes as those classes only refine.

The failed tests now supply a statistic that separates these classes. Let $m_0$ be the number of
recorded separating prefixes. For $m_0>0$, average their indicators after giving each a coefficient
from a grid of $P_0^6$ equally spaced values in $[0,1]$. For any two buyers from different classes a
prefix has mean difference at least $\eta/P_0^{a_0}$. With all other coefficients fixed, the proportion of grid
values for that prefix giving an absolute difference below $d=\eta/P_0^{a_0+7}$ in the average is at most
$2m_0dP_0^{a_0}/\eta+2/P_0^6$. Since $m_0\le k-1$ and there are at most $k^2$ pairs, a union bound is less than
one. Enumerating coefficients yields a $Q:U\to[0,1]$ separating every pair of distinct classes by at
least $d$ in normalized physical means. Readings at its breakpoints are already recorded.

If $r+t\ge k^{0.95}$, restore $U$ and its unspent account. There are $r\ge k^{0.95}/2$ ordinary classes. Take
a representative of each class and a central gap between their $Q$-means. Among all positive buyers
it contains a consecutive subgap of width at least $d/(k+1)$, with $\Omega(k^{0.95})$ buyers on each side.
Apply Section~\ref{sec:B.3}. Section~\ref{sec:B.5} charges that work to the two sides of the division.

\paragraph{Why center the options at the median?}
If rounding succeeds after a restart, we must still pay for distinguishing the $t$ designated
buyers. We will give $C$ a prescribed division with many buyers on each side. Use two families
of pieces, $X$ and $Y$, whose rates add to a constant. Giving everyone one of each would cancel
the difference in their rates. Instead, let buyers who strongly prefer $X$ take two copies of $X$,
and likewise for $Y$. With equal supplies we need equally many $XX$ and $YY$ bundles. Buyers
near the median can take the remaining pieces at small loss. This inventory calculation concerns
all $p$ positive buyers, even though only $C$ needs the next division.

At a restart use the separating prefixes recorded so far to fix $Q$ for the attempt. Write
$q_i=\int_U Q\,dv_i/v_i(U)$ and let $c_0$ be the score at rank $\lceil p/2\rceil$ among all $p$ positive buyers in increasing order.
For $X$ and $Y$ respectively, round $p$ copies of $\Lambda(1+(Q-c_0)/4)$ and $\Lambda(1-(Q-c_0)/4)$ along
with the base grants and banks. The options together cost $2p\Lambda<S/4$ before the equal
balancing grants. Process exceptional refund titles first, as in Section~\ref{sec:B.1}. If instead
the stopping threshold is reached, compute $Q$ afresh using all the separating prefixes.

On success each bank is worth $\gamma_0\pm\eta$ in every positive row. The bases alone have
within-part shortfalls at most $2\eta$ and outside margins above $20\gamma_0-2\eta$. This suffices
when there are no options. With options, keep all values in parent bank units until the last step.

\paragraph{One piece separates the buyers.}
In each family separately, take a maximum-weight assignment to the $p$ buyers and supporting
subtractive prices of minimum zero. Every price is at most $2\eta$ by comparison with a free copy.
Write $\theta_i$ for buyer $i$'s best net value in $X$ minus her best net value in $Y$. A family's net
maximum lies between its smallest and largest raw values. Thus
$$
  \left|\theta_i-\tfrac12\Lambda(q_i-c_0)\right|\le 2\eta,
  \qquad\text{with }2\delta\text{ in place of }2\eta\text{ for designated buyers.}
$$
Put $g=\Lambda d/(8p)$. Two designated premiums differ by at least $\Lambda d/2-4\delta>pg$.
The premium at rank $\lceil p/2\rceil$ is within $2\eta$ of zero, since every order statistic changes
by at most the largest perturbation. In sorted order, take the maximal block containing this
rank whose successive gaps are at most $g$. Its width is less than $pg$, so it contains at most
one designated buyer and every premium in it has magnitude at most $3\eta$.

Let $a$ buyers lie above the block and $b$ below. Both counts are at most $p/2$ and their sum
is at least $t-1$. For $a\ge b$, add $x=\max_{\rm block}\theta_i+g/2$ to all $X$ prices.
The $a$ buyers above the block take their assigned $X$ pieces and all others their assigned $Y$
pieces. For $b>a$, use $x=\min_{\rm block}\theta_i-g/2$, so just the $b$ buyers below the block
take $Y$. The adjustment can have either sign and $|x|\le4\eta$. Each buyer now holds a
\emph{primary} net favorite with advantage at least $g/2$ over the opposite family. The smaller
side has $\max(a,b)$ buyers. Each side therefore contains at least $(t-1)/2-s>t/3$ members
of $C$, since $t\ge r-s>7s+8$ at the restart.

\paragraph{The second piece can move with the base.}
Give everyone above the block a second $X$, everyone below a second $Y$, and the block
whatever remains, one each. For $a\ge b$ the unused quantities are $p-a\ge a$ of $X$ and
$a\ge b$ of $Y$. For $b>a$ they are $b\ge a$ of $X$ and $p-b\ge b$ of $Y$. At the original
prices the assigned family loses at most $3\eta$ in net value, by the bound on the block and
monotonicity outside it. Any copy is within $2\eta$ of its family's net maximum in raw value.
Thus the raw shortfall on the second piece is at most $7\eta$.

This error can exceed the entire separating margin. Attach only the second pieces to the
current base titles and rematch these augmented bases within each positive part. Before
rematching their shortfalls are at most $9\eta$ and outside margins at least $20\gamma_0-9\eta$.
Section~\ref{sec:A.1} gives a maximum-weight matching with shortfalls and supporting subsidies at most
$9k\eta$. Now attach each buyer's primary piece to her new title and subtract its adjusted price
from the subsidy. The adjusted prices have range at most $2\eta+|x|\le6\eta$. The supports add, preserving the full $g/2$ advantage across families. The
combined subsidy range and actual within-part shortfalls are at most $R=(9k+6)\eta$.
The physical outside margins exceed $20\gamma_0-(9k+15)\eta>18\gamma_0$, enough to cover
any one outside bank. Frozen titles receive no options and null buyers see no change.

\paragraph{Passing the division to the child.}
In $C$ shift the combined subsidies to minimum zero and divide them by $\gamma_0$ to obtain
constant rates. These spend at most $kR/\gamma_0<1/4$. A buyer values her new bank at
$z_i=\gamma_0\pm\eta$. In child units the comparison error from this change of units is at most
$$
   \frac{R\eta}{\gamma_0(\gamma_0-\eta)}
      \le 20k^2\Lambda^{20}\le\tau_{|C|}\Lambda^{15}.
$$
Since $d>\Lambda\eta$, the advantage $g/(2z_i)>\Lambda^{12}/(32p)$ leaves more than
$4\Lambda^{15}$ after this error. The two primary families therefore prescribe a division of
parameter $\Lambda^{15}\ge\Lambda_C^{30}$, where $\Lambda_C$ is evaluated at $|C|>k/2$.
The actual pre-grant shortfall is at most $R/(\gamma_0-\eta)$ and meets the next entrance tolerance as well.

The parent has paid the crop refunds to the prescribed accuracy. No crop-refund titles remain
on the receiving bank. If $|C|$ is at most half the current phase entrance size, open its new phase
on this bank. Apply the prescribed division immediately. Every buyer in $C$ values the bank at
least $\gamma_0-\eta>0$ in her parent units. Below the absolute size cutoff apply Lemma~\ref{res:A.5}
directly to the base titles and banks with $O(k^2)$ moments at accuracy $\eta$, also in a prescribed
division.

\subsection{What each division costs}\label{sec:B.5}
If all rows are null, finish. Otherwise freeze the null buyers at their favorites. If a frozen part
receives a bank, the outside guards of Section~\ref{sec:B.4} allow one of its titles to take the whole bank.
Let $p$ be the number of positive buyers at entry and let $s=k-\max_l k_l$ count the buyers outside
the largest actual positive child. The triples in Section~\ref{sec:B.3} pair readers from the two positive sides.
Let $e_+$ count their distinct charged comparisons, with $e_+=0$ on an ordinary rounded return.
Including work inherited from an immediate parent, a division costs
$$
O\bigl(k^2(1+\min\{p,s\})+ke_+\bigr).
$$

Each child records the actual scores of its fixed holdings. Section~\ref{sec:B.1} reads the selected grant
ends in every row. For the allocations on $L$ and on the unused arms $Z$ in Section~\ref{sec:B.3}, read each
selected grid end and each new end of a uniform withdrawal in all participating rows. A round of
Section~\ref{sec:B.2} has $O(k\log(2k)/P+k)$ grid ends. It rounds at most $2k/(aJ)$ stacks, with $O(k\log(2k))$
new ends per stack by Lemma~\ref{res:A.5}. Their readings fit the round's $O(k^{45/16}\log(2k))$ cost. Old chart
seams keep their readings when stacks are reordered. Whole-cell assignments and the last grant
of the remaining bank need only sums of these readings. A buyer null on $Z$ values every part of
it at zero. The final proportional cuts on $S$ add at most $O(k^2)$ readings. Thus the approximate
targets certify the allocation's margins, while the published values supply its exact child tables.

First consider a division that keeps its planned parts. Until the first restart or success, Section~\ref{sec:B.1}
uses at most $p$ ordinary representatives and at most twice the initial budget $8(s+1)$. If $p\le s$
no restart is possible. After a restart, the doubled budgets sum to a constant times the last one.
The extra work on a bank that succeeds with $t$ designated readers is $O(k^2t)$ and is charged to
the prescribed division of its largest child. The budgets cannot double indefinitely, and each
prescribed division concerns fewer buyers.

At a large-rank stop the counts before the last refinement were below $k^{0.95}$. By Section~\ref{sec:B.1} and
doubling, preparation has cost $O(k^{2.95})$. There are at least $k^{0.95}/2$ positive representatives, and
each side of the replacement contains $\Omega(k^{0.95})$ buyers. Thus both $p$ and the actual $s$ pay for the
$O(k^{2.95})$ term, while the triples in Section~\ref{sec:B.3} cost $O(ke_+)$.

It remains to pay an inherited charge $O(v^2t)$ from a parent of size $v$. The receiving child has
$k>v/2$ and immediately divides its positive bank, so $p=k$. If it keeps its prescribed parts, each
contains more than $t/3$ buyers by the median calculation in Section~\ref{sec:B.4}. If a large-rank stop replaces the plan, then $t<v^{0.95}$ and
the actual smaller side contains $\Omega(k^{0.95})$ buyers. In either case the displayed charge pays for the
parent. This work is charged at the receiving division even when the child starts a new phase.
Section~\ref{sec:3.5} sums the charges.

\section{Preparing the pieces and completing the last scale}\label{sec:C}

The protocol assigns small test pieces to titles before cutting the large grants that form the rest of
the placement table. This appendix first shows how to choose those destinations, then constructs
the test pieces and their backups. At the last scale a single reader measures the new cake and
completes each trial slot directly.

\subsection{Selecting destinations before the background grants are known}\label{sec:C.1}
For a pair of pieces, one bit per buyer can record which side of a threshold her value difference
occupies. The following purely combinatorial choice determines where to test those bits.

\begin{lemma}[Placing threshold comparisons]\label{res:C.1}
For each of $m$ nonconstant buyer-bit vectors designate a
title of the open graph $G$. The designations can be chosen so that, after choosing one bit arbitrarily for each
vector and deleting that bit's incidences at its designated title, at least $m$ distinct incidences disappear, or
one nonconstant vector is constant among the remaining readers at every title.
\end{lemma}

\begin{proof}
At each title partition its readers by the vectors already designated there, starting with
one cell if nonempty. For each new vector choose a title where both bits occur in a single cell,
designate it there, and refine. If no such title exists, place this and all remaining vectors arbitrarily
and stop. Each successful designation adds at least one cell overall. Surviving readers at a title
agree on all the bits designated there, so at most one cell survives and each extra cell accounts for
a distinct lost incidence. If all designations succeed there are $m$ losses. Otherwise the stopping
vector was constant on every cell and hence is constant on each surviving set of readers.
\end{proof}

\paragraph{Paying the losing bit.}
An \emph{arm} is one member of a pair of pieces. For pair $(P_s,Q_s)$ let $z_{is}$ be
buyer $i$'s value of the first arm minus her value of the second in the placement table. Suppose the
threshold bit $\mathbf{1}_{z_{is}>y_s}$ takes both values, with $|z_{is}-y_s|\ge\alpha$ in every row. Put one arm at the title
chosen by Lemma~\ref{res:C.1}, called the \emph{front}. Fix the other title, called the \emph{mate}. Several pairs can share a
title. Let $e_s=1$ mean that $P_s$ is at its front. Choose a matching and orientations jointly to maximize
the matching score less $\sum_s e_s y_s$ when only the front affects a score. In the chosen orientation a
front edge for the losing bit has forcing loss at least $\alpha$. Indeed reversing its orientation would
improve the adjusted score of every matching through that edge by at least $\alpha$.

If the mate readers' differences lie within $a$ of a reference value $v_s$, use fee $e_s(y_s-v_s)$. For front
and mate holders $i,u$ the adjusted gain from flipping zero to one is $z_{is}-y_s-(z_{us}-v_s)$. Hence
every losing front edge has loss at least $\alpha-a$. This includes a common mate ($a=0$) and a nearly
neutral mate ($v_s=0$, $a\le\alpha/8$). Once orientations are fixed, the fees are constant over matchings.

For a common-reader depot put every mate there. If each pair has score range at least $g$, a
midpoint of a widest consecutive gap gives $\alpha\ge g/(2k)$. Mixed fronts yield distinct losses as in
Lemma~\ref{res:C.1}. A constant-bit front has its correct orientation, since otherwise a flip would improve
the optimum. A maximum matching survives the deletion of losing edges. If every surviving title
is monochromatic in a nonconstant bit, both bits occur among the matched buyers and the graph
divides.

\paragraph{What an orientation can force on a cycle.}
Assign a distinct pair to each of a family of edge-disjoint cycles. Suppose flipping that pair, with the other orientations fixed, changes the alternating
sum of scores on its cycle by at least $g$ in magnitude. One orientation gives absolute sum at least
$g/2$. By averaging over independent flips, enumeration finds an orientation in which at least half
the cycles pass this test. Row and column constants leave the sums unchanged.

On a passing cycle of length at most $2k$, replacing entries by supported slacks changes only
the sign of the sum. Some slack is therefore at least $g/(4k)$, lower-bounding its edge's forcing
loss. We will also use the test with a matching of row shortfall $e\le g/(16k)$ before any supporting
subsidies have been paid. In that case some incidence trails its row's matched title by at least
$g/(8k)$. Otherwise, after subtracting the matched row scores, all entries lie between $-g/(8k)$ and
$e$, so the absolute alternating sum is at most $k(g/(8k)+e)<g/2$. Different passing cycles always
give different incidences.

\begin{lemma}[Placing disagreements]\label{res:C.2}
Suppose $G$ is elementary and each of $m$ pair differences has range
at least $g>0$ among the buyers. Put $t=\min\{m,\max_i\deg(i)\}$. Sites for the pairs can be fixed without
knowing the remaining entries of the placement table. After those entries are known some orientation gives
$\Omega(t)$ distinct edges of forcing loss at least $g/(1000k^2)$, or deleting edges of that loss splits the graph.
\end{lemma}

\begin{proof}
Take $t$ pairs and put $a=g/(20k)$. A mate site for a pair is flat if its readers' differences
for that pair have diameter at most $a$. If at least half the pairs have flat mates, fix one for each of
them. Every score is at distance at least $g/(2k)$ from the midpoint $y_s$ of a widest buyer-score gap.
Choose the fronts by the successive refinements in Lemma~\ref{res:C.1}. A successful front has both bits
and is distinct from the monochromatic mate. Park any unused arms at a fixed depot. Taking
any reader's difference as the reference at each mate, the losing-bit calculation gives loss at least
$g/(2k)-a$. Lemma~\ref{res:C.1} and the surviving maximum matching give the required deletions or
division.

Otherwise assign the pairs with no flat mate to distinct neighbors of a buyer $r$ of degree at
least $t$. At each such title a reader differs from $r$ by at least $a/2$. The full-graph conclusion of
Lemma~\ref{res:E.1} is purely graph-theoretic. It gives $\Omega(t)$ edge-disjoint cycles of total length $O(k)$, each
passing through one of these designated pairs of incidences. Put the first arm at its designated
title. Successive differences of reader scores around the cycle sum to zero, so the other arm can go
at a title with an opposing difference. Its flip changes the alternating sum by at least $a/2$. Park
unused arms at the depot. The cycle test above gives forcing loss at least $a/(8k)>g/(1000k^2)$ on
$\Omega(t)$ distinct edges.
\end{proof}

\subsection{Cutting stock with interchangeable backups}\label{sec:C.2}
A \emph{slot} is a piece set aside for a specified use. The reference buyer $r$ cuts the slots to equal value.
Public slots are read by all buyers. Local backups are read by the buyers who may use them at a
given title. Given $1\le m\le k$, the construction returns one of three kinds of stock. Equal stock has
the same value vector on every available public slot. Comparable stock has $m$ test pairs drawn
from a pool with small diameter in each row. Fine stock has a pool with still smaller diameter,
and each of its $m$ pairs matches an outlier to a slot in that pool. The thresholds are measured
relative to an actual calibration prefix, whose value can depend on the reader.

First handle a nonelementary graph by Section~\ref{sec:A.1} and mixed or all-null banks by Section~\ref{sec:A.2}. Normalize each remaining row to give the entrance bank value one. If two entry readers
disagree by more than the indicated inverse-power tolerance on a recorded piece, read it publicly.
Its indicator gives a measured division by Lemma~\ref{res:A.1} with the original matching kept on the
unaltered bank.

Set $F=N^{-3}$. Cut in the reference buyer's measure a panel of $1000m+100$ public slots, a
calibration slot $W_c$, and two local backup slots per label, each of value $F$. This uses less than
one in total since $m\le k$ and $N=1000k$. Keep the rest for the large base grants. At a genuine
sparse stage take a minimum-degree title as depot $d$. A grouped trial may instead use a depot
with a common reader. Every buyer reads each public slot. Each local slot at title $j$ is read by the
readers of $j$ and of the depot $d$. All users read $W_c$. Test the readings against $F$ to tolerance $\delta_{\rm raw}$
and use the entry division on a failure. The parameter $\delta_{\rm raw}$ tests full slots in entrance-bank units.
The parameters $q$ and $\eta$ set the coarse and fine limits on differences in units of the cutoff prefix.
Section~\ref{sec:G.4} chooses them to satisfy $0<\eta\le q$ and $2\delta_{\rm raw}/\eta<F-\delta_{\rm raw}$.

For each row $i$ let $w_i$ be its median value on the original panel. For each available local reading
$v_i(V)$ mark targets $|v_i(V)-w_i|/(4q)$ and $|v_i(V)-w_i|/(4\eta)$ on $W_c$. Use the start when a target is
zero. For each scale and each slot take its latest mark among the readers concerned. Promote the
$100m$ slots with latest such maxima at that scale, or all if fewer. Read every promoted slot publicly
and repeat the $F$-test. Let $\mathcal S$ comprise the original panel and the promoted slots. For each $V\in\mathcal S$
let $x_V$ be its latest mark on $W_c$ of target $|v_i(V)-w_i|/q$ among all buyers. The cutoff is the prefix
$B$ of $W_c$ ending at the $(|\mathcal S|-20m)$th smallest $x_V$. Write $b_i=v_i(B)$. This same prefix is the original
cutoff reserve $C_0$. In the calibration and last-scale cases $C=C_0=B$ and $c_i=v_i(C)=b_i$. Only the
neutral-packet placement of Section~\ref{sec:F.4} sets aside pieces of $C_0$ and then writes $C$ for its unspent
remainder.

Call $V$ near if $x_V$ is no later than the cutoff. Then $|v_i(V)-w_i|\le qb_i$ in every row. If $B$ is empty,
these slots have the identical value vector $w$ and furnish equal stock with no foreground pairs.
Otherwise a cutoff attainer has $0<b_i\le 2\delta_{\rm raw}/q$. Each of the at least $20m+1$ slots with $x_V$ at or
past the cutoff has a positive deviation at least $qb_i$ in some witnessing row. Name $m$ of them $P_s$
and save a witness for each.

On $\mathcal S$ maximize the number of disjoint slot pairs having a positive difference at least $\eta b_i$ in
some row. If there are at least $60m$, discard pairs incident to the at most $20m$ slots strictly beyond
the cutoff. Use $m$ remaining pairs as the foreground pairs and the other near slots as comparable
stock. All foreground arms are near and all near values have diameter at most $2qb_i$ in row $i$.

Otherwise remove the matching endpoints and the $P_s$ from the near slots. The remaining near
set has diameter at most $\eta b_i$ in every row, because a wider pair could be added to the matching.
For each $P_s$, choose a distinct remaining original-panel mate $Q_s$ on the opposite weak side of its
witnessing reader's median. At least half the original panel started on that side, and fewer than
$20m+120m+2m$ choices have been lost to the cutoff, matching, late slots and previously chosen
mates. Each resulting pair has positive absolute difference at least $qb_i$ in its witnessing row, even if
$b_i=0$. The unused near slots are the fine stock. A regular backup from this stock differs from any
chosen $Q_s$ by at most $\eta b_i$. In all three cases more than half the original panel remains in stock.

The local backups that were not promoted satisfy the following bounds in the rows that read
them. A violation of $|v_i(V)-w_i|\le 4qb_i$ at an unpromoted backup would give $100m$ promoted
slots whose latest $4q$ marks were strictly later than $B$. Each witnessing deviation is at least $4qb_i$,
and is positive also when $b_i=0$. All their $q$ marks would be strictly later than $B$, although at
most $20m$ can be. In fine stock use the same argument with $4\eta$. Pairing those witnesses across
their respective medians in the original panel would give $100m$ disjoint pairs satisfying the $\eta$
threshold, contradicting the upper bound $60m$. Thus fine local backups differ from $w_i$ by at most
$4\eta b_i$. Equal stock gives exact equality by the $4q$ argument. Since $w_i$ lies between the extreme
remaining original-panel readings, any unpromoted backup differs from an eligible public slot
by at most $5e_0 b_i$ in the rows that read it, where $e_0=0,q,\eta$ in equal, comparable and fine stock,
respectively. Replace the at most $200m$ promoted backups from the eligible public stock, using
each physical slot once. At least $500m+50$ original-panel slots remain for this and the constantly
many special slots. Every full slot has reference value $F$. Only monotonicity and attained values
were used, including when a cut has a plateau.

\paragraph{When the reserve can pay for a discrepancy.}
The calibration test and the one-piece placement
in Section~\ref{sec:E.4} use the same estimate from the audit in Section~\ref{sec:F.5}. After a successful withdrawal,
the bank $B'=E\sqcup C\sqcup R$ consists of cake $E$ still held by a trial, a cutoff reserve $C$, and a newly
withdrawn prefix $R$ called the anchor. Write $B_i'=v_i(B')$, $E_i=v_i(E)$, $c_i=v_i(C)$ and $R_i=v_i(R)$.
A nonnegative auxiliary demand $p_i$ is covered in every row, $R_i\ge K_{\rm tax}p_i$. If it attained the final
unextended mark in row $u$, then $R_u=K_{\rm tax}p_u$. Consider the branch where $E_i/B_i'\le 2e_*$ in every
positive row and the $C$-shares differ by at most $\omega$. Otherwise the audit returns on the held cake
or its share difference. If $p_w>\alpha c_w$ for some $\alpha>0$, then for every $B_i'>0$,
$$
  \frac{c_i}{B_i'}\le(\alpha K_{\rm tax})^{-1}+\omega,\qquad
  \frac{R_i}{B_i'}\ge 1-2e_*-(\alpha K_{\rm tax})^{-1}-\omega.
$$
Indeed $c_w/B_w'<1/(\alpha K_{\rm tax})$ and the other cutoff shares are within $\omega$. The audit pays a demand
whose normalized magnitude exceeds $t$ times the cutoff share, with $t>0$ fixed for the stock
type. To see why this happens here, \eqref{eq:F.2} gives $R_u/B_u'\le C_3 K_{\rm tax}g$ for the winning demand,
where $g$ is its magnitude in bank units and $C_3$ is an absolute constant. If $R_u/B_u'>1/2$, then
$g>1/(2C_3 K_{\rm tax})>tc_u/B_u'$ since $K_{\rm tax}t\ll 1$. This is the audit's funding threshold. For an auxiliary
attainer this gives $p_u/B_u'>1/(2K_{\rm tax})$ directly.

\begin{lemma}[One calibration prefix]\label{res:C.3}
Let $C$ be the cutoff reserve, worth $c_i=v_i(C)>0$ to each
participating reader including the reference buyer. A public prefix $Z$ of a separate depot slot satisfies
$c_i\le v_i(Z)\le 2c_i$ in all participating rows, or the trials with fixed placements give a verified return.
\end{lemma}

\begin{proof}
The cutoff test of Section~\ref{sec:F.2} ensures that all participating marks fit. The small-tail audit
of Section~\ref{sec:F.5} permits dropping the held refunds within the return tolerance. Reserve a special
depot slot solely for $Z$, distinct from working slots, spares, payment shells, cutoff and anchor.
Neither trial uses it for replacements or quota pools. The cutoff test of Section~\ref{sec:F.2} ensures that the
participating $c_i$-marks fit on this slot. Read the prefix ending at the latest mark in every incoming
row. Each participating row reaches $c_i$ and some attainer $a$ has equality. If all participating
readings are at most $2c_i$, the two working slots can use $H_Z=v_r(Z)$ in Section~\ref{sec:A.3}.

On failure keep the placements and the ordinary reserve $C$. Set $p_i=|v_i(Z)-c_i|$ in every
incoming row. The statistic $Q=(1+\mathbf{1}_Z-\mathbf{1}_C)/2$ has entrance mean $1/2$ at $a$. A row with
$p_i>F/(100kK_{\rm tax})$ differs from $a$ by $p_i/2$, already an entrance measurement. Otherwise the
demand fits the ordinary anchor. An earlier audit exit or a different winning demand gives its
ordinary return without moving $Z$. If the rebalancing succeeds with small $E$ and no separating
share range, the failing row $w$ has $p_w>c_w$. The estimate just proved with $\alpha=1$ gives $R_i/B_i'>1/2$
throughout the positive rows.

If $p_u$ attains, discard the small held refunds as in Section~\ref{sec:F.5} and now withdraw $Z$ from its
intact host. Since $v_i(Z)\le c_i+R_i/K_{\rm tax}$, null rows remain null. Only the depot holder can lose,
by at most $v_i(Z)/B_i'\le 2/K_{\rm tax}+\omega$. The resulting shortfall is within Section~\ref{sec:G.2} by the tolerance
bounds in Section~\ref{sec:G.4}. On $B'\sqcup Z$ the means of $Q$ at $a,u$ differ by
$$
  \frac{p_u}{2(B_u'+v_u(Z))}\ge\frac{1}{5K_{\rm tax}}\ge x^{15}/5.
$$
Here $2/K_{\rm tax}+\omega\le 1/4$ by Section~\ref{sec:G.4}, so $2(B_u'+v_u(Z))\le(5/2)B_u'$. Also $x=N^{-L}$ is the
inverse-polynomial unit of Section~\ref{sec:G.4}. This gives a measured division on the unchanged entrance
graph.
\end{proof}

\subsection{Moving two arms and supplying the reserve}\label{sec:C.3}
Suppose two intact eligible public slots at the depot contain arms $X,Y$ of equal reference value.
Set $z_i=v_i(X)-v_i(Y)$. Exchanging the arms between the slots changes the first by $-z_i$ in row $i$
and the second by $+z_i$. Deliver these two hosts in either order to distinct targets $j,h$ by exchanging
full slots with home backups or eligible public replacements. Omit a move if the target is the
depot. Before the arm exchange, each whole-slot swap would change an affected entry by only
$O(e_0b_i)$, since both original full slots were read there. Relative to the same baseline the two orders
thus realize opposite signs of $z_{M^{-1}(j)}-z_{M^{-1}(h)}$ in matching weights, up to those entry errors. At
the old hosts only whole-slot readings are needed. If the targets are private, only their readers
need to read the arms.

To distribute the cost of a reserve withdrawal across all titles, shift the boundaries of the
consecutive grants in a separate slot called the \emph{payment shell}. The shifts make each title bear
approximately the same cost in each reader's measure. A failed test supplies the two crops for
Lemma~\ref{res:A.2}.

\begin{lemma}[Withdrawing an anchor by shifting shell boundaries]\label{res:C.4}
Suppose the nonempty anchor
$R$ is in its movable depot host and the payment grants lie consecutively in a distinct movable shell, depot
first. Let $u$ be the reader at whose positive mark the anchor ended. Suppose she values each other grant at
least $F/(4k)$ and the depot anchor $R$ at most $F/(100k)$. Fix the original reserve value $c_i^0$ in each row and
$0<\theta\le 1/3$. The protocol can withdraw $R$ at cost $v_i(R)/k+O(\theta)(c_i^0+v_i(R))$ at each open incidence
while leaving the payment grants consecutive. Alternatively it finds a piece $Q$ disjoint from $R$, a weight
$0<w\le 1$ and an affected reader $i$ with
$$
   v_u(Q)=wv_u(R),\qquad |v_i(Q)-wv_i(R)|>\theta(c_i^0+v_i(R)+v_i(Q)).
$$
\end{lemma}

\begin{proof}
For grant $t\ge 2$ take $w_t=(k-t+1)/k$ and move its prefix $Q_t$ of $u$-value $w_tv_u(R)$ to grant
$t-1$. The mark fits since $v_u(R)\le F/(100k)<F/(4k)$. Read $Q_t$ at every entrance incidence of
both affected titles, even an incidence a trial provisionally retired or pruned. If the strict inequality
in the statement holds, retain $Q_t$ as the witness and undo the transfers. On a pass the error from
$w_t v_i(R)$ is at most $3\theta(c_i^0+v_i(R))$ since $w_t\le 1$ and $\theta\le 1/3$. Set $w_1=1$ for the depot's anchor
withdrawal and $w_{k+1}=0$. The net cost at each title has coefficient $w_t-w_{t+1}=1/k$ with at most
two errors. Its new grant lies between consecutive prefix ends. On failure, the unused source
layout provides both intact hosts. Its available cutoff $C$ has $v_i(C)\le c_i^0$ (equality outside the packet
case), so the failed inequality remains strict for this actual $C$. As $v_u(R)>0$, all the hypotheses of
Lemma~\ref{res:A.2} now hold.
\end{proof}

\subsection{Completing the two trial allocations at the last scale}\label{sec:C.4}
The last scale has no child call. In each working slot the reference measures all new cake, although
the buyers retain individual prices for old holdings. Supporting subsidies and an equal share
of the surplus therefore give an exact modeled allocation. We must verify that allocation in the
incoming measures.

\begin{lemma}[Return at the last scale]\label{res:C.5}
At the entrance and return tolerances in Section~\ref{sec:G.2}, the last scale
completes the allocation, divides on an unspent account with at most two crop refunds, or pays for a list of
deletions and leaves a single positive payment tail as in Proposition~\ref{res:3.2.1}. A funded exchange halves the
degree of a title unless payment gives a division on its saved account. An ordinary placement at a genuine
entrance deletes $\Omega(\min\{m,\max_i\deg(i)\})$ edges or splits the graph. With an incoming private depot it
deletes $m$ distinct public incidences or splits. When a private-price error funds the return, it pays the set of
incidences of reciprocal-degree weight greater than $1/8$ described in Lemma~\ref{res:D.1}.
\end{lemma}

\begin{proof}
Use the initial rules for a nonelementary graph, bank-null buyers and an already common
reader. Otherwise take $m=m_H$, or $m=k$ at bounded population. At a genuine entrance choose
any reference buyer and a minimum-degree depot. Inside a trial the preceding private depot
supplies the reference buyer. Appendix~\ref{sec:D} prices the old holdings before substitution. Section~\ref{sec:F.2}'s
shifted-base test bounds the entrance shortfall on each $W_a$ by $\tau_0 v_r(W_a)$ in unnormalized reference
units, so its common-reader payment fits. The checks in Sections~\ref{sec:F.4}--\ref{sec:F.5} and the tolerances in
Sections~\ref{sec:G.2} and~\ref{sec:G.4} require only a modeled slot allocation as input. Here we supply one directly,
with zero shortfall, empty held chart $E$ and no refunds.

\paragraph{Choosing and checking the ordinary placements.}
Use the fixed placements of Section~\ref{sec:F.4} for
equal stock or a cutoff reserve $C$ on which some row is null. They nominate no ordinary deletions.
For comparable stock all $c_i=v_i(C)>0$. Choose sites by Lemma~\ref{res:C.2}, or by Lemma~\ref{res:C.1} with
common depot, and complete both slots in fixed orientations. At the calibrated exit choose the
orientations on the actual table in $C$ units. A witness and the reference buyer give range at least
$\eta$, so the designated losses are at least $\eta/(1000k^2)$. Reorientation changes entries by $O(mq)c_i$.
The comparable-stock calculation in Section~\ref{sec:F.5}, here with $E=\varnothing$, bounds the subsidies for the
optimizing matching on this orientation.

For fine stock, fix the special hosts and slots, then apply Lemma~\ref{res:C.3} to all buyers. A failed
calibration keeps $C$ in both layouts and follows the lemma's verified exits. If calibration passes,
put $H_Z=v_r(Z)$. Only the first layout needs to exhibit a batch in the model. A face is one movable
stock arm. Its debit mark is a prefix of the working slot worth the face's cap less the incoming
reader's value for that face. Before choosing the sites, give every public face its own mark on
$W_1$ for the site-independent debit cap $F+\delta_{\rm raw}$. For each far pair (a late outlier and its near-stock
mate) there is a reader for whom the interval between its two debit marks has value at least $qc_i$.
Put $u=q/N^6$. If the reference values the interval below $uH_Z$, Section~\ref{sec:A.3}'s low-window test
yields a pair on distinct intact hosts differing by at least $qc_i/8$. Save this signed discrepancy for
the anchor test of Section~\ref{sec:F.5} and finish both slots at fixed placements. If it sets the anchor, the
funded exchange below uses these arms. Otherwise that nominal pair has model score range at
least $uH_Z$, since its two scores coincide in the reference row.

When this low-window check passes for all pairs, use Lemma~\ref{res:C.2} on the nominal scores of
$W_1$, or Lemma~\ref{res:C.1} with a common depot. The latter's mate score is constant, since buyers sharing
an incoming measure reuse their debit marks. In either case the sites are chosen independently
of the background. Use them in both layouts, fix the slot counts, and cut and test the large
bases. Enumerate orientations in the first layout and copy its physical choices to the second. In
both layouts the shifted entrance matching has shortfall at most $\tau_0 v_r(W_a)$. Each face has passed
the original-bank test, and a sufficiently small fraction of $F\tau_0/k$ covers each face debit and its
conversion at either site.

The nominated edges have nominal forcing loss at least $uH_Z/(1000k^2)$ in layout one. Raise
each of their scores by $\ell=uH_Z/N^4$ before supporting the matching. A matching through a
nominated edge gains at most $k\ell$, so the original optimum remains optimal. Total subsidies are at
most $k^3(\tau_0 v_r(W_1)+\ell)$ and fit since $H_Z\le v_r(W_1)$. Completing the slot with those subsidies and
equal surplus gives the matching an exact modeled favorite in every row, ahead of each nominated
rival by at least $\ell$. Complete the second slot without score increases.

Use the incoming upper table in each class to test both layouts' ordinary shortfalls and the
first layout's least marked gap. Put $h=u/(32N^4)$. A marked gap below $hc_i$ calls Section~\ref{sec:A.3}'s
high-window test with $\lambda=u/N^4$, giving a signed discrepancy at least $hc_i/P$ where $P$ bounds the
signed-list coefficient. Include the row's old-price error $b_i$ in $\widehat D_i=\max(D_i,b_i)$, where $D_i$ bounds
the discrepancies detected in the two layouts. The fine-branch funding threshold $t$ compares a
normalized discrepancy to the cutoff share as above and satisfies $t\ll h/(kP)$. At the calibrated
outcome \eqref{eq:F.4} gives $\widehat D_i/c_i=O(t)$ for both layouts, so neither window check could have failed.
Undo the anchor withdrawal and the boundary shifts. Use the first layout even if the rebalancing
was tested on the second, since both have the same intact $C$, no promised fees and no held
cake. Each marked edge has actual gap at least $h-O(t)$ in $C$ units, and the total raw shortfall
is $O(kPt)<h/4$. A payment on $C$ can pay all marks at threshold $h/2$ with boosting increment
$h/(2k)$. In a grouped call these wrong-bit edges occur at titles public at the preceding entrance,
because a private title has constant score under its common incoming measure. If every surviving
title is monochromatic for a nonconstant bit, its two buyer sets separate the graph.

\paragraph{Returns when a test finds disagreement.}
Specialize the decision table in Section~\ref{sec:F.5} to $E=\varnothing$.
If $C=R=\varnothing$, all $\widehat D_i$ vanish and the signed-list bound makes the completed matching a true
favorite in every entry row. On a failed rebalancing test, $\Delta D_i^*/U_i=1$ in each positive row, so
Lemma~\ref{res:A.2} gives the two-crop measurement. On successful rebalancing the bank is $C\sqcup R$ and a
significant held tail is impossible. Its null, share and private-price tests give the stated divisions
or weighted deletions. For a funded signed signal, \eqref{eq:F.3} gives inverse-polynomial range $g$. Here
the reference buyer read both source hosts and every title is an eligible target, which permits the
stronger degree-halving claim below.

\paragraph{Why a funded exchange can halve a degree.}
Let $z$ be the signed vector in units of the paying
bank and put $\zeta=g/(100k^2)$. Compute a candidate subgraph by omitting the entry edges of
baseline forcing loss at least $\zeta$, measured from the maximum matching weight. Keep the entry
graph and its holdings in force while choosing a payment. Each surviving edge has a matching of
loss less than $\zeta$ all of whose edges survive. If the successor is disconnected, pay for these deletions
and divide. Otherwise along a path between two buyers whose $z$-values differ by $g$, some title $j$
has two surviving readers at least $g/k$ apart. Choose $y=z$ or $-z$ so the higher reader exceeds at
least half the original readers of $j$ by $g/(2k)$. In a witnessing matching $M_0$ of this higher reader at
$j$, let $l$ be the title of a globally lowest $y$-reader. Then $l\ne j$. For competing matchings the signed
exchange at $j,l$ has a bonus at $j$ and the opposite bonus at $l$. Placing the globally lowest reader at
$l$ gives $M_0$ the best possible mate term there. Thus the mate term cannot offset the high reader's
advantage at $j$ (the matching-weight formula \eqref{eq:3.3.1}). Install the exchange by Section~\ref{sec:C.3}. The
whole-host error between matchings is $o(g/k)$ by the bound following \eqref{eq:F.3}, since $q/t\ll k^{-3}$ for
comparable stock and $\eta/t\ll k^{-3}$ for fine stock. As $M_0$ started within $\zeta$ of the optimum, each
indicated low reader now has forcing loss above $\zeta$ at $j$. Its affordable payment therefore halves $j$'s
degree or supplies a fresh measurement on the saved account. In an enclosed call buyers sharing
an incoming measure also share their value for these two physical arms and for the paying bank.
The mixed title $j$ must consequently have been public at the preceding entrance.

Section~\ref{sec:F.5}'s shortfall bounds now have zero inherited error and the crop density is at least
$\theta/2$. Lemma~\ref{res:A.3} gives the next tail tolerance. If the tail must lie in one of $J$ runs, a largest run
in the reference measure has share at least $1/J$. Choosing the tail as in Section~\ref{sec:G.4} preserves an
inverse-polynomial measurement on failed payment, since $J$ is polynomial.

\paragraph{Cost of the last scale.}
Only the chosen signed pair needs a global reading. There are $O(km)$
public face marks and readings, and $O(k(m+1)+k\log N)$ terms and window probes in the
selected signed tests. At a genuine entrance home, depot, shell, quota and individual old-price
readings cost $O(|G|+km)$ because $k\deg(d_{\rm dep})\le|G|$ for the minimum-degree depot. At an
enclosed entrance private titles need one incoming reading each. If $e_{\rm pub}$ counts public incidences,
Appendix~\ref{sec:D} costs $O(e_{\rm pub}+k(d_H+1))$. A genuine rebalancing tests the local audiences and the
minimum-degree depot for $O(|G|+k\deg(d_{\rm dep}))$ readings. Order the common-reader quotas by
the inherited blocks. Appendix~\ref{sec:H} counts their enclosing readings. This terminal launch pays for
its cuts, including later readings of individually visible grants. A new boundary of a quota recut
is paid by the enclosing launch that makes it. Neither numerical completion creates a further
trial-tree level.
\end{proof}

\section{Pricing old holdings when buyers share a reader on new cake}\label{sec:D}
In an enclosed trial a group of buyers can use one normalized measure on new cake while
retaining different values for earlier holdings. Querying all their old entries individually at every
scale would be too costly. We fit the private entries by one number per row and one per title,
price the resulting deficits on a working slot, and test the error on the actual bank. A fit that is
inaccurate gives a set of expensive comparisons we can close.

Let $H$ be a class of $h$ buyers with one normalized measure on the current bank. At a title
private to $H$, every open reader belongs to $H$. A perfect matching implies that there are at most
$h$ such titles. Let $A_{il}$ be the fixed score in entrance-bank units, including the entrance subsidy
shift used when cutting the new bases (Section~\ref{sec:G.1}). The true table in this appendix means these
scores in this invocation, together with grants valued by its incoming readers. The private fit
is used when translating old scores to the child's working slot. At a genuine entrance, price
each entry individually. At an enclosed entrance, price public entries individually and keep the
private entries at titles of degree below $d$ exact, where $d$ is the current degree cutoff. Let $E$ be the
remaining private incidences of this class, with weight $1/\deg_G(l)$ for incidence $il$ on the entrance
graph.

Allow a set of exceptions $S\subseteq E$ of total weight at most $1/8$. Minimize $\max_{il\in E\setminus S}|A_{il}-u_i-p_l|$
over $S$, row terms $u_i$ and title terms $p_l$. Enumerating $S$ and solving linear programs on the
recorded table attains a minimum $g$, with $g=0$ if there is nothing to fit. Put $b_H=2g$.

\begin{lemma}[What an inaccurate fit can pay for]\label{res:D.1}
The private scores admit upper bounds with row
errors at most $b_H$, preserving open row maxima and the prescribed matching entries. Across all classes the
private representation uses $O(k(d+1))$ entries and parameters. If $b_H>0$, every optimal support of the
true table, after row and private-title shifts, has a set of edges in $E$ of slack at least $b_H$ in entrance units and
total weight greater than $1/8$.
\end{lemma}

\begin{proof}
Keep exceptions and prescribed matching entries exact. At any remaining fitted entry take
$\widehat A_{il}=\min\{M_i,u_i+p_l+g\}$, where $M_i$ is the open row maximum. The fit differs from $A_{il}$ by at
most $g$, so adding $g$ gives an upper bound. Clipping at the row maximum $M_i$ preserves that
bound and raises no entry by more than $2g$. The row maximum remains $M_i$. Each exception
weighs at least $1/h$, so the exceptions, matching entries, row terms, and title terms together use
$O(h)$ numbers. The low-degree private titles require at most $hd$ more entries.

For the payment guarantee, take an optimal support on the full true entry graph before any
provisional deletion. Every new grant at a private title, including a moved public piece or an
integrated refund, has one value throughout $H$. The paying bank also has one common value
$B_H$. Absorbing the row and title shifts, each nonnegative slack on $E$ has the form $x_i+y_l-A_{il}$ in
entrance units. Suppose edges of slack at least $2g>0$ have weight at most $1/8$. Omit them and
let $L<2g$ be the largest remaining slack (if none remain the error is zero). Moving the fit $x_i+y_l$
down by $L/2$ gives absolute error at most $L/2<g$, contradicting minimality. Slack is a lower
bound on forcing loss. Read off enough qualifying edges to exceed weight $1/8$ from the recorded
scores, class readings and true support. At most $\lfloor h/8\rfloor+1$ names suffice. In positive paying-bank
units the loss bound is $b_H/B_H$.
\end{proof}

\subsection{Representing a deficit by intervals of the working slot}\label{sec:D.1}
For use in a modeled working slot $W$, we need a physically measurable version of each deficit
from its row maximum. Write $\mu$ for the incoming reader, $w=\mu(W)>0$, and $\sigma$ for its modeled
reader. A prefix of $W$ with $\mu$-value $t$ is denoted $P_t$. Clip deficits at $4w$. For a fitted entry the
clipped deficit is $\min\{4w,\max\{0,a_i-p_l\}\}$, where $a_i=M_i-u_i-g$.

For a public or individually stored entry, or one at either cap, represent the clipped value $x$ by
whole copies of $W$ and one residual prefix, empty at zero. Otherwise $0<x=a_i-p_l<4w$. Write
$a_i=m_iw+r_i$ and $p_l=n_lw+s_l$ with integer quotients and remainders in $[0,w)$. Using $\mu$, mark
each distinct remainder just once on the ordered chart. On the periodic concatenation of copies of
$W$, the interval from the column mark in copy $n_l$ to the row mark in copy $m_i$ has value $x$. Since
$0\le m_i-n_l\le 4$, it projects onto at most five intervals counted with multiplicity. Their total value
in either reader $v$ is
$$
  (m_i-n_l)v(W)+v(P_{r_i})-v(P_{s_l}).
$$
Taking $v=\sigma$ gives the modeled price.

Compare the incoming and named representative readings on $W$ and each required prefix,
in their respective intact-entrance-bank units, to tolerance $\delta/6$. Reuse each value throughout the
reader class. On failure read the discrepant set publicly and use its indicator in Lemma~\ref{res:A.1} on
the saved near-favorite account. On success the formula bounds price error by $\delta$, also for the
individually marked entries. This costs $O(1)$ queries per stored number. Reusing identical marks
recovers the exact incoming deficit and its modeled price on plateaus too.

\subsection{Testing the error before deleting comparisons}\label{sec:D.2}
Before choosing the stock, test the fit on the recorded entrance table. Set $b_i=b_H$ in class $H$ and
$b_i=0$ without compression. Let $\delta_{\rm cap}$ be the smaller of the allowed original-unit discrepancies
across all branches and $F/(200k\max K_{\rm tax})$, where $F$ is the reference value of a stock slot and $K_{\rm tax}$
the withdrawal multiplier in Section~\ref{sec:F.5}.

If some $b_i>\delta_{\rm cap}$, apply Lemma~\ref{res:D.1} immediately on this invocation's full entrance graph and
unspent bank. Use the smaller of $b_i$ and an affordable inverse-polynomial forcing threshold. Keep
the near-favorite entrance matching on the unspent account. The payment in Lemma~\ref{res:A.3} pays the
edges on success or gives a measured division on failure.

Otherwise proceed to the stock and the mark comparison of Section~\ref{sec:D.1}. After that comparison
passes, evaluate the compressed and true scores on the same holders, grants and within-class
quota recuts. The compressed fixed score exceeds the true score by an amount in $[0,b_i]$, so
any shortfall or guard worsens by at most $b_i$. Carry this demand into Section~\ref{sec:F.5}. The amount
$K_{\rm tax}b_i\le F/(200k)$ fits on the anchor parent, worth at least $F/2$ by its stock test. If it determines
the final anchor, select the payable edges from the true support on that bank by Lemma~\ref{res:D.1}.

\section{Choosing where to place public pieces in a dense call}\label{sec:E}

At a dense entrance, choose the destinations of the stock pairs from Appendix~\ref{sec:C} before cutting
the two trial layouts. If a pair has a nearly indifferent back, its front can certify the disagreement
on its own. Otherwise alternating cycles can isolate the change at one destination. A final case
uses the trial checks to choose the destination of a single piece.

Let $K$ be the phase entrance size and $k$ the current population, with $K/2<k\le K$. At level
$j$, write $t=T_j$, $d=\lfloor K/t\rfloor$ for the heavy-title threshold, and $G$ for the open graph at entry. An
entrance fixes $G$ for its proposed payments. Only verified deletions change the committed graph.
At a genuine dense entrance $|G|>500K^2/t$, where $|G|$ counts incidences. Write $\mathcal R$ for the buyer
set of a heavy component. The scale choice of Section~\ref{sec:3.2(a)} gives $K/d=o(d)$ uniformly for
sufficiently large $K$.

The reference buyer cuts the stock slots. Each slot has value $F=(1000k)^{-3}$ to the reference
buyer. The \emph{depot} is the title holding the spare slots. The \emph{foreground} consists of the $m$ pairs used to
test placements, where $d\le m\le k$. A front holds the arm used to distinguish readers, and its back
holds the other arm. The foreground pairs are read in every incoming measure. For the current
assignment of readers, a title is private to a class if all its open neighbors use that class's reader.
Other titles are public. Section~\ref{sec:F.2} uses the selected destinations to construct the two disjoint
working slots.

\subsection{Packing cycles through designated titles}\label{sec:E.1}

Fix a buyer $r$ and call each of her neighboring titles a \emph{head}. A disagreement we want to place at a
head $j$ comes from $r$ and a second reader $i_j$ of that title. A cycle using their two incidences $rj$ and
$i_jj$ will compare their values at $j$. We call this specified pair of incidences an \emph{angle}. Lemma~\ref{res:C.2}
uses the full-graph conclusion below. Section~\ref{sec:E.3} will use its heavy-component conclusion.

\begin{lemma}[Packing cycles through chosen titles]\label{res:E.1}
Designate $m$ angles at different heads of $r$, with
$i_j\ne r$ for each. The full elementary open graph contains $\Omega(m)$ edge-disjoint simple cycles of total
length $O(k)$, each using a different designated angle. In the subgraph of a heavy component $\mathcal R$ and its
neighboring titles, suppose every designated $i_j$ has a second heavy incidence. Then the number of cycles is
$\Omega(\max\{m-K/d,0\})$ with the same total-length bound.
\end{lemma}
\begin{proof}
We first find a way out from each designated head. Call $j$ usable if a path can start with $ji_j$
and end at a different head $h(j)$ without visiting $r$ or another head internally. In the full graph,
removing $j$ still leaves $i_j$ connected to $r$ by Lemma~\ref{res:3.3.2}. The first head on such a path supplies the
exit. In the heavy-component graph, remove $r$ and all its heads. If $j$ fails the test, the component of
$i_j$ has no edge to another head. Its second heavy incidence must therefore lead to a surviving title,
all of whose at least $d$ readers belong to that component. Two failed heads cannot give the same
component, since it would then furnish a path between them. There are at most $K/d$ failures.

Color the heads independently red or blue with equal probabilities. Each usable head is red
with its chosen exit blue with probability $1/4$. Choose a coloring that realizes at least this fraction.
Keep those red heads, leaving each attached only by its designated edge. Delete the other red
heads and $r$. Every component containing a selected red leaf still contains a blue head, because
the path chosen to its exit has no internal heads.

In each such component make the selected leaves terminals. If their number is odd, choose one
blue head as an additional terminal. Take a spanning tree and pair the terminals by edge-disjoint
paths. Indeed, proceeding from its leaves to the root, pair the unpaired terminals arriving at
a vertex and send at most one unpaired terminal on to the parent. Each completed path has a
selected leaf at one end and uses its designated edge. Close it through $r$ by its two terminal heads.
This gives a simple cycle. Its two new edges are distinct from the closing edges of every other path
since each terminal was paired only once. There are at least half as many cycles as selected leaves.
Their total length is at most the number of edges of the forest plus two per cycle, hence $O(k)$.
\end{proof}

\paragraph{What a packed cycle can certify.}
Assign each cycle one of its designated angles and a distinct
piece pair. At most $O(1)$ packed cycles meet every title, since their total length is $O(k)$. Discard
these and place each first arm at its designated head and its mate outside the cycle. The flip then
changes the alternating sum by the disagreement at the angle. Later common-reader grants add
only column constants. If each change has magnitude at least $g$ and the modeled row shortfall is
at most $g/(16k)$, the cycle test of Section~\ref{sec:C.1} nominates distinct gaps of at least $g/(8k)$ on at least
half the cycles. The incoming readers will check those nominations on actual cake.

\subsection{Choosing a reference buyer and the destinations of the pairs}\label{sec:E.2}

At a genuine dense entrance, choose a buyer $r$ with more than $100K/t$ heavy
neighbors in a retained component, as guaranteed by Section~\ref{sec:3.3}. Use her as the
reference buyer and as the designated reader of that component.

A reader with just one open heavy incidence at this scale is called \emph{pendant}. Protect that
incidence. As the entry graph shrinks, a buyer reaches heavy degree one at most once, including
buyers at degree one when this scale is first used. There are thus at most $K$ newly protected
incidences in a phase at this scale. At most $2K/d$ heads have more than $d/2$ pendant readers, since
each such reader accounts for only one head. Omit those heads. Among the other heavy neighbors
of $r$ choose $12d$ distinct heads. These are the candidate heads for the remaining placements. This
is possible since $2K/d=o(d)$. At each chosen head at least $d/2$ readers have a second heavy
incidence, and every reader of that head belongs to $\mathcal R$.

Use the cutoff $C$ of Section~\ref{sec:C.2} and set $c_i=v_i(C)$. Section~\ref{sec:F.4} handles null readers before we
divide by these values. Equal stock needs no foreground pairs.

\paragraph{A private back in an enclosed call.}
At the parent's entrance choose a heavy title in a retained component. By the local
rule in Section~\ref{sec:3.2(a)}, that title is still heavy and private to the same class when
the child starts. Use the title as depot and the class's incoming reader as reference
buyer. Every open reader at the depot then sees zero difference between arms of equal
reference value. This remains true as incidences disappear during the call.

For comparable stock this supplies the common back in the threshold construction preceding
Lemma~\ref{res:C.2}. At the exit where the trial checks certify the proposed scores, the construction pays
for $m$ deletions or separates the graph. Every marked front there is mixed, meaning its readers
differ on their bit for a pair. It must have been public at the preceding cutoff, where readers of any
private title used one measure. For fine stock the same depot supplies a back with zero difference
for every pair, so the neutral-back test below also succeeds.

\paragraph{Comparable stock at a genuine entrance.}
Here a private depot is unnecessary. Each comparable
pair has a buyer range of at least $\eta$ in $C$ units, since its difference is zero for the reference
buyer and has magnitude at least $\eta$ for some other buyer. Some buyer has degree at least
$|G|/k>500K^2/(tk)\ge 500d$, and Section~\ref{sec:3.2(a)} supplies $m\ge b^5d/2$ pairs at the dense entrance,
with $b=128$. Lemma~\ref{res:C.2} therefore gives a placement for $\Omega(d)$ distinct incidences or a split.
Fix its two sites per pair before cutting the bases. Run both trials and their checks with fixed
orientations. Choose the final orientations on the true table at the calibrated exit of Section~\ref{sec:F.5},
where the reserve can support their payment. Each flip changes a row-$i$ entry by at most $2qc_i$.
All the flips together change its shortfall by $O(mq)c_i$. The precision bounds of Section~\ref{sec:G.4} leave
enough reserve for the supporting payment. Its physical test pays the comparisons or produces
the measured alternative. All these sites are eligible at a genuine entrance. The full graph had
$O(A_{j-1})$ incidences when the preceding scale failed, the audience bound used at level $j$.

\paragraph{Fine stock with a neutral back.}
Section~\ref{sec:G.4} fixes the back tolerance $e_{\mathrm{back}}$. Say a title is a neutral
back for a pair if every open reader $i$ of that title values its two whole slots within $e_{\mathrm{back}}c_i$ of
each other. If at least $m/4$ of the fine pairs admit such a back, use those pairs in the threshold
construction of Lemma~\ref{res:C.1}. A successful front has readers with both bits, so it differs from its
neutral back. Leave the other faces fixed. Section~\ref{sec:F.4} supplies a piece of the reserve that stays at
each awarded front with one of its arms. At the calibrated exit the resulting gaps pay for $\Omega(m)$
distinct front incidences or give a division. In an enclosed call every paid front was public at the
preceding cutoff since two of its readers differ on an actual pair. The private depot already gave
every enclosed pair a neutral back. Hence the case still to treat occurs only at a genuine entrance.

\subsection{Fine pairs whose two destinations matter}\label{sec:E.3}

Write the fine pairs as $(P_s,Q_s)$. In Section~\ref{sec:C.2}, $P_s$ was the late outlier and $Q_s$ came from the near
panel. Both slots have the same reference value $F$, so the difference read by $r$ is exactly zero.
Any reader witnessing a nonzero difference is therefore distinct from $r$. Besides the ordinary
replacements and the special slots, the near panel supplies a distinct publicly read backup at
each of the $12d$ chosen heads. Use $e_{\mathrm{out}}=e_{\mathrm{back}}$ for a neutral back. Use the smaller $e_{\mathrm{in}}$ to detect
differences at readers with a second heavy incidence. Section~\ref{sec:G.4} fixes these tolerances before the
stock is cut, with $e_{\mathrm{in}}\ll k^{-4}e_{\mathrm{out}}$. The threshold gap of Section~\ref{sec:F.4} exceeds $e_{\mathrm{out}}$.

At least $3m/4$ pairs have no neutral back. Public faces can share a title, so every one of the
$12d$ heads is an admissible back for each pair. Consequently each of these pairs has a reader with
absolute difference greater than $e_{\mathrm{out}}c_i$ at \emph{each} chosen head. Which of these differences can we use
on cycles? Make a bipartite graph of these pairs and the chosen heads. Join a pair to a head if a
nonpendant reader $i$ there sees absolute difference greater than $e_{\mathrm{in}}c_i$.

If this graph has a matching of size at least $d/8$, assign its distinct pairs to its distinct heads.
The nonpendant witness at each head and the reference buyer $r$ give the designated angle. Each
witness has a second heavy incidence, so Lemma~\ref{res:E.1} gives $\Omega(d)$ edge-disjoint cycles of total
length $O(k)$ in the component and its neighboring titles, using $K/d=o(d)$. Use the placements of
Section~\ref{sec:E.1}. Section~\ref{sec:F.4} converts the angles into working-slot units with tolerance $e_{\mathrm{in}}$. For a small
held tail, Sections~\ref{sec:F.4} and~\ref{sec:F.5} verify the resulting nominations on actual cake or find a discrepant
pair for the audit.

If a maximum matching has size below $d/8$, remove both endpoints of each of its edges. These
endpoints cover all edges, since an uncovered edge could be added to the matching. Since $d\le m$,
at least $5m/8$ pairs and at least $10d$ heads remain. Choose one remaining pair $(P,Q)$ and a set
$J$ of $10d$ remaining heads. At each $h\in J$ there are at least $d/2$ nonpendant readers. Every such
reader sees difference at most $e_{\mathrm{in}}c_i$. Yet $h$ is an admissible back and is not neutral, so at that same
head some reader sees difference greater than $e_{\mathrm{out}}c_i$. This reader must be pendant. Her incidence
is the only heavy one through which she can see that difference. The next construction uses this
fact to choose a destination for just $P$ after the trial checks.

\subsection{Paying for the placement of one piece}\label{sec:E.4}

Initially place $P$ at one head $h_0\in J$. Place a different public near-stock backup $D_h$ at every other
$h\in J$. Park $Q$ with the unused faces at the depot, as in Section~\ref{sec:F.2}. Its recorded readings will
be the numerical reference for all candidates. Section~\ref{sec:C.2} guarantees $|v_i(D_h)-v_i(Q)|\le\eta c_i$ for
each of their readers. Fix all other faces and orientations, then cut both layouts' bases for these
slot counts. Keep $P$ and its backups at those sites while comparing the two trials. Only if their
disagreement is used to make a payment will a piece move.

\paragraph{What the trial check must supply.}
With the incoming measures normalized on the entrance
bank, put $p_i=|v_i(P)-v_i(Q)|$ for each reader of a title in $J$, and $p_i=0$ elsewhere. These demands
tell the trial how much payment it might need for the swap. Section~\ref{sec:F.5} checks them along with
its other demands. All other outcomes of that check use the pieces in the fixed placement just
described.

We need three guarantees only in the outcome that pays for this one-piece placement. The
trial must return an unspent bank $B$ in whose units the placement scores can be compared. Put
$B_i=v_i(B)$, write $K_{\mathrm{tax}}$ for the trial's fixed funding multiplier, and set $g_0=1/(2K_{\mathrm{tax}})$. For every
candidate reader with $B_i>0$, let $z_i=(v_i(P)-v_i(Q))/B_i$ be her signed gain from replacing the
near piece by the outlier. The first guarantee is that some candidate has $|z_i|\ge g_0$ and all have
$|z_i|\le K_{\mathrm{tax}}^{-1}$. The second is that every nonpendant reader at a candidate head has $|z_i|\le g_0/1000$.
The third is that the bank can pay for the comparison selected below, including the backup errors.
Section~\ref{sec:F.5} proves these guarantees when it checks the demands and handles null rows before this
normalization.

\paragraph{Testing only the selected placement.}
For $h=h_0$ retain the current placement. For any other $h$,
the candidate exchanges the whole pieces $P$ and $D_h$ and leaves $B$ intact. To compare all candidates,
take the fixed table in $B$ units and replace $P$ numerically by $Q$ at $h_0$. Write $a(M)$ for the resulting
weight of a matching $M$ and $M[h]$ for the buyer to whom it assigns $h$. Placement $h$ has weight
$a(M)+z_{M[h]}$ up to $2\eta$, because only the two changed columns can contribute backup error. In
row $i$ each backup error in the normalized table is at most $\eta c_i/B_i\le\eta$, since the reserve $C$ is part
of $B$. At the threshold $\lambda=g_0/(10^4k)$ the error satisfies $2\eta\le\lambda/100$, as checked in Section~\ref{sec:F.5}.
Proposition~\ref{res:3.3.5} now applies. Every candidate has at least $d/2$ nearly indifferent readers. Each
reader who exceeds their score tolerance is pendant and thus has a protected edge. Together with
the reader of magnitude at least $g_0$, these are precisely the score and incidence conditions that let
the proposition select one head.

The fixed table has $O(A_{j-1})$ genuine-entrance incidences. Read it using the grants and the
pooled pieces recorded in Section~\ref{sec:F.1} and Appendix~\ref{sec:H}, charging constituent grants to the calls that
generated or redivided them. The public readings of $P,Q,D_h$ and $B$ give both changed columns
for every candidate. Make the payment test only for the selected candidate. Success realizes the
progress in Proposition~\ref{res:3.3.5}. Failure uses the discrepant grant or tail on the saved account before
the swap, with the same unspent $B$. The earlier witnesses cover either placement of the entrance
bank.

\section{Constructing and verifying the two trials}\label{sec:F}

Both layouts start from the same saved entrance and reserve disjoint working slots. This preserves the first layout's slot and shell intact in the second, and conversely. The audit can therefore act on a failed check even when its own trial already cut the piece in question. The verified completion, continuation or division must satisfy Proposition~\ref{res:3.2.1} in the incoming measures.

Write $v_i$ for the incoming measure in row $i$, normalized on the entrance bank if positive, and $\sigma_i$ for the modeled measure supplying that row on the child's working chart. The \emph{payment shell} is the stock slot that supplies grants whose boundaries may be shifted. The \emph{anchor} is the piece withdrawn to cover a discrepancy in a stopped trial. The \emph{rebalancing} is the adjustment of grant boundaries that spreads the cost of this withdrawal among the titles. Section~\ref{sec:F.5} gives the tests for accepting this adjustment.

We first record what each slot returned, then compare it in the incoming measures and decide which layout to keep. Appendix~\ref{sec:G} settles a significant held chart. At the last scale Lemma~\ref{res:C.5} completes both slots directly, leaving no such chart.

\subsection{The record at a stopping time}\label{sec:F.1}

Run the two layouts independently from the saved entrance with the trial's fixed
readers. Each layout keeps its own list of child returns. After each child finishes,
the trial applies step~4 of Section~\ref{sec:3.2(a)} to that layout alone. A completion or
division ends the layout even on the last child. For a list of continuations,
the final graph determines whether to stop, while the order of the deletions lets
us follow their witnesses through subsequent grants. The audit either verifies the
selected record as a whole or supplies a new outcome on the saved entrance.

The return record specifies the provisional physical grants, the matching and the chart $E$ still held by the child. For each title $l$, the function $g_l\ge 0$ gives its promised fraction at each point of $E$. The residual density $r=1-\sum_l g_l$ defines the effective measure $r\,d\sigma_i$ in row $i$. The return's shortfall bound applies after accounting for these refunds. A measured account records a statistic and two different means in $r\,d\sigma_i$. A null account identifies the positive and zero rows. A graph division or continuation records its ordered list of witnessed deletions and its positive physical tail. A completion gives every row an exact open favorite on the fully allocated chart. The fractional plan for a division is constructed and turned into actual child banks only at a verified outermost return.

\paragraph{Why the final matching still witnesses an early deletion.}
For a guarded deletion at depth $j$, we require a lead of at least $\gamma_j=12+j/(H+2)$ times the tail's value in the row being tested. A local payment supplies a lead of more than thirty times that value. Consider a comparison retired in a child with lead at least $\gamma_{j+1}\sigma_i(T)$ on the then-tail $T$. If $E\subseteq T$ is the final held chart, all intervening grants together can cost the witness at most $\sigma_i(T)-\sigma_i(E)$. Its lead is therefore still at least $\gamma_{j+1}\sigma_i(E)$. If the witnessing title itself was retired, follow its later witness. Each link remains favorable by the same estimate. The final matched title trails the surviving witness by at most the child's row shortfall, at most $(a_{j+1}/k)\sigma_i(E)$ under the tolerance schedule of Section~\ref{sec:G.2}. This argument applies to a list of any length. Cross-component rivals lacking a witness remain in the division tests.

\paragraph{Which grants reach the enclosing readers?}
At a stop, pool private working-slot grants within each class that used one modeled reader, using the inherited class if substitution was suppressed. Keep public grants, fixed holdings and the tail separate. Recut each pool to the original label quotas in the common measure and in the grant order of Section~\ref{sec:H.1}. Use an empty piece for a zero quota. Once all quotas have been filled, give any unassigned remainder to the last label. It has value zero to the common reader. The incoming buyers check the resulting physical pieces, including that remainder. Later settlement grants become eligible for pooling at the parent's stop.

\subsection{The two working slots and their entrance measurements}\label{sec:F.2}

Let $N=1000k$ and $F=N^{-3}$. Use the stock of Section~\ref{sec:C.2} with $m=\min\{k,m_{j-1}\}$ at a usual entrance, $m_H$ at the last scale, and $m=k$ below the bounded-size cutoff. With an incoming private depot use its common reader as reference buyer. At a direct entrance use a minimum-degree depot, the reference buyer and destinations of Appendix~\ref{sec:E} at a dense scale, and those of Lemma~\ref{res:C.5} at the last scale. Reserve two home backups per title, public faces (pieces that can be moved among titles), and spares. Evaluate each home backup in the distinct incoming measures at its label and at the depot. Read the public panel in its required audiences. The later rebalancing requires the shell readings of one additional buyer, the buyer attaining an anchor mark. Appendix~\ref{sec:H} charges all these queries to this launch.

With $C$ the cutoff reserve of Section~\ref{sec:C.2} and $c_i=v_i(C)$, set $e_0=0,q,\eta$ for equal, comparable and fine stock respectively. The eligible backups have row diameter at most $0,2qc_i,\eta c_i$ in these cases. At home and the depot each differs from an eligible public face by at most $5e_0c_i$. Comparable foreground pairs have normalized range at least $\eta$. In fine stock the late outlier lies outside the backup pool, so its pair can have range at least $q$ even with near-stock diameter $\eta c_i$. Park unused faces at the depot. Equal stock has $C=\varnothing$ and no foreground pairs. An original-bank stock failure sends its indicator to Lemma~\ref{res:A.1}. Mixed positive and null rows use Section~\ref{sec:A.2}.

\paragraph{Keeping pieces available in the other layout.}
Choose distinct eligible public slots from the stock reserved in Section~\ref{sec:C.2} for the working slots $W_a$, comparison spares and payment shells $T_a$ of layouts $a=1,2$, for the common anchor host and, when needed, for the calibration prefix $Z$. Park the unused slots at the depot. Every child grant, continuation and quota recut in layout $a$ takes cake only from $W_a$. Thus at any stopping time the other layout still holds $W_a$, its spare and $T_a$ as whole slots. Both leave the anchor and calibration hosts whole during their trials. A mark records a prefix without assigning it. Fix the sites before measuring the large base grants. Even when the public slots are parked together, the reference buyer's total value for the panel, backups and special slots is $O(kF)=O(k^{-2})$.

For the entrance table $A$, an optimal matching has supporting subsidies $p_l^0\ge 0$ with total $P^0\le k^3\tau_0$ by Section~\ref{sec:A.1}. Shift the base targets and their caps together, as justified in Section~\ref{sec:G.1}. Give title $l$ a shell grant from $T_a$ of reference value $F/k$. If it has $n_l$ other parked slots, its base has reference value
$$
 (1-2F)/k-n_lF+p_l^0-P^0/k.
$$
These amounts are positive and exhaust the uncut remainder. Before debiting reserve withdrawals, the base, shell grants and parked slots together have reference value $1-F$. The remaining mass $F$ is the working slot $W_a$. Let $L=\max_l n_l$. Test the shell, faces and base in the entry audiences against their reference values with error $\delta_{\mathrm{raw}}$. On failure the original-bank readings separate. After passage their respective upper bounds are
$$
 \frac{F}{k}+\delta_{\mathrm{raw}},\qquad F+\delta_{\mathrm{raw}},\qquad
 \frac{1-2F}{k}-n_lF+p_l^0-\frac{P^0}{k}+(L+1-n_l)\delta_{\mathrm{raw}}.
$$
Indeed, when we put the column subsidy $p_l^0$ into the adjusted old score $A_{il}+p_l^0$, the caps of the shell, the $n_l$ slots and the base contribute the same total $(1-F)/k-P^0/k+(L+2)\delta_{\mathrm{raw}}$ at every title. Remove that common total in comparisons. Each cap minus the observed value is a nonnegative debit. A withdrawal from a host debits its actual value there.

Convert these fixed entries into the units of the working slot $W_a$. Use Appendix~\ref{sec:D}'s price for the deficit of an adjusted old score from its open row maximum, clipped at $4v_i(W_a)$. Represent each physical debit separately by an incoming mark and its modeled value on $W_a$, using full chart copies and a residual prefix if needed. The child's fixed entry is the negative sum of those debits in its reader's working-slot units, after removal of the common cap. Each numerical entry is available from the recorded prefix values. For a private offset the formula of Section~\ref{sec:D.1} uses a row mark, a title mark and whole copies of the slot. A continuation adds the values of its grants in the same incoming measures before rescaling to its new tail. The tests of Section~\ref{sec:F.2} compare the cuts in original entrance-bank units. The entrance matching has zero adjusted old deficit. Its normalized shortfall is $O((k\delta_{\mathrm{raw}}+\max_i c_i)/F)$ plus the conversion error, which the entrance tests and Appendix~\ref{sec:G} bound by the child's tolerance. Even giving an entire numerical payer to a clipped entry would leave it behind an entry favorite. Clipping a rival raises its modeled score, which gives a conservative check against that rival. When the trial stops, keep its tested holders. Write $b_i$ for the one-sided error bound from compressing old scores in Appendix~\ref{sec:D}, taking $b_i=0$ when there is no compression. The later anchor will cover this error.

\paragraph{Testing the entrance readings.}
Make the following tests before the provisional allocation starts. Each either validates a new quantity in entrance-bank units or returns a disagreement on the bank that is still intact. The tolerances are fixed in Appendix~\ref{sec:G}.

To fit the payer's entrance tolerance, divide a sufficiently small fixed inverse-polynomial multiple of $F\tau_0$ among the new conversion errors. For each old offset, we use the whole-payer and prefix tests at $\frac{1}{6}$ of its allowance from Appendix~\ref{sec:D}.

A failed raw comparison returns immediately, using the selected set's indicator on the intact entrance bank. A passing raw comparison supplies its entrance allowance.

The one new prefix end in Lemma~\ref{res:C.3} costs $O(k)$ public readings per audience, under the accounting in Appendix~\ref{sec:H}. These include buyers outside the calibration group, whose comparisons with the depot can also change.

We also need the reserve $C$ to be small at a payer entrance. The ordinary cutoff attainer values the reserve at most $2\delta_{\mathrm{raw}}/q$. We compare an excessive reserve reading with that attainer. A difference above the entrance allowance gives a fresh measurement there. Otherwise, $C$ fits the payer tolerance, together with the price and shifted-base errors of Appendix~\ref{sec:G}.

At the sparse bottom, for a requested per-row unspent tolerance $c$, we require the new shortfall and host errors to be below $c\theta/4$ in crop-bank units, or below $c/4$ without crop refunds.

All these bounds have fixed inverse-power exponents.

\subsection{Comparing a representative with an incoming reader}\label{sec:F.3}

The child has checked a matched title against a rival in the representative's measure. Earlier grants contribute two lists of intervals. A held chart contributes both the unused cake and any promised refunds. We need to test their signed sum in the incoming reader's measure. If a large part of the sum is lost in conversion, the next lemma locates two actual pieces that the representative values equally and the incoming reader values differently.

\begin{lemma}[Transferring a signed comparison]\label{res:F.1}
Let $\mu,v$ be readers of a recorded working chart, and let $L,R$ be two lists with $t$ chart intervals in all, counting multiplicities. Let $E$ be a held subchart partitioned into $b_0$ recorded regions with $c_E$ runs in total. A run is an interval in the working chart order and can cross joins of the original physical intervals. Suppose $g$ is constant on each region, $|g|\le 1$, $|a|\le 20$, and
$$
 \mu(L)-\mu(R)+\int_E g\,d\mu\ \ge\ a\,\mu(E).
$$
For $0<\xi\le 1/2$, put $s=\lceil\log_2(1/\xi)\rceil$ and $P_{\mathrm{list}}=1000\bigl(1+t+c_E+(b_0+1)s\bigr)$. Using $O(P_{\mathrm{list}})$ individual queries, one can record pairs of disjoint intervals of equal $\mu$-value. Let $d$ be their largest absolute $v$-difference. The pairs satisfy
\begin{equation}
 v(L)-v(R)+\int_E g\,dv\ \ge\ a\,v(E)-\xi\,v(E)-P_{\mathrm{list}}d.
 \label{eq:F.1}
\end{equation}
When $\mu(E)=0$, one may also ensure $v(E)\le c_Ed$.
\end{lemma}

\begin{proof}
Move the right side of the modeled comparison into the integral, whose integrand is now $g-a$. We replace this integral by intervals so that the signed $\mu$-total remains nonnegative and the signed $v$-total increases by at most $\xi v(E)$.

On a region $T$ write $g-a=\pm(h+x)$ with $h\in\{0,\ldots,21\}$ and $0\le x<1$. Put $h$ copies of $T$ on $L$ for a positive coefficient and on $R$ for a negative one. Lemma~\ref{res:A.4} implements the fractional part as follows.
\begin{itemize}
\item On a positive region round $x$ up to the next multiple $y$ of $2^{-s}$. Add to $L$ a subset of $\mu$-fraction $y$ and $v$-value at most $yv(T)$.
\item On a negative region round $x$ down to such a multiple $y$. Add to $R$ a subset of $\mu$-fraction $y$ and $v$-value at least $yv(T)$.
\end{itemize}
If $\mu(T)=0$, keep the integer copies and use the empty set or all of $T$ for the fractional part, according as the sign is positive or negative. Since $|y-x|\le 2^{-s}\le \xi$, the resulting lists satisfy
$$
 \mu(L')-\mu(R')\ge 0,\qquad v(L')-v(R')\le v(L)-v(R)+\int_E (g-a)\,dv+\xi v(E).
$$
Each bisection adds at most one interior boundary, so the disjoint fractional parts have at most $c_E+b_0s$ runs. Including the integer copies gives at most $T_0=t+22c_E+b_0s$ terms. If the signed $v$-total is negative, Lemma~\ref{res:A.4} finds a disjoint equal-$\mu$ pair whose $v$-discrepancy is at least the deficit divided by $6T_0+4\le P_{\mathrm{list}}$. Otherwise choose the empty pair. Hence $v(L')-v(R')\ge -P_{\mathrm{list}}d$, proving \eqref{eq:F.1}.

The bisections and the list alignment use $O(P_{\mathrm{list}})$ queries. If $\mu(E)=0$, we also pair each run of $E$ with the empty interval. Each such pair has equal $\mu$-value, namely zero, so every run has $v$-value at most $d$, and $v(E)\le c_Ed$.
\end{proof}

\subsection{Calibration and orientation}\label{sec:F.4}

The foreground faces are the pieces whose placements can distinguish buyers. Choose and test their positions as follows. A \emph{calibrated exit} is the case in Section~\ref{sec:F.5} where the held working chart is small and the unspent reserve $C$ can pay for the proposed comparison. The rules below choose a layout before the call. Section~\ref{sec:F.5} proves that its matching is affordable if this exit is reached.

\paragraph{Equal stock and null readers.}
We use no foreground for equal stock. In the other branches, we read $c_i=v_i(C)$ before choosing the two layouts, since the constructions below divide by these values.

Suppose that some required reader is null on $C$. In this case, we choose the two fixed-orientation layouts with cash $C$ and no foreground batch. Every verified graph, measured, null or complete exit is already a return. At a calibrated exit, Section~\ref{sec:F.5} supplies an affordable matching on $C$, which is exact on its null rows. If the rows are mixed, positive and null, this matching gives the null division, and if all rows are null, we complete at this matching. Thus, this choice finishes the invocation. In the remaining cases, all denominators used below are positive.

For comparable stock use the sites in Section~\ref{sec:E.2} and orient the pairs on the restored table in this invocation's incoming measures.

\paragraph{Dense fine stock and the thresholds.}
For dense fine stock, we write
$$
 z_i^s=\frac{v_i(P_s)-v_i(Q_s)}{c_i}
$$
for the score of buyer $i$ on the pair $(P_s,Q_s)$. The reference score is zero. For a threshold placement, we orient each pair so that some score is at least $q$. To give a wrong placement a definite cost, separate the two sides by a threshold $y_s$ away from every score. Put
$$
 \alpha=\frac{q}{30(k+1)}.
$$
The $k$ intervals of radius $\alpha$ about the scores cover less than $q/8$ in total, so we can choose $y_s\in[q/8,q/4]$ at distance at least $\alpha$ from all scores. Both bits of $\mathbf{1}_{z_i^s>y_s}$ occur, since the reference buyer has score zero and, by the witnessing row in the construction of each fine pair in Section~\ref{sec:C.2}, some buyer has score at least $q$ after orientation. We use the sites of Appendix~\ref{sec:E}. Its one-ended placement keeps its named moving arm.

\paragraph{Fine neutral sites, where the threshold is paid with pieces.}
At fine neutral sites the choice will be between the face $P_s$ and the other face $Q_s$ together with a packet. Having every reader value the packet close to the threshold implements the two possible bits with actual pieces. Here, we write $C_0$ for the original cutoff, and $c_i^0=v_i(C_0)>0$. In one incoming reader, we cut disjoint successive packets $I_s$ of fractions $y_s$ of $C_0$, and we read their endpoints in all incoming rows.

Test whether every reader values $I_s$ within $\kappa=\alpha/10$ of the intended fraction, in units of $C_0$. If reader $i$ reports
$$
 \left|\frac{v_i(I_s)}{c_i^0}-y_s\right|>\kappa,
$$
then we use two fixed layouts, with the whole $C_0$ reserved and no variable placements. All earlier audit exits are valid. The calibrated exit has an affordable matching on $C_0$, where the indicator of $I_s$ separates this reader and the cutter by more than $\kappa$, which is a measurement.

Otherwise, we post at the front the larger of $v_i(P_s)$ and $v_i(Q_s)+v_i(I_s)$, and at the back the smaller of the two face values. For the front debit, we increase its cap by $v_i(I_s)$. We want every title to carry the same extra cap in a row, as in Section~\ref{sec:F.2}, so we add the nonnegative debit
$$
 kq\,c_i^0-\sum_{s\ \text{at front } l}v_i(I_s)
$$
at title $l$, which gives every title the same extra cap $kq\,c_i^0$ in this row. We mark each posted debit separately on the working slot. The total addition is at most $kq\,c_i^0$, within the entrance allowance of Section~\ref{sec:F.2}. The entire $C_0$ withdrawal is debited at its original host.

In each stopped layout, we choose the maximizing front packet for its matched holder, in her incoming measure. The pair $Q_s\sqcup I_s$ or the single piece $P_s$ then realizes her posted value exactly. Every rival receives at most its posted front value, and loses at least $(\alpha-\kappa)\,c_i^0$ on a wrong bit. Each physical back exceeds its posted minimum by at most $e_{\mathrm{back}}\,c_i^0$, where $e_{\mathrm{back}}$ is the neutral-back tolerance of Sections~\ref{sec:E.2} and \ref{sec:G.4}. All awarded packets are physical holdings at their front titles.

In the audit, $C$ denotes the remainder of $C_0$ in the layout being used. Because
$$
 \sum_s\frac{v_i(I_s)}{c_i^0}\ \le\ k\left(\frac q4+\kappa\right)<\frac12,
$$
every row has $c_i=v_i(C)\ge c_i^0/2$ in either layout. Outside this construction, the whole announced reserve remains available.

\paragraph{Fine nonneutral cycles.}
For fine nonneutral cycles, we again fix every site before cutting the large bases. These are the face sites of Appendix~\ref{sec:E}, the two working slots $W_1,W_2$ with their comparison spares and shells, and the separate calibration and anchor hosts. We apply Lemma~\ref{res:C.3} to the reference buyer's retained component. On a failed calibration keep both placements fixed and retain the signal from Lemma~\ref{res:C.3} for the audit in Section~\ref{sec:F.5}. On passage, write $H_Z=v_{\mathrm{ref}}(Z)$ for the reference buyer's value of this prefix, and $e$ for the designated angle tolerance.

In trial $a$, we read the two face-debit marks in the reference measure on $W_a$. At the nonneutral reader, their interval is worth at least $e\,c_i$. We want to know whether the working slot sees this interval at a usable length, so we put
$$
 u_{\mathrm{fee}}=\frac e{N^6}
$$
and compare the converted length with $u_{\mathrm{fee}}H_Z$.

If the converted length is below $u_{\mathrm{fee}}H_Z$, then the slot and the reader disagree, and the low-window check in Section~\ref{sec:A.3} gives a signed pair on two intact parents differing by at least $e\,c_i/8$. We store this pair, and we finish the trial in any orientation as a fallback.

Otherwise, the reference marks coincide and flipping the pair changes the cycle sum by at least $u_{\mathrm{fee}}H_Z$. Use the orientation from Section~\ref{sec:E.1} in the two trials. When $v_i(E)\le u_Dc_i$ for every reader, the modeled tail on a nominated cycle is worth at most $5u_DH_Z$. Erasing its refunds costs at most that much and preserves the alternating sums. Since $u_D\ll u_{\mathrm{fee}}/k^4$, the shortfall condition of the cycle test in Section~\ref{sec:C.1} holds. Each passing cycle nominates an edge with modeled gap at least $u_{\mathrm{fee}}H_Z/(8k)$. This branch occurs only at a genuine entrance by Appendix~\ref{sec:E}, so the old entries are individually priced and $b_i=0$.

The check in the incoming measure requires actual advantage $h_D\,c_i$ there, with
$$
 h_D=\frac{u_{\mathrm{fee}}}{N^8},
$$
and we test the least true gap among the nominations of each row. On failure, we apply the high-window check of Section~\ref{sec:A.3} with $\lambda=u_{\mathrm{fee}}/(8k)$. Its pair of equal reference value differs by at least $u_{\mathrm{fee}}\,c_i/N^{C_2}$, for an absolute constant $C_2$ covering the signed-list length. On success, the nominations give distinct verified gaps. This branch uses no neutral-back allowance.

\subsection{Auditing a stopped trial}\label{sec:F.5}

Both trials have stopped. Lemma~\ref{res:F.1} lets the incoming buyers check the modeled comparisons. A failed check can produce a difference on physical cake. The following lemma converts it to a measurement on the saved account, after allowing for refunds.

\begin{lemma}[A measurement on the unspent account]\label{res:F.2}
Suppose $0<w_*\le w\le 1$ is the residual density on $B$, $U_i=\int_B w\,dv_i$, and a recorded statistic $Q:S\to[0,1]$ has physical means $q_i,q_j$ differing by $g>0$ on $S\subseteq B$. The effective account has a statistic with range at least
$$
 \frac{w_*\,g}4\left(\frac{v_i(S)}{U_i}+\frac{v_j(S)}{U_j}\right).
$$
In particular, the range is at least $w_*g/2$ for $S=B$.
\end{lemma}

\begin{proof}
Put $m=(q_i+q_j)/2$ and use the statistic $1/2$ off $S$ and
$$
 \frac12\left[1+\frac{w_*}{w}(Q-m)\right]
$$
on $S$. Its values lie in $[0,1]$ because $w_*\le w$. In row $i$ its effective mean is $1/2+w_*v_i(S)(q_i-m)/(2U_i)$. The corresponding term in row $j$ has the opposite sign, and both $|q_i-m|$ and $|q_j-m|$ equal $g/2$. Subtracting gives the stated range. For $S=B$ each ratio $v_i(B)/U_i$ is at least one.
\end{proof}

\paragraph{Decision order for a stopped pair.}
Read the following tests from top to bottom. Let $E$ be the child's held chart, $C$ the actual reserve of the selected layout, and $R$ the anchor, possibly empty. On a failed boundary shift, $Q_b$ denotes the prefix that failed its test.

One rule applies at every step. Whenever the audit has established the shortfall bound on an unspent account, it resolves the buyers who are null on its effective bank before taking ratios there. If all are null, the matching gives a completion. Mixed nulls give a division. The remaining tests use positive rows. The threshold symbols in the table are specified below and in Appendix~\ref{sec:G}.

\begin{center}
\begin{tabular}{p{.30\linewidth}p{.62\linewidth}}
\hline
Test & Return or next test\\
\hline
Excessive difference on the entrance bank &
Return its measurement on that bank. Otherwise, fund the anchor and check the boundary shifts.\\
A boundary shift fails &
Restore the source layout and test the two refunded crops. A significant crop gives a fresh measurement. For small crops, settle the reserve and verify the child on $E$.\\
All boundary shifts pass &
Use the retained layout. A difference in the shares of $E$, $C$, $R$ gives a measurement. Otherwise, settle the reserve for a significant $E$, or apply one of the two tests below.\\
Small $E$, funded signal &
Pay for its placement or price error, or return its measurement.\\
Small $E$, signal below its trigger or absent &
Restore the anchor, grant $E$ at its prescribed site, and use the calibrated $C$ for the placement or its fixed reserve test.\\
\hline
\end{tabular}
\end{center}

Section~\ref{sec:G.3} verifies the child outcome in the two cases that settle the reserve.
Use Lemma~\ref{res:F.2} for physical measurements and the witness test of Section~\ref{sec:F.1} for a
retained list of deletions.

\paragraph{The transfer lists.}
Recover the two stopped layouts and keep each child's matching $M$. We apply Lemma~\ref{res:F.1} to the following recorded data. On the held chart $E$, we write $g_l$ for the older refunds to title $l$, and
$$
 r=1-\sum_lg_l,\qquad E_i=v_i(E),\qquad s_i=\int_E r\,dv_i.
$$
At completion, $E$ is empty. We write $c_i=v_i(C)$ for the incoming reserve value.

For each matched-minus-rival comparison, we form the two lists on the working slot that give its modeled operands before refunds. Appendix~\ref{sec:D} represents each old deficit's exact clipped value and its modeled price by the same five or fewer chart intervals. Matched deficits are unclipped, and clipping a rival lowers the asserted gap, so a comparison that passes with clipping is a true one. We include the physical grants and marks for the base, shell and face debits, and for the withdrawals from their actual hosts. We use the installed or posted foreground of Section~\ref{sec:F.4}, including the packet maximum and the neutral-back allowance when applicable.

Let $\beta$ be the child's per-row shortfall allowance, which is zero at completion, $u_{j+1}$ for a continuation, and $a_{j+1}/k$ for a division (Section~\ref{sec:G.2}). An ordinary comparison applies Lemma~\ref{res:F.1} with integrand
$$
 g_{M(i)}-g_l+\beta r
$$
and right side zero. This integrand lies in $[-1,1]$, because all refund rates and the residual sum to one. A designated guard has no refunds, and uses the right side $(\gamma_{j+1}-a_{j+1}/k)\,\sigma_i(E)$ from Section~\ref{sec:F.1}, with coefficient below 20, as the lemma requires.

Using the recorded table, we select and probe the worst ordinary deficit, the least guard, and each required kind of nominated gap on the full entry graph, separately in each incoming measure class. The common integral terms are computed from the recorded grants, while the fixed scores retain their individual values. On a modeled null, we also compare each run of $E$ with the empty interval, as in the last sentence of Lemma~\ref{res:F.1}. We evaluate unsubstituted readers directly.

\paragraph{The discrepancy $D_i$.}
Each application of Lemma~\ref{res:F.1} records pairs of pieces that the representative values equally. We take
$$
 D_i=\max|\bar v_i(S)-\bar v_i(T)|
$$
over the equal-reference pairs $(S,T)$ selected in either slot when comparing row $i$'s incoming measure with its modeled reader, including the conversion and nomination tests of Section~\ref{sec:F.4}. Rows sharing those readers use the same probes. Use zero when none differ. Here $\bar v_i$ denotes the incoming valuation in units of the entrance bank. Record the source slot and the two arms of each selected witness so that they can be recovered on physical cake. Let $P_{\mathrm{list}}$ dominate the interval-list coefficient of \eqref{eq:F.1} for these tests. A row null on $E$ in the model satisfies $E_i\le P_{\mathrm{list}}D_i$.

At a dense level every positive signed discrepancy identifies a retained component containing both the tested row and its reference reader. In a transfer-list test, a row keeping its incoming reader gives equal values to the two arms. A different reader can have been substituted only in a retained component. The extra low-window test of Section~\ref{sec:F.4} uses a designated angle of the reference buyer's retained component, and each high-window nomination belongs to a cycle whose buyers lie in that same root by Lemma~\ref{res:E.1}. At the last scale one reference reader serves the whole population.

Restoring individual old scores lowers a matched-minus-rival gap by at most $b_i$, since both one-sided errors are in $[0,b_i]$. There may also be an auxiliary demand $p_i$ on the anchor. It is zero outside the following two mutually exclusive branches.
\begin{itemize}
\item For a failed prefix comparison in Lemma~\ref{res:C.3}, $p_i=|v_i(Z)-c_i|$ is measured in every incoming row. If $p_i>F/(100kK_{\mathrm{tax}})$ in some row, the statistic of that lemma already gives an entrance measurement. For the rows reaching this audit, the demands $p_i$ are at most this threshold and the prefix $Z$ is still at its host.
\item For the one-piece placement of Section~\ref{sec:E.4}, $p_i=|v_i(P)-v_i(Q)|$ on the eligible readers, zero elsewhere. Both full slots passed the original-bank test, so $p_i\le 2\delta_{\mathrm{raw}}$ and $K_{\mathrm{tax}}p_i\le F/(100k)$ by Section~\ref{sec:G.4}.
\end{itemize}
Set $\widehat D_i=\max\{D_i,b_i,p_i\}$. Apply Lemma~\ref{res:F.1} with $\xi=\nu$, the transfer precision of Appendix~\ref{sec:G}. Absorb the old-score error into $P_{\mathrm{list}}$, enlarging this coefficient if needed. Before the host, back and rebalancing allowances, ordinary incoming shortfall is bounded by
$$
 \beta s_i+\nu E_i+P_{\mathrm{list}}\widehat D_i,
$$
and the incoming guard is bounded below by
$$
 (\gamma_{j+1}-a_{j+1}/k)E_i-\nu E_i-P_{\mathrm{list}}\widehat D_i.
$$
The next test measures an excessive discrepancy on the entrance bank, or sets aside enough cake to cover these errors.

\paragraph{Funding the discrepancy.}
We first ask whether the discrepancy is large enough to be returned as it is. Consider a pair attaining
$$
 D_i>\frac F{100k\,K_{\mathrm{tax}}}.
$$
The named representative $a$ has $\bar v_a(S)=\bar v_a(T)$, since normalization preserves equality. Hence, for at least one $X\in\{S,T\}$, the normalized means of $\mathbf{1}_X$ on the intact entrance bank differ by at least $D_i/2$ between $i$ and $a$. We return this fresh measurement on its entrance account.

Section~\ref{sec:D.2} tested excessive price error at entrance. A large $b_i$ already led to a payment, and surviving price demands satisfy $K_{\mathrm{tax}}b_i\le F/(200k)$. Along with the auxiliary demand tests above, the bound on $D_i$ ensures all remaining demands fit the anchor parent.

For each positive demand, mark a prefix of the anchor parent of value $K_{\mathrm{tax}}\widehat D_i$. Use the known left endpoint for every zero target, here and in any later extension. Take the latest of these marks. The prefix $R$ ending there reaches every demand, with equality in an attaining row. Resolve ties among attaining rows and signals by the fixed choices of Section~\ref{sec:3.1}. Without demand take $R=\varnothing$. In that case, or when the chosen signal is $b_u$ or $p_u$, either layout can be retained under the same convention, with the other serving as source. Step~4 of Section~\ref{sec:3.2(a)} orders stops within each layout. An exit carrying a child record uses the list of the layout on which it acts, even when the other stopped for a different reason. For a price or auxiliary attainer the mark is final, with $R_u=K_{\mathrm{tax}}b_u$ or $R_u=K_{\mathrm{tax}}p_u$, respectively.

For a signed attainer the witness consists of two actual pieces, both needed for the exchange. We use the trial that supplied its pair as the source, and we retain the other layout. The interval lists use the source working slot. The window tests of Section~\ref{sec:A.3} can also use the calibration host and the source spare. Section~\ref{sec:F.2} keeps all three whole in the retained layout. If its arms lie on distinct intact public parents, we keep them. If both lie on one parent, the interval tests give disjoint arms, so their equal mass in the named representative's entrance units is at most $(F+\delta_{\mathrm{raw}})/2$. The unused public spare passed the same reader's $F$-test, so it has room for a prefix of that mass. Comparing this prefix with both arms retains at least half their discrepancy, by the triangle inequality, and we take the empty prefix when the mass is zero. In this way, the witness again lies on two intact parents.

We read the signed difference $z_i$ of the retained pair throughout the selected component, or throughout the population at the last scale, and apply the same excessive-discrepancy test to it. Call this set of readers the selected class. If necessary, we extend the anchor once, to cover every $K_{\mathrm{tax}}|z_i|$ in the class. All marks fit, since the anchor parent has incoming value at least $F-\delta_{\mathrm{raw}}$. For a signed attainer in final row $u$, with $R_i=v_i(R)$, we have
\begin{equation}
 R_i\ge K_{\mathrm{tax}}\widehat D_i,\qquad
 R_i\ge K_{\mathrm{tax}}|z_i|\ \text{ in the selected class},\qquad
 R_u\le C_3K_{\mathrm{tax}}|z_u|.
 \label{eq:F.2}
\end{equation}
The last inequality follows from the retained fraction at the original attainer, or from equality at the extending mark. The signed difference at the representative is zero. A price or auxiliary attainer satisfies the first bound with $R_u=K_{\mathrm{tax}}b_u$ or $R_u=K_{\mathrm{tax}}p_u$, respectively.

\paragraph{Distributing the cost of the withdrawal.}
The boundary adjustment distributes the cost of the anchor withdrawal evenly across titles. For a nonempty anchor, we read the retained layout's payment grants in row $u$. They have reference value $F/k$, and $R_u\le F/(100k)$, so the grants can carry the rebalancing unless a grant is insufficient in row $u$. An insufficient grant separates $u$ from the reference buyer on the entrance bank, which is again a measurement.

We apply Lemma~\ref{res:C.4} on the frozen entrance graph, also at incidences that are temporarily retired or pruned. We test each prefix $Q_b$ at both affected titles to tolerance
$$
 \theta\,\bigl(c_i^0+R_i+v_i(Q_b)\bigr),
$$
using the common original reserve value $c_i^0$. In the packet case of Section~\ref{sec:F.4}, the two available reserves each lie between $c_i^0/2$ and $c_i^0$. Otherwise, $c_i^0=c_i$. After passing, the net cost at each affected incidence is
$$
 \frac{R_i}k+O(\theta)\,(c_i+R_i).
$$
The common part $R_i/k$ cancels in every comparison between titles, which is the purpose of the rebalancing.

\paragraph{Choosing the unspent layout after a failed rebalancing test.}
Suppose that one of the transfers of the rebalancing fails. We undo all tentative transfers. In the source layout, the anchor parent and the shell containing the tested prefix are both intact, as we arranged in Section~\ref{sec:F.2}. We swap the two hosts and withdraw the two crops, the anchor $R$ and the tested shell prefix $Q_b$. Refund them by Lemma~\ref{res:A.2}, using the available $C$ of this source layout. The failed inequality remains strict with $c_i$ in place of $c_i^0$.

We put
$$
 s_i=\int_E r\,dv_i,\qquad D_i^*=c_i+R_i+v_i(Q_b).
$$
The effective unspent value is
$$
 U_i=s_i+\Delta D_i^*,\qquad \Delta\ge\frac\theta2.
$$
Beyond the inherited shortfall and $\nu E_i$, the error is at most
$$
 P_{\mathrm{list}}\widehat D_i+O(e_0+ke_{\mathrm{back}})\,c_i,
$$
including the two host moves. Here, $\widehat D_i\le D_i^*/K_{\mathrm{tax}}$ and $c_i^0\le 2c_i\le 2D_i^*$. The choices in Appendix~\ref{sec:G} pay these errors in $U_i$ units.

We handle effective nulls immediately, as in the general rule. Then we ask whether the crops are a significant part of the account. If $\Delta D_i^*/U_i\ge d_*$ in any positive row, Lemma~\ref{res:A.2} supplies a fresh range of at least $d_*\theta/8$ in this account, and we return this measurement, keeping both crop refunds. Otherwise, $D_i^*\le 2d_*s_i/\Delta$ throughout, which is the small-crop case of Appendix~\ref{sec:G}. There, the reserve is settled and the child is verified on $E$.

\paragraph{The retained layout after successful rebalancing.}
Suppose now that the rebalancing succeeds, which includes the case of an empty anchor. We keep the retained layout. Its physical and effective values are
$$
 B_i=E_i+c_i+R_i,\qquad U_i=s_i+c_i+R_i.
$$
Beyond the inherited shortfall and $\nu E_i$, the error is at most
$$
 P_{\mathrm{list}}\widehat D_i+O(k\theta)\,(c_i+R_i)+O(ke_{\mathrm{back}})\,c_i.
$$
The anchor bound \eqref{eq:F.2} and $c_i^0\le 2c_i$ make this affordable in $U_i$ units. Again, we handle effective nulls first.

The next tests compare the three physical shares
$$
 \frac{E_i}{B_i},\qquad \frac{c_i}{B_i},\qquad \frac{R_i}{B_i}
$$
across the positive rows. A range above $\omega$ gives its ordinary indicator to Lemma~\ref{res:F.2}, producing an effective range above $r_*\omega/2$, where $r_*=\theta/4$ is the uniform lower bound on the residual density established in Section~\ref{sec:G.4}. Otherwise, all three physical ranges are at most $\omega$. If every $E_i/B_i\ge e_*$, the return is significant, and Appendix~\ref{sec:G} pays a measured or graph return on the corresponding restored layout.

\paragraph{The small held tail.}
If the significance test fails, some positive row has $E_i/B_i<e_*$. The passed share test and $\omega<e_*$ imply $E_i/B_i\le 2e_*$ in every positive row. Forgetting the old refunds on $E$ costs at most $E_i$ in row $i$'s shortfall. We test whether the anchor's signal can pay for a placement on the remaining bank.

For a nonempty anchor, let $g$ be the attaining signal in raw-bank units, which is either $|z_u|/B_u$, $b_u/B_u$, or $p_u/B_u$ for the auxiliary demand. Put $c_0=c_u/B_u$. Call the signal \emph{funded} if $g\ge tc_0$, with the trigger $t$ of Appendix~\ref{sec:G}. In the funded case, the three shares of row $u$ sum to one and the share of $E$ is at most $2e_*$, so the anchor bounds \eqref{eq:F.2} and $c_0\le g/t$ give
\begin{equation}
 1-2e_*\ \le\ c_0+C_3K_{\mathrm{tax}}\,g,\qquad
 g\ \ge\ \frac{1-2e_*}{t^{-1}+C_3K_{\mathrm{tax}}}.
 \label{eq:F.3}
\end{equation}
Thus, a funded signal is bounded below by a fixed quantity in raw-bank units, and we can spend it. How we spend it depends on the attainer.

For a private-price attainer, each new private grant has one value throughout its incoming class. We apply Lemma~\ref{res:D.1} to the full entrance graph with these grants. Its chosen edges have total reciprocal-degree weight above $1/8$ and force a loss of at least $g=b_u/B_u$ in paying units. The matched row error $b_i/B_i\le 1/K_{\mathrm{tax}}$ fits the support. We test the payment for these edges. Failure gives the measured alternative on the saved account.

A winning $p_u$ gives the failed-calibration measurement of Lemma~\ref{res:C.3} or the one-piece payment verified at the end of this section.

For a signed attainer, Section~\ref{sec:C.3} installs the two intact parents at its class's private labels. Their range is at least $g$, and the $B$-unit entry error is $O(e_0)(c_0+\omega)$. Since $c_0\le g/t$ and $K_{\mathrm{tax}}t\ll 1$, the ratios $q/t$ and $\eta/t$ in Appendix~\ref{sec:G} make the error summed over a matching fit the signed exchange. The raw shortfall is
$$
 O\left(e_*+k\theta+ke_{\mathrm{back}}+\frac{P_{\mathrm{list}}}{K_{\mathrm{tax}}}\right).
$$
Whole-host error bounds use $c_i^0\le 2c_i$ in whichever layout is retained. In a dense call, we use the exchange of Proposition~\ref{res:3.3.4}. At the last scale, we use the two arbitrary targets giving degree halving in Lemma~\ref{res:C.5}. In either case, we physically test the payment for that choice.

\paragraph{The calibrated reserve.}
If the anchor is empty or $g<tc_0$, the payment uses the reserve $C$. We bound its share of the unspent account in every row.

If $g<tc_0$, the bound on the attaining row gives $R_u/c_u\le C_3K_{\mathrm{tax}}t$ for each possible kind of attainer. Thus, $c_0\ge (1-2e_*)/(1+C_3K_{\mathrm{tax}}t)$ when the anchor is nonempty. With an empty anchor, the $C$-share itself exceeds $1-2e_*$ in every row. Using the range test on raw shares and $\omega\ll e_*t/K_{\mathrm{tax}}$, we obtain throughout
\begin{equation}
 c_i>0,\qquad \frac{\widehat D_i}{c_i}=O(t),\qquad
 \frac{E_i}{c_i}=O\bigl(e_*(1+C_3K_{\mathrm{tax}}t)\bigr).
 \label{eq:F.4}
\end{equation}
So every discrepancy, and the whole held chart, are small in $C$ units.

We restore the anchor and undo the boundary shifts, grant all of $E$ to its prescribed label, and pay from $C$. We now check, in each kind of stock, that the placements of Section~\ref{sec:F.4} give forcing losses on this invocation's table.

In comparable stock all pairs have their two sites fixed and the whole $C$ remains available. Start from the individual entrance scores $A_{il}$ before the base-subsidy shift of Section~\ref{sec:G.1}. These numbers were saved before the private fit of Appendix~\ref{sec:D}. The fit and its measured debits supplied the fixed numbers for the child on $W$. Only that trial used the fitted table. To restore this invocation's table, add the incoming readings of its base and shell grants, the parked faces after restoration, its stopped-slot grants after the recut in Section~\ref{sec:F.1}, and $E$ at its prescribed label. Divide the row by $c_i$. This works at an enclosed entrance as well. Its own $A_{il}$ were the numbers supplied by its parent or updated from subsequent recorded grants. If the payment succeeds, it leaves a lead larger than the remaining tail. The parent tests that lead against its own saved scores under Sections~\ref{sec:F.1} and \ref{sec:G.3} before it retains the deletion. Both faces of each pair were read publicly. Flipping it adds their recorded difference at one site and its negative at the other, so every candidate table is known. Section~\ref{sec:E.2} applies Lemma~\ref{res:C.2}, or the common-back construction of Section~\ref{sec:C.1}, to choose an orientation. In its actual table each designated edge has forcing loss at least $h=\eta/(1000k^2)$ relative to a maximum-weight matching.

The trial matching bounds the cost of supporting that optimum. After all flips it has row shortfalls $O(P_{\mathrm{list}}t+\max_i E_i/c_i+mq)$ with sum below $N^{-14}$. Raising the designated entries by $h/k$ preserves the chosen optimum and increases this sum by at most $h$. By Section~\ref{sec:A.1} the total subsidy is at most $k(N^{-14}+h)<1/4$. Thus the reserve can pay the chosen matching with slack at least $h/k$ at every designated edge.

In neutral fine stock, each awarded packet stays at its front. A wrong front trails by at least
$$
 \alpha-\kappa-O\left(P_{\mathrm{list}}t+\max_i\frac{E_i}{c_i}+ke_{\mathrm{back}}\right)
$$
in $C$ units, since its physical bit loss is at least $(\alpha-\kappa)\,c_i^0$, and every back allowance is at most $2e_{\mathrm{back}}\,c_i$. The summed shortfall there is below $\alpha/4$.

In the nonneutral cycle test of Section~\ref{sec:F.4}, a failed conversion or nomination probe would give $D_i/c_i\ge u_{\mathrm{fee}}/N^{C_2}$, contradicting \eqref{eq:F.4}. Hence both probes passed. Its nominated true gaps are at least $h_D$ by Section~\ref{sec:F.4}, and its summed shortfall is below $h_D/4$.

In these two fine-stock cases, a matching through a nominated edge trails the indicated matching by at least the verified row gap minus the sum of the indicated matching's shortfalls. This gives the forcing losses on the actual table, and the shortfall bounds make the supporting payment affordable. In every stock case with nominated edges, physically test the selected payment before dividing or deleting. A payment failure uses its discrepant part on the saved account, where $C$ has a lower share bounded away from zero.

A fixed-placement trial uses $C$ (the whole $C_0$ after a failed neutral-front test) for the null or measured return of Section~\ref{sec:F.4}. A positive calibrated return requires nonempty $C$.

\paragraph{Reader scope.}
A measured or null alternative retains the entry graph and checks every entry rival. Only the two-crop construction adds refunds, on at most two new titles per level.

\paragraph{The bank required for the one-piece placement.}
Apply the auxiliary-attainer bounds from the anchor calculation above to the demand of Section~\ref{sec:E.4}. Use the fine parameters $K_{\mathrm{tax}},t_F,e_{*,D}$ and the precision unit $x=N^{-L}$ from Section~\ref{sec:G.4}.

At the small-tail exit the rebalancing succeeded. The shares of $E,C,R$ differed across positive rows by at most the tested tolerance $\omega$, so these shares gave no separating measurement. Here $B=E\sqcup C\sqcup R$ is the restored physical bank. In particular $R_i\le B_i$. Section~\ref{sec:E.3} guarantees a reader $w$ with $p_w>e_{\mathrm{out}}c_w$. Use the funded-signal estimate preceding Lemma~\ref{res:C.3} with $\alpha=e_{\mathrm{out}}$. Since $(K_{\mathrm{tax}}e_{\mathrm{out}})^{-1}=x^6$, it gives
$$
 c_i/B_i\le (K_{\mathrm{tax}}e_{\mathrm{out}})^{-1}+\omega,\qquad R_i/B_i>1/2\qquad (B_i>0).
$$
Thus \eqref{eq:F.2} and $K_{\mathrm{tax}}t_F\ll 1$ fund every possible attaining signal. To compare placements, now use the score $z_i=(v_i(P)-v_i(Q))/B_i$ on eligible positive rows, in units of the restored bank $B$. When $p_u$ attains, equality at $u$ yields $|z_u|=p_u/B_u\ge g_0=1/(2K_{\mathrm{tax}})$, and every candidate has $|z_i|\le K_{\mathrm{tax}}^{-1}$. For a nonpendant reader, Section~\ref{sec:E.3} gives $p_i\le e_{\mathrm{in}}c_i$, hence
$$
 |z_i|\le e_{\mathrm{in}}\bigl[(K_{\mathrm{tax}}e_{\mathrm{out}})^{-1}+\omega\bigr]\le g_0/1000.
$$
Dividing this bound by $g_0$ gives at most $2e_{\mathrm{in}}/e_{\mathrm{out}}+2K_{\mathrm{tax}}e_{\mathrm{in}}\omega$. Section~\ref{sec:G.4} sets $e_{\mathrm{in}}=x^{10}$ and $e_{\mathrm{out}}=x^9$, so the first ratio is $2x$ and the entire expression is below $1/1000$. This proves the two score guarantees.

Section~\ref{sec:E.4} bounds the matching error from the two backups by $2\eta$. For $\lambda=g_0/(10^4k)$ this is at most $\lambda/100$, since $\eta=x^{17}$, $K_{\mathrm{tax}}^{-1}=x^{15}$ and $4\cdot 10^6kx^2\le 1$ by Section~\ref{sec:G.4}. Each changed entry differs from the actual fixed placement by at most $K_{\mathrm{tax}}^{-1}+2\eta$. That placement had raw shortfall $O(e_{*,D}+k\theta+P_{\mathrm{list}}/K_{\mathrm{tax}})$, where $\theta$ is the tolerance of the rebalancing test and $P_{\mathrm{list}}$ is the discrepancy coefficient in \eqref{eq:F.1}. Section~\ref{sec:A.1} bounds the subsidy cost by $k^3$ times these errors and the boost $\lambda$, which Section~\ref{sec:G.4} keeps within one quarter of $B$. This proves the third guarantee. The selected payment can therefore be tested on the one placement specified in Section~\ref{sec:E.4}.

\section{Passing a verified outcome to the enclosing trial}\label{sec:G}

The parent must use a verified child comparison or measurement at the accuracy required on
its own bank. A deep slot may be tiny in original-cake units. We bound every error relative to
the unspent cake on which the parent must act, after allowing for refunds. Throughout, $K$ is the
phase entrance size, $K/2<k\le K$ is the present population and $N=1000k$.

\subsection{Preparing the fixed table at entry}\label{sec:G.1}

The protocol's initial rules handle singletons, null rows and bounded populations. Section~\ref{sec:B.4}
realizes any prescribed division. Whenever a working slot is opened, Section~\ref{sec:F.2} shifts every
large base and its cap by $p_l^0-P^0/k$, where the subsidies support the optimal matching $M$ of the
normalized fixed table $A$. This prevents its old shortfall $\tau_0=N^{-T}$ from being amplified by the
change to units of the working slot. Its reference value is $F=N^{-3}$, and the entrance test compares
each incoming value with $F$. The shifts sum to zero. By Section~\ref{sec:A.1}, $P^0\le k^3\tau_0$, so no base target
falls by more than $k^2\tau_0$ and all remain positive. The adjusted old score $A_{il}+p_l^0$ is maximal at $M(i)$.
A private price fit absorbs its known column shift into the column term. Test each cut against the
shifted target and allow total new base, face, withdrawal and conversion error well below $F\tau_0$. A
failed entrance test returns its discrepancy on the original bank.

\subsection{The error allowed at each depth}\label{sec:G.2}

A general return at depth $j$ may have row shortfall $a_j/k$ in effective-bank units, where
$$
    a_j=8^{-j}N^{-A}, \qquad 1\le j\le H+1.
$$
Choose the absolute constant $A$ large enough for the support test. Since $H+1=O(1+\log\log K)$,
every $a_j$ exceeds $N^{-(A+1)}$ above the size cutoff. Choose $T>A+10$ large enough for the other
absolute entrance requirements. The sparse bottom tests each unspent row at tolerance $a_{H+1}/k$. A
continuing payment can meet both $a_j/k$ and $\tau_0$.

A continuation will start another trial. It needs tighter control than a division, so set $\varepsilon_g=
\tau_0/(100k)$ and $u_j=(H+2-j)\varepsilon_g$. Require a local payment to meet $\varepsilon_g$. We prove below that a
list lifted from one level to the next adds at most $\varepsilon_g$ to its shortfall. Its shortfall at depth $j$ is
therefore at most $u_j<\tau_0$, since $H+1<k$ above the cutoff. A graph division, including one at a
non-elementary entrance, needs only $a_j/k$.

To see how much room there is for new error, write $s_i$ for reader $i$'s effective value of the
inherited tail. Its old shortfall is at most $\beta s_i$ with $\beta\le a_{j+1}/k$. Write $r_*=\theta/4$ for the lower bound
on the unspent density, proved in Section~\ref{sec:G.4}. On any unspent account of effective value $U_i\ge s_i$,
this costs at most $a_jU_i/(8k)$. We can spend fixed small fractions of the remaining allowance on
transfers and settlement. On graph returns we enforce the tighter continuation budget as well. On
an effectively null row all these component errors and the covered discrepancy are zero, so the
assigned title remains an exact favorite.

\subsection{Paying out the parent reserve}\label{sec:G.3}

Section~\ref{sec:F.5} identifies two cases in which the parent can keep the child's outcome. On successful
rebalancing with a significant held tail, undo the anchor withdrawal and its rebalancing. On a
failed rebalancing test with small crop shares, undo the two recent crops and their host moves. In
either case the physical bank is now $B_0=E\sqcup C$. Here $E$ is the child's held tail with its original
refunds, and $C$ is the remaining reserve of the chosen layout. Any awarded front packets already
belong to their titles. Put $E_i=v_i(E)$ and $c_i^C=v_i(C)$.

Check Section~\ref{sec:F.1}'s private recuts and individual public grants, with the neutral-front receipts
and back allowances of Section~\ref{sec:F.4}, on the full entrance graph. We estimate the error on this
restored table in each case.
\begin{itemize}
\item On a successful significant return, before restoration we had $E_i\ge e_*(E_i+c_i^C+R_i)$, where
$R_i=v_i(R)$ is the value of the anchor. Write $P_{\mathrm{list}}$ for the signed-list coefficient and $\widehat D_i$ for the
demand recorded in Section~\ref{sec:F.5}. The funding inequality \eqref{eq:F.2} gives $P_{\mathrm{list}}\widehat D_i/E_i\le P_{\mathrm{list}}/(K_{\mathrm{tax}}e_*)$,
and $c_i^C/E_i\le 1/e_*$. Undoing the rebalancing removes its $O(k\theta)(c_i^C+R_i)$ error too. The
remaining relative transfer error in $E_i$ units is at most
$$
  \nu+\frac{P_{\mathrm{list}}}{K_{\mathrm{tax}}e_*}+\frac{2ke_{\mathrm{back}}}{e_*}.
$$
\item On a failed rebalancing test with small crop shares, let $c_i^{\mathrm{src}}$ be the value of the available
reserve in the source layout and $Q_b$ the failed bite. In the notation of Section~\ref{sec:F.5}, $D_i^*=
c_i^{\mathrm{src}}+R_i+v_i(Q_b)$ and $\Delta$ is the fraction left on the two-crop bank after refunds. That test
gives $D_i^*\le 2d_*s_i/\Delta$ and $\Delta\ge\theta/2$. The anchor mark, made before the failed transfer, ensures
$\widehat D_i\le R_i/K_{\mathrm{tax}}$. Both possible reserves are between half and all of the original reserve in
the packet case, and coincide otherwise. Hence $c_i^C\le 2c_i^{\mathrm{src}}\le 2D_i^*$. The error $O(e_0)c_i^C$
from restoring the host, the neutral-back allowance and the transfer error are consequently
controlled in units of $s_i$, since $s_i\ge r_* E_i$, by the density floor.
\end{itemize}
In both cases the shortfall on $B_0$, measured against $s_i$, is at most $a_{j+1}/k$ plus a small fixed fraction
of $a_j/k$. For a graph record $s_i=E_i$. Section~\ref{sec:G.4} chooses the tolerances so that all new errors
including settlement cost at most $\varepsilon_g E_i$ on such a record. The null test in Section~\ref{sec:F.5} precedes
restoration. In a positive row of the significant case, $E_i\ge e_* B_i>0$, so $s_i\ge r_* E_i>0$. In the case of
a failed rebalancing test with small crops, $s_i=U_i-\Delta D_i^*>(1-d_*)U_i>0$. Conversely, if $s_i=0$,
the first bound forces $B_i=0$ in the significant case, and the small-crop bound forces $D_i^*=0$ in
the case of a failed rebalancing test. Thus $R_i=\widehat D_i=0$ in either case. Once the actual nulls are
handled, every supplying incoming reader is positive on $E$, so the child can have supplied neither
an empty completion chart nor a modeled null certificate.

Now settle $C$. Choose a positive incoming reader on $C$ and cut $k$ consecutive grants $L_l$ of equal
value to her, in the grant order used for the recut. If all incoming rows are null on $C$, assign that
physical set arbitrarily. At every incidence $il$ of the level-$j$ entrance graph test
$$
    \bigl|v_i(L_l)-c_i^C/k\bigr|\le\delta v_i(B_0).
$$
Use the stored $E,C$ totals and the public holdings, and read the new grant endpoints at the
corresponding titles. Readers using one incoming measure share its reading. Include every rival
tentatively removed. A failed grant can be read on every incoming row after it is selected.

If a grant fails, retain the account from before payment. On that bank the statistic $(1+\mathbf{1}_{L_l}-
\mathbf{1}_C/k)/2$ has mean $1/2$ for the reference and differs by more than $\delta/2$ for the failing reader. The
former is positive on $B_0$ and a null reader cannot fail. Lemma~\ref{res:F.2} converts this physical range into
an effective range, losing at most the factor $2/r_*$. Return this statistic, the two readers and their
converted means on the saved effective bank to the enclosing call.

If every grant passes, equal nominal shares cancel in a comparison and the physical error per
row is at most $2\delta v_i(B_0)$. In the significant case $v_i(B_0)/s_i\le (1+1/e_*)/r_*$. In the failed small-crop
case it is at most $1/r_*+4d_*/\Delta$. Choose $\delta$ to fit both $a_j/k$ and the graph budget $\varepsilon_g$ after these
conversions. The unspent chart is now exactly $E$, with its original refunds and density. For a
measured return keep the same statistic $Q$. For each of its two witness rows, use the incoming
reader who supplied that row's modeled valuation on the working slot. The effective mean on $E$ is
a quotient of two integrals in that valuation, so its working-slot normalization cancels. These two
incoming readers therefore have the original distinct means. The entry graph is retained. For a
graph return $E$ has no refunds. A child continuation of shortfall at most $u_{j+1}$ now has true shortfall
at most $u_{j+1}+\varepsilon_g=u_j$. For either a continuation or a graph division, write $\gamma_j=12+j/(H+2)$
for the required margin in units of the remaining tail $E_i$. The incoming witness margin in these
units is at least $\gamma_{j+1}-a_{j+1}/k-\varepsilon_g\ge\gamma_j$, since the loss is less than $1/(H+2)$. Return the matching,
tail and ordered list. Leave unwitnessed comparisons for the component division.

\paragraph{Which endpoints have to be read?}
Restoration adjoins a bounded number of slot restrictions to
$E$. Their chart seams and all front-packet endpoints already carry the readings of Appendix~\ref{sec:A}.
A failed boundary shift can expose two new extremes, including a shell-grant end. Read these
once in the required rows. During settlement successive grants cross an old seam at most once.
Locating a cut by the stored component sums costs at most two new extreme readings per chart
interval. Only the selected failed grant needs additional public readings. Section~\ref{sec:H.1} charges
these boundaries and the reserve grants through the parent's stop.

\subsection{One choice of precision for all depths}\label{sec:G.4}

We choose absolute precision exponents that apply at every depth. First fix the combinatorial
bounds on the trial tree, grant order and signed lists. Section~\ref{sec:3.4} and Appendix~\ref{sec:H} bound the
number of descendants, runs per slot and scalar searches by $\exp(O((H+1)(1+\log\log(2K))))=
K^{o(1)}$. A seam creates a new term only where a rate changes, and an old offset uses at most five
intervals. Hence the coefficient $P_{\mathrm{list}}$ in \eqref{eq:F.1} is bounded by $N^{C_P}$ for an absolute constant $C_P$. A
scalar search adds $O(\log(1/\nu))=O(\log N)$ terms for each fixed inverse-power tolerance below.
Absorb its constant by choosing the absolute population cutoff after both $C_P$ and the precision
power below are fixed.

Put $x=N^{-L}$. Choose the absolute integer $L$ after fixing $C_P$, the list and installation exponents
$C_2,C_6$, and the exponents in $F,\tau_k,\tau_0$ and the lower bound on $a_j$. An extra power of $x$ can then
absorb each of these fixed polynomial factors. The table specifies each precision quantity as a
power of $x$, for example $\theta=x$, $\nu=x^2$ and $d_*=x^3$.
\begin{center}
\small
\begin{tabular}{lll}
\toprule
Use & Quantities & Exponents of $x$\\
\midrule
Restoring a return & $\theta,\nu,d_*$ & $1,2,3$\\
Comparable or fixed placement & $e_{*,C},K_{\mathrm{tax},C}^{-1},t_C,q$ & $1,4,5,6$\\
Neutral fine stock & $e_{*,N},e_{\mathrm{back}}=e_{\mathrm{out}},e_{\mathrm{in}}$ & $7,9,10$\\
Nonneutral fine stock & $u_D,e_{*,D}$ & $11,12$\\
All fine trials & $K_{\mathrm{tax},F}^{-1},t_F$ & $15,16$\\
Stock and return tests & $\eta,\omega,\delta_{\mathrm{raw}},\delta$ & $17,44,100,200$\\
\bottomrule
\end{tabular}
\end{center}

For the last-scale fine calibration use $e_{*,T}=e_{*,C}$ with the fine multiplier and trigger $K_{\mathrm{tax},F},t_F$.
The small-tail and funded tests use these quantities in their respective branches. To verify the
density floor $r_*=\theta/4$, observe that a new region has density one or at least $\theta/2$ by Lemma~\ref{res:A.2}.
An inherited region keeps its old density, so the floor holds at every depth. Both restoration ratios
$\nu/r_*$ and $d_*/(\theta r_*)$ contain an extra power of $x$. Even after summing errors they fit the smaller of
$a_j/k$ and $\varepsilon_g$.

For the rebalancing we need $K_{\mathrm{tax}}^{-1}\ll e_*r_*\theta$ after fixed polynomial factors. The exponent
required on the right is at most $3$ for comparable placements and $14$ for fine placements. Each
trigger $t$ is smaller by an extra power than both $K_{\mathrm{tax}}^{-1}$ and $e_*$. In the comparable case $q/t_C=x$
absorbs $N^{C_6}$ for installation. Section~\ref{sec:A.1} supports the changed physical table after the placement
is chosen, independently of the magnitude of its forcing loss.

For a neutral placement $\alpha=q/[30(k+1)]$ dominates $e_{*,N}$, and $e_{\mathrm{back}}/(e_{*,N}r_*)$ contains an
extra power. Section~\ref{sec:E.4} gives the one-piece placement, and the final funding check in Section~\ref{sec:F.5}
verifies its bank and precision. For a nonneutral angle $u_{\mathrm{fee}}\ge e_{\mathrm{in}}/N^6$ and $h_D=u_{\mathrm{fee}}/N^8$.
Thus $u_D\ll u_{\mathrm{fee}}$ and $e_{*,D}\ll\min(u_D,h_D,u_{\mathrm{fee}}/N^{C_2})$. The error $kP_{\mathrm{list}}t_F$ fits every fine forcing and
conversion allowance. At the last scale the calibrated gain $q/(32N^{10})$ also dominates $kP_{\mathrm{list}}t_F$. A
branch without neutral backs incurs no back error.

Finally $\eta/t_F=x$ pays for installation and $\eta$ is below the one-piece loss thresholds. The
exponents needed for $e_*t/K_{\mathrm{tax}}$ and $e_*^2$ are at most $43$ and $24$ respectively. Thus $\omega=x^{44}$ meets
both share tests. The stock diameter is fixed before the branch is known. The raw tolerance fits
$F\eta/\max K_{\mathrm{tax}}$ and $qF\tau_0$, and the settlement tolerance fits even after division by $e_*r_*$. All these
powers are independent of depth.

To apply these choices to a payment on a smaller bank, recall that the paying part has inverse-polynomial
share on the saved account in the witnessing rows. Apply Lemma~\ref{res:F.2} there to the
failed grant or tail. If the tail must stay on one recorded run, place a largest reference run last
and take a fixed fraction of the smaller of its mass and the allowed tail size. The polynomial run
bound preserves inverse-polynomial precision. When a significant child measurement is lifted,
settlement either preserves its gap exactly or produces a new measurement of this same absolute
precision. Other exits replace the child's proposal. Thus every measured gap arriving at the root,
including its density conversion, has absolute inverse-polynomial size. The supporting subsidies
take at most one quarter of the effective bank, leaving room to carry out the separated division in
Lemma~\ref{res:A.1}. A range $g$ contains a consecutive gap of at least $g/(k-1)$, giving a margin at least
$r_*g/[1000k(k-1)]$ in physical units. Null and component divisions use their original fixed inverse
powers. This proves that the atom, next-entrance and margin exponents required in Section~\ref{sec:B.4}
are absolute. In particular the rounding in Section~\ref{sec:B.1} needs only $O(1)$ private refinement blocks
per color.

\section{Counting queries across nested trials}\label{sec:H}

An enclosing trial can reuse a child's reading only when both use the same measure for that piece.
We charge the child's cuts and all required ancestor readings to the launch that created them. The
bound is the local query cost in Lemma~\ref{res:3.4.1} and applies also to discarded trials.

Fix a launch at depth $j$. A \emph{receipt} identifies an actual grant and the measure in which its value
has been recorded. The audience at a title consists of the incoming measures of buyers with an
open edge to it. We charge a new grant or boundary to the launch that creates it and include
every reading it will require in enclosing trials. Our target is $O(B_jA_{j-1})$, where $A_{j-1}=K^2/T_{j-1}$ is
the incidence budget and $B_j=B_0(j+2)^r$ allows a polynomial in depth.

At a genuine entrance the entire open graph has $O(A_{j-1})$ incidences. At an enclosed launch,
the titles that were public in the preceding entry partition have total degree $O(A_{j-1})$. Light titles
and heavy titles in unretained components contribute $O(Kd_{j-1})$ of these incidences. On a title
already private to a class, one reading in that class's common measure suffices for a common
grant. The private table needs $O(K(d_j+1))$ entries and row or column remainders, with $d_H$ at
the bottom. Appendix~\ref{sec:D} reads each on its payer in the two required measures. Each old offset
contributes at most five chart intervals to a selected comparison. Together with the direct public
prices, these charges fit $O(A_{j-1})$ at the launch. An ancestor uses its own old-price marks and the
descendant's physical grants, so intermediate numerical conversions do not multiply the charge.

\subsection{Which grants remain visible to a parent?}\label{sec:H.1}

Use $a$ to index the cutoff $d_a$ at the dense entrance that creates a partition, even when the partition
is read by the child one level deeper. Group private titles into blocks by their modeled reader.
An elementary graph with $k>1$ has no degree-one title, since its sole neighbor would have
to take it in every perfect matching. Thus a private title needs a nonsingleton class.
By Section~\ref{sec:3.3} each such class at a dense trial comes from a retained component, which
contains at least $d_a$ buyers. There are at most $K/d_a$ such blocks, and the last
level needs just one. There is also one public block. Order grants by their deepest
block, and then by each enclosing block. The intersections of all these partitions comprise at most
$$
    B_*=\prod_{a=1}^H(2+cK/d_a),\qquad \log B_*=O\bigl(H(1+\log T_H)\bigr)
$$
blocks, for an absolute counting constant $c$. For the payment shell rotate the order so that the
depot is first. This splits at most one contiguous block of the joint partition.

Use this order on each pass that gives ordinary grants to the titles. When Section~\ref{sec:F.1} pools a
class's grants from several passes, take the contributing portions of each pass in their recorded
order and concatenate the passes. Cut consecutive quotas in this pool, ordering their labels by the
remaining enclosing partitions, deepest first. Process the pools in class order so that each tuple of
the current class and its enclosing blocks occurs consecutively in the full pass. There is at most
one new cut per label, hence at most $k$ in all, also for a slot completed in one modeled measure.
Charge a new quota end to the launch doing the recut. A private title's old grant has now been
replaced by its quota.

To count the old ends that can require another reading, follow one generating pass through
these recuts. Within an uninterrupted portion of a private block, joining consecutive grants erases
their common end. If a quota cuts there, its endpoint is charged as a quota end. Inside the
public part of a pass, an ordinary grant keeps its title and is read by that title's audience. At a
break between portions, the quota that spans the break may require the values up to its two ends.
Consecutive quotas cross a given break at most once per layout. An earlier break keeps its charge
at the pass that introduced it. Concatenating portions from different passes uses their existing
ends. A new change of block occurs at most $O(B_*)$ times per pass because in the specified order
each tuple of block names occurs consecutively, including within each class when the remaining
partitions order its quotas. The same classification therefore applies at the next enclosing recut.
Record the physical endpoints of block transitions and special pieces in every required row, using
prefix evaluations on the original cake. Consecutive quotas then reuse those evaluations when
they cross a break. At an inherited chart join use the recorded component values in the required
measure, as in Section~\ref{sec:3.1}. Public faces, promotions and special moves introduce $O(m_{j-1})$ further
ends. Even reading all block changes and special ends in all $k$ measures costs $O(k(m_{j-1}+B_*))$
per ancestor for the bounded number of passes of this launch. Descendants' passes have their
own charges. A one-piece installation uses a bounded number of swaps at home or at the depot
and just one selected destination. The rejected numerical placements need no physical queries.

In both restoration cases of Section~\ref{sec:G.3}, the launch finishes its working-slot recut before settling
the reserve $C$. Settlement at depth $a$ adds one ordered pass, at most $k$ new quota ends and one
check on the frozen entrance graph, including tentatively deleted edges. A failure adds at most
one selected grant to be read in all rows. Charge these operations to the stopping launch at depth
$a$ by the same pass count. Old chart boundaries keep their original charges. The new reserve
grants enter the parent's working-slot pools when that parent stops. An ordinary settlement
grant that remains individually visible after that stop must therefore have been public at the
depth-$(a-1)$ entrance.

A level-$j$ layout may also contain $m$ front packets. Their cuts are disjoint and create $O(m)$
ends, with at most $k$ readings per end per enclosing level. Keep every awarded packet as a public
receipt. The remaining reserve $C$ can have $m$ extra holes. Consecutive settlement grants still cross
each seam at most once. A bank retaining these holes is a stopped division account and can travel
only outward for verification. A continuing tail consists of the original payment's final run or
the child's continuing tail after settlement. Thus the packet boundaries cost $O(km)$ readings and
signed-list terms per enclosing level, charged at creation. Later continuations use the recorded
fixed scores. The holes introduce no additional density values in the held chart.

\subsection{How large can the older audiences be?}\label{sec:H.2}

It remains to count ordinary grants that still require individual readings. Consider an enclosed
level-$j$ launch. On a title private in the preceding partition, the local check needs only that class's
common incoming measure. When the level-$(j-1)$ trial stops, it pools the ordinary working-slot
grant before checking in its own incoming measures. Its new quota belongs to that recut. The
ordinary grants of the level-$j$ launch still visible beyond this point thus have titles in the public
part of the level-$(j-1)$ partition. Public packets and other special ends retain their separate
all-row charge from Section~\ref{sec:H.1}.

Let $S$ be this set of visible titles and $G_a$ the frozen entrance graph of an
enclosing launch at depth $a$. At the preceding entrance the degree sum on $S$
is $O(A_{j-1})$. Compare two consecutive entrances on this branch. A parent
launches a child only while fewer than $A_H$ edges have disappeared from its
own entrance graph. This bound applies at the start of each child, even if that
child eventually returns a much larger deletion. Each lost edge contributes to the
degree of at most one title in $S$. Summing over the consecutive entrances gives
$$
    \sum_{l\in S}\deg_{G_a}(l)\le\sum_{l\in S}\deg_{G_{j-1}}(l)+(j-a)A_H=O((j+1)A_{j-1}).
$$
Each ordinary pass
creates a bounded number of grants or new quota ends per title. Base grants, home backups, shell
grants, private recuts and reserve settlements use a bounded number of such passes per layout. A
stored reading serves all comparisons using the same grant in the same measure. Summing the
degree bound over at most $j$ levels therefore costs $O((j+1)^2A_{j-1})$ for these ordinary readings.

Moving a shell boundary adds only its two neighboring titles' audiences. After success there
is still one consecutive shell grant per label in the same order. An internal boundary in a pooled
block disappears when the block is recut. Only $O(B_*)$ transitions can remain at block ends.
After failure at most one selected prefix needs additional public readings. These facts allow any
available flat depot in a trial and a minimum-degree depot at a genuine entrance for the local
backup tests. The boundedly many selected tests, including rejected tests of the same payment,
reuse the actual readings on each receipt.

There are at most $j$ local or enclosing audiences and a bounded number of layouts per audience.
This gives the polynomial-in-$(j+2)$ multiplier for ordinary grants, shifted boundaries, prices
and the $km_{j-1}$ term. Count separately the distinct values of the refund vector $(g_l)_l$ and the runs
on which they occur. The zero vector covers all cake without refunds. A failed rebalancing
in Section~\ref{sec:F.5} can add one further vector. The two refund rates of Lemma~\ref{res:A.2} are constant
throughout $C\sqcup R\sqcup Q_b$, disjoint from the inherited $E$. The vector on $E$ is unchanged. Only one
stopped account travels upward at each level, and a continuation carries no refunds. There are
consequently $O(H+1)$ distinct vectors, each also determining the density $r=1-\sum_l g_l$.

A carried statistic keeps its values on exactly the same $E$ after settlement in Section~\ref{sec:G.3}. A
fresh statistic replaces the previous one. It is determined by $r$ and a bounded number of recorded
indicators, including when Lemma~\ref{res:F.2} converts a failed grant reading to effective units. Hence
the refund vector and the current statistic together take only $O(H+1)$ values. A given value can
occur on many runs. Section~\ref{sec:H.1} charges their new ends separately. At an inherited physical join
where the rate and indicator continue, the stored component values suffice to cross the join.

The signed comparisons of Section~\ref{sec:F.5} use a bounded number of selected lists of each kind per
incoming reader and layout. Express a disconnected quota as runs in the working chart of that
comparison. Its first run is charged to its title. Each additional run comes from a join of source
passes, a change of block, a gap left by a named piece, or an inherited break. Charge that run at
the corresponding break as in Section~\ref{sec:H.1}. Disjoint quotas cross a given break at most once in a
pass, so even if every reader selects its quota, the break accounts for $O(k)$ terms per enclosing
level and layout.

In Lemma~\ref{res:F.1} the part of the query cost linear in the list length consists of aligning the two
lists at their joins. On the common axis of reference values, each join is the end of a listed term.
Charge the cut and evaluation on the other list to the term that supplied this join, as in Lemma~\ref{res:A.4}.
Charge an ordinary grant term to its generating pass at the incident title, and a held-run
end to the pass where membership in the held chart, the rate, or the selected indicator changes.
Integer copies of a held run occur with bounded multiplicity. The remaining bisections cost
$O(1+\log(1/\xi))$ per distinct region and selected comparison. The precision schedule of Section~\ref{sec:G.4}
makes this logarithmic in $K$. The cuts used only to test a comparison stay local. Each selected
witness interval that travels outward has only two new chart extremes. Physical joins inside it use
the stored component readings.

The additive cost of scalar searches and all-row block changes, including enclosing readings,
is bounded by
$$
    KB_*(H+1)^{O(1)}(1+\log K)^{O(1)}=K^{1+o(1)}
$$
per launch. This fits even the smallest incidence budget $A_H=\Omega(K^2/\log^5(2K))$. Together with
the ordinary charges this proves the stated local query bound.

Finally, this accounting also supplies the size assumption used for signed lists in Lemma~\ref{res:F.1}
and for logical atoms in Section~\ref{sec:B.1}. The limit on child calls in Section~\ref{sec:3.2(a)} and the level-by-level
count in Section~\ref{sec:3.4(b)} bound the number of launches before using either size assumption. Each
launch contributes $O(k^2)$ ordinary ends or terms before run and search factors. Restriction inherits
the old seams and needs a new logical atom only at a change of rate or of a selected indicator.
Multiplying the launch count by the common-refinement and scalar-search bounds gives $k^{2+o(1)}$
terms and atoms. A fixed polynomial exponent therefore suffices in both earlier applications.

\section{Three finite facts used in the allocation}\label{sec:I}
\enlargethispage{\baselineskip}

Section~\ref{sec:A.4} uses the first lemma to round fractional rates while preserving prescribed moments.
Section~\ref{sec:B.2} uses the two market lemmas to price cells, control utility changes as cells are added,
and allocate each cell whole.

\begin{lemma}[Balancing ordered columns]\label{res:I.1}
Let $A$ be a real $d$-by-$m$ matrix with its columns in a prescribed
order. There is a vector $z\in[-1,1]^m$ with $Az=0$ for which at most $d$ positions can be marked so that, on
each consecutive run of unmarked positions, $z$ is identically $+1$ or identically $-1$.
\end{lemma}

\begin{proof}
For $d=0$ take $z$ identically one. For $d\ge1$, put the columns of $A$ in order on the unit cells
of $[0,m]$ as constant vector densities. We seek a sign function whose integral against this density
vanishes and whose sign changes at most $d$ times. We use Pinkus's construction~\cite{ref4}.
Given $x=(x_0,\ldots,x_d)$ on the unit sphere $S^d$,
cut $[0,m]$ into segments of lengths $mx_0^2,\ldots,mx_d^2$. On each nonempty segment use the sign of its
coordinate. The resulting signed vector integral $F(x)$ is continuous because the endpoints move
continuously and a coordinate changes sign only as its segment shrinks to length zero. Also
$F(-x)=-F(x)$.

A zero of $F$ will give the desired vector. Here is a parity argument for its existence. If $F$ never
vanishes, normalizing it gives a continuous odd map $f:S^d\to S^{d-1}$. Triangulate $S^d$ by radially
projecting the boundary of the convex hull of the signed unit coordinate vectors. In the first
$j+1$ coordinate directions let $H_j$ be the closed hemisphere of $S^j$ with nonnegative last coordinate.
Subdivide the flat faces barycentrically, then project. Continue subdividing before projection until
the images under $f$ of neighboring vertices are less than $2/\sqrt d$ apart. This follows by uniform
continuity, since each subdivision shrinks face diameters before projection by a factor at most
$d/(d+1)$. Label a vertex by the index and sign of a largest absolute coordinate of its image. Break
ties with the same index at antipodal vertices. Two vertices in one simplex cannot have opposite
labels of the same index, since that coordinate would differ by at least $2/\sqrt d$.

Call a simplex alternating when its labels have distinct absolute indices and alternate in sign
after sorting by absolute index. In a $j$-simplex, $j\ge1$, count its alternating facets whose sorted
labels start positive. In an alternating list, exactly the two end deletions leave an alternating list,
and one of those starts positive. In a nonalternating list, a single equal-sign adjacency can be
repaired by deleting either member, giving the same sign pattern both times. Any repetition of
an index must then occur within that pair. With two or more equal-sign adjacencies no single
deletion repairs them all. Thus the count is odd exactly for alternating simplices.

Sum this parity over the top simplices of $H_j$. Interior facets occur twice. On the boundary $S^{j-1}$,
alternating facets pair antipodally, one member in $H_{j-1}$ and one positive-starting member per pair.
Hence the number of alternating top simplices has the same parity in $H_j$ as in $H_{j-1}$. There is one
in $H_0$. There must then be an alternating $d$-simplex, which would need $d+1$ distinct indices from
the $d$ coordinates of $f$. This contradiction gives a zero of $F$.

Set $z_l$ to the integral of the sign on the $l$th unit cell at that zero. Then $Az=0$. For each interior
dividing point mark one incident cell. There are at most $d$ marks, and an unmarked run cannot
cross a sign change.
\end{proof}

\enlargethispage{\baselineskip}
\begin{lemma}[Fractional prices and adding a good]\label{res:I.2}
Consider finitely many buyers with budget one
and additive nonnegative values $v_{ig}$ for goods of unit supply. Each buyer has a private good that she alone
values positively. There is a divisible allocation with utilities $u_i>0$ and prices $p_g=\max_i v_{ig}/u_i$. Each
buyer spends one. Every positive-price good is exhausted and goes only to buyers attaining the maximum.
The utility vector in an allocation satisfying these conditions is unique, and adding a good can only increase
them weakly in every row.
\end{lemma}

\begin{proof}
Maximize the product of the utilities on the compact feasible set. The private goods give a
feasible positive product, so every maximizing utility is positive. Set the prices as in the statement.
Unsold quantity of a positive-price good could raise some utility. Likewise, if a holder did not
attain the maximum, transferring a small positive fraction to a maximizing buyer would increase
$\sum_i\log u_i$. Thus every positive-price good sells to maximizing buyers, and buyer $i$ spends $u_i/u_i=1$.

Conversely, suppose these price and allocation tests pass. For any feasible utilities $w_i$ the price
inequalities give $\sum_i w_i/u_i\le\sum_g p_g=k$ where $k$ is the number of buyers. The arithmetic--geometric
mean inequality gives $\prod_i w_i\le\prod_i u_i$, with equality only if $w_i=u_i$ for every $i$. This proves
uniqueness and justifies checking support and spending in the finite computation of Section~\ref{sec:B.2}.

Let $u_i'$ be the new optimal utilities after adding a good and put $r=\max_i u_i/u_i'$. Suppose $r>1$
and let $S$ be the buyers attaining it. Every old positive-price good formerly held in part by a buyer
in $S$ now has price exactly $r$ times its old price. This follows because its maximizing holder's
ratio rose by $r$ and each outside buyer's ratio was multiplied by a smaller factor. Only $S$ can now
hold it. These goods formerly returned at least $|S|$, the amount spent by $S$. At the new prices $S$
would have to spend at least $r|S|$, exceeding its budget. Hence $r\le 1$. Zero-price goods contribute
nothing to these expenditures.
\end{proof}

\begin{lemma}[Assigning whole goods]\label{res:I.3}
Take the fractional allocation of the preceding lemma and keep its
prices. If $\Delta$ is the largest price, one can give each good whole to a maximizing buyer so that every buyer
spends between $1-\Delta$ and $1+\Delta$.
\end{lemma}

\begin{proof}
Ignore zero-price goods for now. Draw an edge from buyer to good when she holds a
positive fraction, and give the edge weight equal to her spending on it. On a cycle add and
subtract equal amounts alternately until one weight becomes zero. This preserves every buyer's
spending and every good's price. Repeating leaves a forest on edges of the original support.

Give each degree-one good to its unique buyer and subtract its price from her target of one.
Root each remaining tree at a buyer. Process the buyers from root to leaves. A buyer may already
have received her parent good. Give her child goods until she reaches her remaining target or
exhausts them. Assign every other child good to one of its own child buyers, which exists since the
remaining goods have degree at least two. The degree-one goods alone cannot exceed a buyer's
original target, since those goods were already hers in the fractional allocation. If she reaches her
remaining target with the parent good or a child good, the overshoot is at most that good's price.
If she falls short, she received every child good, so her loss relative to the fractional allocation is at
most her former share of the parent good. Each error is at most $\Delta$. All assigned goods used edges
of the original maximizing support. Zero-price goods have zero value to everyone and can be
assigned arbitrarily. In the market of Section~\ref{sec:B.2} a positive private good therefore stays with its
owner. Discarding it subtracts precisely its price.
\end{proof}

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}

\bibitem{AG}
N. Alon and A. Graur. \href{https://doi.org/10.4230/LIPIcs.ICALP.2021.14}{Efficient splitting of necklaces}.
\emph{48th International Colloquium on Automata, Languages, and Programming},
Leibniz International Proceedings in Informatics 198 (2021), 14:1--14:17.

\bibitem{Aziz2026}
H. Aziz. A deterministic polynomial-query protocol for envy-free cake cutting. Preprint,
23 November 2026. \href{https://arxiv.org/abs/2611.30002v1}{arXiv:2611.30002v1}. The improved bound appears in Appendix~H.

\bibitem{ref2}
H. Aziz and S. Mackenzie. A discrete and bounded envy-free cake cutting protocol for any
number of agents. \emph{Proceedings of the 57th IEEE Symposium on Foundations of Computer Science}
(2016), 416--427. Corrected full version, \href{https://arxiv.org/abs/1604.03655v12}{arXiv:1604.03655v12} (2017).

\bibitem{AM4}
H. Aziz and S. Mackenzie. \href{https://doi.org/10.1145/2897518.2897522}{A discrete and bounded envy-free cake cutting protocol for four
agents}. \emph{Proceedings of the 48th ACM Symposium on Theory of Computing} (2016), 454--464.

\bibitem{AMletter}
H. Aziz and S. Mackenzie. \href{https://doi.org/10.1145/3055589.3055593}{Bounded and envy-free cake cutting}.
\emph{ACM SIGecom Exchanges} 15(2) (2017), 30--33.

\bibitem{ALMS}
H. Aziz, X. Lu, S. Mackenzie and M. Suzuki. Fair division with indivisible goods, chores,
and cake. \emph{Proceedings of the 27th ACM Conference on Economics and Computation} (2026).
\href{https://arxiv.org/abs/2511.04891v2}{arXiv:2511.04891v2}.

\bibitem{BT}
S.~J. Brams and A.~D. Taylor. \href{https://doi.org/10.1080/00029890.1995.11990526}{An envy-free cake division protocol}.
\emph{The American Mathematical Monthly} 102 (1995), 9--18.

\bibitem{BD}
J. Brustle, J. Dippel, V.~V. Narayan, M. Suzuki and A. Vetta.
\href{https://doi.org/10.1145/3391403.3399447}{One dollar each eliminates envy}.
\emph{Proceedings of the 21st ACM Conference on Economics and Computation} (2020), 23--39.

\bibitem{CaiMalikManiRamakrishnan2018}
B. Cai, A. Malik, N. Mani and P. Ramakrishnan. Envy free cake cutting. CS 269I project
manuscript, Stanford University, 6 December 2018.

\bibitem{ELP}
J. Edmonds, L. Lov\'asz and W.~R. Pulleyblank. \href{https://doi.org/10.1007/BF02579233}{Brick decompositions and the matching rank of graphs}.
\emph{Combinatorica} 2 (1982), 247--274.

\bibitem{EG}
E. Eisenberg and D. Gale. Consensus of subjective probabilities: The pari-mutuel method.
\emph{The Annals of Mathematical Statistics} 30 (1959), 165--168.

\bibitem{FarhadiHajiaghayi2026}
A. Farhadi and M. Hajiaghayi. The query complexity of envy-free division: Cake, chores, and
mixed resources. \href{https://arxiv.org/abs/2611.11424v2}{arXiv:2611.11424v2} (2026).

\bibitem{HS19}
D. Halpern and N. Shah. Fair division with subsidy. \emph{Algorithmic Game Theory}, Lecture Notes in
Computer Science 11801 (2019), 374--389. The form used here is proved in Section~\ref{sec:prices}.

\bibitem{HobbyRice}
C.~R. Hobby and J.~R. Rice. \href{https://doi.org/10.1090/S0002-9939-1965-0178292-5}{A moment problem in $L_1$ approximation}.
\emph{Proceedings of the American Mathematical Society} 16 (1965), 665--670.

\bibitem{HR}
A. Hollender and A. Rubinstein. \href{https://doi.org/10.1145/3765615}{Envy-free cake-cutting for four agents}.
\emph{Journal of the ACM} 72(5) (2025), 34:1--34:54.

\bibitem{LP}
L. Lov\'asz and M.~D. Plummer. \emph{Matching Theory}. Annals of Discrete Mathematics 29,
North-Holland, 1986.

\bibitem{Thesis}
S. Mackenzie. \href{https://hdl.handle.net/1959.4/58448}{\emph{Upper Bounds for Cake Cutting}}.
PhD thesis, University of New South Wales, 2017.

\bibitem{MackenzieNotes}
S. Mackenzie. Unpublished notes on a cubic lower bound for envy-free cake cutting.

\bibitem{MackenzieSuzuki2026}
S. Mackenzie and M. Suzuki. Exact envy-free cake cutting with polynomial expected queries.
\href{https://arxiv.org/abs/2610.28535v1}{arXiv:2610.28535v1} (2026).

\bibitem{MSC}
S. Mackenzie and M. Suzuki. Nearly settling the complexity of connected $\varepsilon$-envy-free cake
cutting. \href{https://arxiv.org/abs/2611.20890v2}{arXiv:2611.20890v2} (2026).

\bibitem{ref4}
A. Pinkus. A simple proof of the Hobby--Rice theorem. \emph{Proceedings of the American Mathematical
Society} 60 (1976), 82--84. The form used here is proved in Lemma~\ref{res:I.1}.

\bibitem{Proc}
A.~D. Procaccia. \href{https://ijcai.org/proceedings/2009/0049.pdf}{Thou shalt covet thy neighbor's cake}.
\emph{Proceedings of the 21st International Joint Conference on Artificial Intelligence} (2009), 239--244.

\bibitem{Ps}
A. Psomas. Cutting a cake for human consumption: An elementary $n$-agent cake cutting
protocol. \href{https://arxiv.org/abs/2610.30370v1}{arXiv:2610.30370v1} (2026).

\bibitem{ref1}
J.~M. Robertson and W.~A. Webb. \emph{Cake-Cutting Algorithms: Be Fair If You Can}. A K Peters, 1998.

\bibitem{SS}
L.~S. Shapley and M. Shubik. \href{https://doi.org/10.1007/BF01753437}{The assignment game I: The core}.
\emph{International Journal of Game Theory} 1 (1971), 111--130.

\bibitem{ST}
D.~B. Shmoys and \'E. Tardos. \href{https://doi.org/10.1007/BF01585178}{An approximation algorithm for the generalized assignment problem}.
\emph{Mathematical Programming} 62 (1993), 461--474.

\bibitem{Sok}
G. Sokolov. An exponential envy-free cake cutting protocol for $n$ agents.
\href{https://arxiv.org/abs/2306.03854v1}{arXiv:2306.03854v1} (2023).

\bibitem{Str}
W. Stromquist. \href{https://doi.org/10.37236/735}{Envy-free cake divisions cannot be found by finite protocols}.
\emph{Electronic Journal of Combinatorics} 15 (2008), R11.

\bibitem{YB}
Q. Ye and Y. Bai. Cutting down the tower: Single-exponential envy-free cake cutting.
\href{https://arxiv.org/abs/2609.05191v2}{arXiv:2609.05191v2} (2026).

\bibitem{ref5}
A. Bogomolnaia, H. Moulin, F. Sandomirskiy and E. Yanovskaya. Competitive division of a
mixed manna. \emph{Econometrica} 85 (2017), 1847--1871. The form used here is proved in Lemma~\ref{res:I.2}.

\bibitem{ref6}
S. Barman and S.~K. Krishnamurthy. On the proximity of markets with integral equilibria.
\emph{Proceedings of the Thirty-Third AAAI Conference on Artificial Intelligence} (2019), 1748--1755. The
form used here is proved in Lemma~\ref{res:I.3}.

\end{thebibliography}
\end{document}